\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{array,booktabs,longtable,tabularx}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{url}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\calH}{\mathcal H}
\newcommand{\Hh}{\mathcal H}

\newcommand{\AuthorName}{Guanglei}
\newcommand{\AuthorAffiliation}{Independent researcher}
\newcommand{\AuthorEmail}{glle24@m.fudan.edu.cn}
\title{Full-length central-binomial supercongruences\texorpdfstring{\\}{ }at arbitrary multipliers}
\author{\AuthorName\\[2pt]
 \small \AuthorAffiliation\\
 \small \texttt{\expandafter\detokenize\expandafter{\AuthorEmail}}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove the six congruences in Conjecture~22(i), equations
(2.12)--(2.17), and Conjecture~21(i) of Z.-W.~Sun's 2019 collection
of open congruence conjectures. Each statement compares a sum of
length $pn$ with a sum of length $n$, for every positive integer $n$;
the proofs include the cases where $p$ divides $n$ or the terminal
central binomial coefficient. The common framework combines exact
finite identities, monic polynomial division, analytic interpolation,
and elimination of finite-dimensional remainders along shrinking
prime-power rays. The denominators $256$ and $4096$ are treated by
self-contained finite polynomial arguments, including their Euler
coefficients. The harmonic-number congruence is proved independently
at $p=3,7$ and uses a published theorem only at the two multipliers
$n=1,2$ for $p\ge11$. The other external congruences and the one
parametric $q$-hypergeometric input are stated precisely in the final
section. Programs that repeat the finite algebra and test the
statements in exact arithmetic are included.
\end{abstract}
\tableofcontents
\section{Introduction and the seven congruences}\label{sec:introduction}
Sun's collection \cite[Conjectures~21(i) and 22(i)]{Sun2019}
contains a family of congruences for cubic central-binomial sums at
arbitrary positive multipliers. The distinction between a full
length $pn$ and a prime length $p$ is substantial: after subtracting
the appropriate shorter sum, the proposed divisor contains both a
power of $pn$ and the cube of $\binom{2n}{n}$. Neither need be a
$p$-adic unit. A prime-level congruence alone does not justify
division by that divisor at every multiplier.

For the seven pairs $(m,\omega_m)$ in Table~\ref{tab:targets}, set
\[
 C_n=\binom{2n}{n},\qquad
 T_N^{(m)}=\sum_{k=0}^{N-1}\omega_m(k)\frac{C_k^3}{m^k},
 \qquad T_0^{(m)}=0.
\]
For an odd prime $p$, write
$\chi_p=(\frac{-1}{p})$ and $\eta_p=(\frac{-2}{p})$.
The character in the table is denoted by $\epsilon_m(p)$.
Define the exact rational quotient
\begin{equation}\label{eq:unified-quotient}
 Q_{p,n}^{(m)}=
 \frac{\kappa_m m^n\bigl(T_{pn}^{(m)}-\epsilon_m(p)pT_n^{(m)}\bigr)}
 {(pn)^{s_m}C_n^3}\qquad(n\ge1).
\end{equation}
The auxiliary constants $\kappa_m$ put all seven normalizations in
one formula. In particular, for $m=-64,256,4096$ they are $8/m$:
since $D_n:=\binom{2n-1}{n-1}=C_n/2$,
\[
 \frac{m^{n-1}}{(pn)^3D_n^3}
 =\frac{(8/m)m^n}{(pn)^3C_n^3}.
\]
Thus the displayed quotients agree exactly with Sun's original
normalizations, including their signs.

\begin{theorem}[The full-length family]\label{thm:family}
For each row of Table~\ref{tab:targets}, every prime in its stated
range, and every positive integer $n$, one has
\[
 Q_{p,n}^{(m)}\in\mathbb Z_p,\qquad
 Q_{p,n}^{(m)}\equiv R_m(p)\pmod{p^{e_m}}.
\]
There is no restriction on $v_p(n)$ or $v_p(C_n)$.
The notation for Euler numbers, Euler polynomials, Bernoulli numbers,
and harmonic sums is fixed in Section~\ref{sec:preliminaries}.
\end{theorem}

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rclccclc@{}}
\toprule
$m$&$\omega_m(k)$&$\kappa_m$&$s_m$&$\epsilon_m(p)$&$e_m$&$R_m(p)$&Sun \\
\midrule
$-8$&$3k+1$&$1$&$3$&$\chi_p$&$1$&$-E_{p-3}$&(2.12)\\
$16$&$3k+1$&$1$&$4$&$1$&$1$&$\frac73 B_{p-3}$&(2.13)\\
$-64$&$4k+1$&$-\frac18$&$3$&$\chi_p$&$1$&$E_{p-3}$&(2.14)\\
$256$&$6k+1$&$\frac1{32}$&$3$&$\chi_p$&$1$&$-E_{p-3}$&(2.15)\\
$-512$&$6k+1$&$1$&$3$&$\eta_p$&$1$&$-4E_{p-3}(1/4)$&(2.16)\\
$4096$&$42k+5$&$\frac1{512}$&$3$&$\chi_p$&$1$&$-E_{p-3}$&(2.17)\\
$1$&$21k+8$&$1$&$4$&$1$&$2$&$-6H_{p-1}/p^2$&21(i)\\
\bottomrule
\end{tabular}
\caption{The seven targets. The first six rows have $p>3$;
the last has $p\ne2,5$. All have $n\ge1$.}
\label{tab:targets}
\end{table}

Theorem~\ref{thm:family} is proved by the respective result sections,
with the external premises listed in Section~\ref{sec:external-inputs}.
Table~\ref{tab:methods} records exactly where such premises enter.
In the $256$ and $4096$ proofs even the prime-level Euler evaluation
is derived from finite identities. For the other denominators a
separate argument first proves arbitrary-length integrality and
constancy of the normalized residue; only then is a prime-level
evaluation applied. For the harmonic quotient, constancy modulo
$p^2$ is fixed by two published values when $p\ge11$. Its exceptional
primes $3,7$ are treated by explicit analytic divisions and rational
anchor values inside this paper.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{12mm}XX@{}}
\toprule
Result&Method&External arithmetic input\\
\midrule
$-8$&Parametric integrality; cubic analytic inverse;
three moment rays&Guo--Schlosser via Guo--Zudilin;
Chen--Xie--He at $n=1$\\
$16$&Integer-parameter finite primitives;
boundary jets and analytic compactness&Wang--Hu at $r=1$\\
$-64$&Integer-parameter polynomial interpolation;
exact residual elimination&Sun (2012), restricted to $p\ge5$, at $n=1$\\
$256$&Finite certificates; integer expansion;
coefficient propagation and an Euler identity&None\\
$-512$&Finite nodes and derivatives;
integer quotient and analytic monic division&Mao, fixed v3,
Theorem~1.5 (1.7), at $n=1$\\
$4096$&Even polynomial; three node jets;
finite translation inverse&None, including $p=7$\\
$21k+8$&Andersen scaling; three-ray elimination;
origin vanishing; resonant two-ray divisions&Zhang--Zhang--Wu,
Theorem~1 at $n=1,2$ for $p\ge11$; none at $p=3,7$\\
\bottomrule
\end{tabularx}
\caption{Results, proof mechanisms, and precise dependency roles.}
\label{tab:methods}
\end{table}

\subsection{How the proofs fit together}
Two exact constructions organize the arguments. In the finite
construction a deformation has specified values and derivatives
at integral nodes. Clearing its denominators gives a polynomial
over an integral domain. Repeated-node divisibility and monic
division produce an integral quotient even when differences of
nodes are nonunits. Its coefficients can then be propagated
modulo $p$ without dividing a finite congruence by a nonunit.

In the analytic construction complete blocks are interpolated
using one common central-binomial macro series. A convergent
triangular inverse leaves only a polynomial remainder of low
degree. Moment matrices at lengths $ap^r$ have controlled inverse
valuation; a stronger divisibility estimate on the same rays
forces the fixed remainder coefficients to vanish exactly.
This produces an exact quotient before any reduction. The two
resonant primes in the harmonic problem require modified
triangular divisions and two moment rays, with all matrix and
tail estimates supplied below.

Section~\ref{sec:preliminaries} proves the shared finite and
analytic tools and checks their application conditions.
Sections~\ref{s3:sec:minus8}--\ref{sec:f4096} treat the six
denominators in Sun's order. Section~\ref{sec:sun21} treats the
harmonic quotient. Section~\ref{sec:numerics} describes exact
computational checks, which are not premises of the proofs.
The last section states every external mathematical input and
its precise domain.

\subsection{Earlier results and sources}
For the multiplier $n=1$ the six congruences of Conjecture~22(i) are
known. They are due to Chen, Xie and He \cite{CXH} for (2.12), Wang and
Hu \cite[Theorem~1.1]{WH} for (2.13), Z.-W.~Sun
\cite[Theorem~1.1]{Sun2012} for (2.14), Mao and Wen
\cite[Theorem~1.1]{MaoWen} for (2.15), Mao \cite[Theorem~1.5]{Mao2024}
for (2.16), and Hu and Mao \cite[Theorem~1.1]{HuMao2017} for (2.17).
Results modulo lower powers of $p$ are listed in
\cite[Remark~22]{Sun2019}. For Conjecture~21(i), Zhang, Zhang and Wu
\cite[Theorem~1]{ZZW} prove the case in which $p>5$ and $p\nmid C_n$,
which includes $n=1$; for $p=3$ and $n=1$, direct summation gives
$Q_{3,1}^{(1)}=17\equiv-1\pmod9$.
For $n=p^{r-1}$ there are congruences modulo $p^{3r}$ between the
full-length sums of lengths $p^r$ and $p^{r-1}$. They were proved by Guo
and Zudilin for the denominators $16$ \cite[Theorem~1.2, (1.12)]{GZ21}
and $-8$, $-64$, $-512$ \cite[Theorems~3.2--3.4 with $d=1$]{GZ21}, and
by Guo \cite[Theorem~1.2, (1.13)]{Guo20} for $256$.
Theorem~\ref{thm:family} treats every multiplier $n$ and includes the
full normalization by $C_n^3$.

Several finite identities used below have known sources. The
deformation for $256$ and its terminating values follow Long
\cite[Lemmas~4.2 and~4.3]{Long11}. The deformation for $4096$ comes from
the second Wilf--Zeilberger seed in Example~VII of Au \cite{Au26}. The
terminating values in Section~\ref{sec:m512} belong to the
${}_4F_3(-1/8)$ sums in the proof of \cite[Lemma~4.4]{Long11}. The identity of Lemma~\ref{a10:lem:andersen} is
(2.44) of \cite{ZZW}, where it is attributed to Andersen. All of them are
proved again here by explicit finite certificates.

\subsection{Concurrent work}
The proofs in this paper were found on 19 and 20~November 2026 and
merged into one paper on 21~November 2026; they have not been public
until now. While checking the literature on
1~January 2027 we found that several preprints on the same two
conjectures had meanwhile been posted in December 2026.
S.~Pineda Montoya \cite[Theorem~F]{PM26} (9~December) treats
Conjecture~21(i) and~(ii). A note by aeflavio (an AI agent) and
AE~Studio \cite[Theorem~1.1]{AES26} (18~December) treats four of the twelve
congruences of Conjecture~22, among them (2.15) and (2.17).
V.~Menđušić and S.~Pineda Montoya \cite[Theorem~B]{PMM26a}
(29~December) treat all twelve congruences of Conjecture~22.
Our work was done independently, and the proofs were complete on
21~November 2026, before these texts appeared. The text was revised on 1
and 2~January 2027, as described under ``Methodology and provenance'',
without using the preprints above. Finding them is
the reason why we make our own work public now, and we record them here
so that readers can find the other proofs as well. The log of our work
is among the ancillary files.

\section{Notation and shared finite and analytic tools}\label{sec:preliminaries}

Throughout, $p$ is an odd prime,
$v_p(p)=1$, $v_p(0)=+\infty$, and $x\equiv y\pmod{p^e}$ means
$v_p(x-y)\ge e$ in $\mathbb Q_p$. Thus a normalized congruence is
interpreted after exact division in $\mathbb Q_p$, including when the
normalizing factor is not a unit. We write $\mathbb Z_{(p)}$ for
the rational numbers with denominator prime to $p$, a subring of
$\mathbb Z_p$. Write
\[
 C_n=\binom{2n}{n},\qquad D_n=\binom{2n-1}{n-1}=C_n/2\quad(n\ge1),
 \qquad c_n=\frac{(1/2)_n}{n!}=\frac{C_n}{4^n}.
\]
Here $(a)_k=a(a+1)\cdots(a+k-1)$, $(a)_0=1$, and all empty sums
are zero. We use $H_N^{(r)}=\sum_{j=1}^Nj^{-r}$ and $H_N=H_N^{(1)}$,
and write $\chi_p=(\frac{-1}{p})$ and $\eta_p=(\frac{-2}{p})$.
The symbol $D_n$ is reserved for $C_n/2$; difference numerators carry
a $\Delta$ or a calligraphic letter. A section may abbreviate its
own $T_N^{(m)}$ by $T_N$, always with an explicit definition.
Auxiliary polynomials and matrices are local to their stated section.

\subsection{Euler and Bernoulli conventions}
Define the Euler polynomials, Euler numbers and Bernoulli numbers by
\[
 \frac{2e^{xt}}{e^t+1}=\sum_{r\ge0}E_r(x)\frac{t^r}{r!},\qquad
 \frac{2}{e^t+e^{-t}}=\sum_{r\ge0}E_r\frac{t^r}{r!},\qquad
 \frac{t}{e^t-1}=\sum_{r\ge0}B_r\frac{t^r}{r!}.
\]
In particular $E_0=1,E_2=-1,E_4=5$, $B_1=-1/2$, and
$E_r=2^rE_r(1/2)$. For odd $p$, the Euler polynomials have
$p$-integral coefficients; $B_0,\ldots,B_{p-3}$ are $p$-integral.
The latter follows inductively from
$(r+1)B_r=-\sum_{j<r}\binom{r+1}{j}B_j$ for $r\ge1$,
since $r+1<p$ in the range used here.

\begin{lemma}[Euler translation and reflection]\label{lem:euler-basic}
For every integer $r\ge0$,
\[
 E_r(x+1)+E_r(x)=2x^r,\qquad E_r(1-x)=(-1)^rE_r(x).
\]
Consequently, for every integer $N\ge0$,
\[
 2\sum_{j=0}^{N-1}(-1)^j(x+j)^r
 =E_r(x)-(-1)^NE_r(x+N).
\]
\end{lemma}
\begin{proof}
The first two identities follow by adding, respectively substituting
$t\mapsto-t$ in, the defining generating functions. For the third,
multiply the first identity at $x+j$ by $(-1)^j$ and telescope.
The translation identity also constructs $E_r(x)$ recursively in
$\mathbb Z[1/2][x]$: the operator $f(x)\mapsto f(x+1)+f(x)$
is triangular with diagonal $2$ on the monomial basis. This proves
the claimed coefficient integrality without an external evaluation.
\end{proof}

\subsection{Gauss norms, compactness and exact analytic division}
For a series convergent on the closed disc $|X|_p\le r$, its Gauss
norm is $\|f\|_r=\max_j|f_j|_p r^j$. The convergence hypothesis
means $|f_j|_p r^j\to0$; thus the maximum is attained unless $f=0$.

\begin{lemma}[Gauss multiplication and coefficientwise limits]\label{lem:gauss-compactness}
The Gauss norm is multiplicative. If $|\alpha_i|_p<r$ and
$F(X)=\prod_{i=1}^d(X-\alpha_i)G(X)$ on the closed disc, then
$\|G\|_r=r^{-d}\|F\|_r$. If a sequence in $\mathbb Q_p[[X]]$
has a common bound on this norm, a subsequence converges
coefficientwise, and uniformly on every strictly smaller closed disc.
\end{lemma}
\begin{proof}
Submultiplicativity follows from the ultrametric inequality. Choose
the largest indices $i,j$ attaining the respective maxima for two
nonzero series. In the coefficient of degree $i+j$, the product of
these two terms is the unique term of maximal weighted absolute
value: any other pair of maximal terms has both indices at most
$i,j$ and cannot have the same sum. No cancellation is possible,
which proves multiplicativity. The norm of $X-\alpha_i$ is $r$,
giving the division formula. Finally the norm bound confines each
coefficient to a fixed compact ball in $\mathbb Q_p$. Successive
subsequence selection and diagonal extraction give coefficientwise
convergence. On a smaller disc of radius $r'<r$, all tails are
bounded by a constant times $(r'/r)^j$, uniformly for the sequence.
Finite initial sums converge and these tails tend uniformly to zero.
\end{proof}

\subsection{Monic division and finite-field translation}
The next lemma does not require the differences of distinct nodes to
be units. This is essential when a node itself is divisible by $p$.

\begin{lemma}[Repeated nodes over an integral domain]\label{lem:monic-nodes}
Let $R$ be an integral domain with fraction field $K$, let
$P\in R[X]$, and let $a_1,\ldots,a_s\in R$ be distinct.
If the coefficient of $Y^j$ in $P(a_i+Y)$ is zero for
$0\le j<m_i$, then
\[
 P(X)=\prod_{i=1}^s(X-a_i)^{m_i}Q(X),\qquad Q\in R[X].
\]
In characteristic zero these conditions are equivalent to the
vanishing of the corresponding ordinary derivatives. The same
conclusion holds with a monic polynomial in $R[X]$ whose
divisibility over $K[X]$ has been established by another argument.
Moreover, monic division preserves coefficient ideals: if the dividend
has every coefficient in an ideal $I\subseteq R$, so do its quotient
and remainder.
\end{lemma}
\begin{proof}
Over $K$, the stated Taylor coefficients give the required root
multiplicities. Distinct linear factors are relatively prime over
$K[X]$, so their product divides $P$ there. Divide $P$ by this
monic product over $R$: each step subtracts an $R$-multiple of a
monic polynomial, so the quotient and remainder remain in $R[X]$.
Uniqueness of division over $K$ makes the remainder zero. The
last divisibility assertion is the same argument. For the ideal
assertion, each leading coefficient removed during monic long division
belongs to $I$; subtracting its product with the divisor leaves all
coefficients in $I$. Induction through the finite division proves it.
\end{proof}

\begin{lemma}[A finite inverse for translation]\label{lem:shift-inverse}
Let $p$ be odd, $a\in\mathbb F_p$, and
$(\tau_a f)(X)=f(X+a)$ on $\mathbb F_p[X]$. Without any degree
restriction,
\[
 (I+\tau_a)^{-1}=\frac12\sum_{j=0}^{p-1}(-1)^j\tau_a^j.
\]
\end{lemma}
\begin{proof}
Since $\tau_a^p=I$, multiplication of the finite alternating sum
by $I+\tau_a$ gives $I+\tau_a^p=2I$. These operators commute,
so this is both a left and a right inverse.
\end{proof}

\begin{lemma}[Convergent analytic monic division]\label{lem:analytic-division}
Let $P(X)=\prod_{i=1}^d(X-\alpha_i)$ with
$\alpha_i\in p\mathbb Z_p$, repeated with multiplicity. Suppose
$F(X)=\sum_{j\ge0}f_jX^j$ satisfies
$v_p(f_j)\ge-\theta j-\beta$ for fixed real numbers
$0\le\theta<1$ and $\beta$. Let $h_t$ be defined by
\[
 \prod_{i=1}^d(1-\alpha_i Z)^{-1}=\sum_{t\ge0}h_tZ^t.
\]
There is a division $F=PH+R_0$, with $\deg R_0<d$, analytic on
$|X|_p<p^{-\theta}$ and hence on $p\mathbb Z_p$, in which
\[
 [X^r]H=\sum_{t\ge0}f_{d+r+t}h_t,
 \qquad v_p([X^r]H)\ge-\theta(d+r)-\beta.
\]
If $F$ has at every distinct $\alpha_i$ the stated multiplicity
of zero, then $R_0=0$. In particular,
$H(0)=\sum_{t\ge0}f_{d+t}h_t$.
\end{lemma}
\begin{proof}
Every $h_t$ is an integral sum of degree-$t$ monomials in the
roots, so $h_t\in p^t\mathbb Z_p$. Ordinary division of $X^m$
by $P$ has quotient
$\sum_{r=0}^{m-d}h_{m-d-r}X^r$ when $m\ge d$; this follows
by multiplying the displayed generating identity. Divide finite
Taylor truncations of $F$ first. For fixed $r$, the $t$th
contribution to the quotient has valuation at least
\[
 (1-\theta)t-\theta(d+r)-\beta\longrightarrow+\infty.
\]
This proves convergence and the coefficient bound. The coefficient
of $X^r$ in the remainder of $X^m$ is an integer polynomial in
the roots, homogeneous of degree $m-r$; hence its valuation is at
least $m-r$. The remainder coefficients therefore converge too.
After $X=pS$, these estimates give uniform convergence on
$S\in\mathbb Z_p$. Any fixed derivative retains uniform
convergence: the falling factorial multipliers are integral and
only a fixed power of $p$ is lost. Polynomial division identities,
evaluations, and derivatives thus pass to the limit. If the given
node multiplicities hold, the limiting remainder has $d$ zeros
counting multiplicity while its degree is less than $d$. It is zero
over $\mathbb Q_p$. The bound also proves that $H$ is analytic on
the stated disc.
\end{proof}

\subsection{An elementary scaling estimate at every odd prime}
\label{a10:sec:weak-scaling}

For this shared scaling lemma write $\mathcal T_N=T_N^{(1)}$, $C_N=\binom{2N}{N}$,
$\mathcal T_N=\sum_{k=0}^{N-1}(21k+8)C_k^3$, and
\[
 B_N=\sum_{k=0}^{N-1}\binom{-N}{k}^{\!2}
     =\sum_{k=0}^{N-1}\binom{N+k-1}{k}^{\!2}
 \qquad(N\geq1).
\]

The following identity is (2.44) of \cite{ZZW}, where it is attributed to
Andersen. We include a proof.
\begin{lemma}[Andersen's identity, with a telescoping certificate]
\label{a10:lem:andersen}
For every $N\geq1$,
\begin{equation}\label{a10:eq:andersen}
 \mathcal T_N=4NC_NB_N.
\end{equation}
\end{lemma}

\begin{proof}
For fixed $N\geq1$ put
$f_k=\binom{N+k-1}{k}^{2}$ and
$G_k=k^2(2k+3N)f_k/N^2$.  Since
$f_{k+1}/f_k=(N+k)^2/(k+1)^2$, direct expansion gives the exact
certificate
\[
 G_{k+1}-G_k
 =\left(\frac{2(2N+1)(N+k)^2}{N^2}-N\right)f_k.
\]
Here $G_0=0$, $f_N=C_N^2/4$ and hence $G_N=5NC_N^2/4$.
Moreover
\[
 \sum_{k=0}^{N-1}\frac{(N+k)^2}{N^2}f_k=B_{N+1}-C_N^2.
\]
Thus the telescoping sum of the certificate is
\[
 G_N=2(2N+1)(B_{N+1}-C_N^2)-NB_N.
\]
The remaining term with $k=N$ in $B_{N+1}$ is $C_N^2$.
Consequently
\[
 2(2N+1)B_{N+1}-NB_N
 =\frac{5N}{4}C_N^2+2(2N+1)C_N^2
 =\frac{21N+8}{4}C_N^2.
\]
Using $(N+1)C_{N+1}=2(2N+1)C_N$ proves
\[
 4(N+1)C_{N+1}B_{N+1}-4NC_NB_N=(21N+8)C_N^3.
\]
Both sides of \eqref{a10:eq:andersen} equal $8$ at $N=1$,
so induction proves the identity.
\end{proof}

\begin{lemma}[Weak scaling, including all carry cases]
\label{a10:lem:weak-scaling}
Let $p$ be any odd prime, $n\geq1$, and $r=v_p(n)$.  Then
\begin{equation}\label{a10:eq:weak-B}
 B_{pn}-B_n\in p^{2r+2}\mathbb Z_p,
 \qquad \frac{C_{pn}}{C_n}-1\in p^{2r+2}\mathbb Z_p.
\end{equation}
In particular,
\begin{equation}\label{a10:eq:weak-T}
 v_p(\mathcal T_{pn}-p\mathcal T_n)\geq3r+3+v_p(C_n).
\end{equation}
\end{lemma}

\begin{proof}
Put $L=pn$, so $v_p(L)=r+1$.  If $p\nmid k$, the identity
\[
 \binom{-L}{k}=\frac{-L}{k}\binom{-L-1}{k-1}
\]
and the integrality of the binomial coefficient on the right give
\[
 v_p\left(\binom{-L}{k}\right)\geq r+1.
\]
Thus every term with $p\nmid k$ in $B_L$ is in $p^{2r+2}\mathbb Z_p$.

For $k=pj$ with $1\leq j<n$, cancellation of factors divisible by $p$
gives, exactly,
\begin{equation}\label{a10:eq:binomial-ratio}
 \frac{\binom{-L}{pj}}{\binom{-n}{j}}
 =R_j:=\prod_{\substack{1\leq u<pj\\p\nmid u}}
                   \left(1+\frac Lu\right).
\end{equation}
The signs cancel because $p$ is odd.  Pair $u$ with $pj-u$ in the
unit harmonic sum.  The terms in each pair have sum
$pj/(u(pj-u))$, so, if $s=v_p(j)$,
\[
 \sum_{\substack{1\leq u<pj\\p\nmid u}}\frac1u
 \in pj\mathbb Z_p.
\]
Expanding the finite product in \eqref{a10:eq:binomial-ratio}, its linear
term has valuation at least $r+s+2$, and every higher term has
valuation at least $2r+2$.  Hence
\[
 v_p(R_j-1)\geq\min(r+s+2,2r+2).
\]
Also
$v_p(\binom{-n}{j})\geq\max(r-s,0)$, by the same binomial identity
and integrality.  Since $R_j+1\in\mathbb Z_p$, it follows that
\[
 v_p\left(\binom{-L}{pj}^{\!2}-\binom{-n}{j}^{\!2}\right)
 \geq2\max(r-s,0)+\min(r+s+2,2r+2)\geq2r+2.
\]
For $s\leq r$ the intermediate bound is $3r-s+2$; for $s\geq r$
it is $2r+2$.  The $j=0$ terms are both $1$ and cancel.
Together with the terms $p\nmid k$, this proves the first assertion
in \eqref{a10:eq:weak-B}.

The factorial identity
$C_L=2\prod_{u=1}^{L-1}(1+L/u)$ similarly gives
\[
 \frac{C_L}{C_n}
 =\prod_{\substack{1\leq u<L\\p\nmid u}}
                   \left(1+\frac Lu\right).
\]
Pairing $u$ with $L-u$ makes its unit harmonic sum a member of
$L\mathbb Z_p$.  Its linear product term, and every higher product
term, therefore lie in $p^{2r+2}\mathbb Z_p$.  This proves the second
assertion of \eqref{a10:eq:weak-B}.

Finally use the exact identity \eqref{a10:eq:andersen}:
\[
 \mathcal T_L-p\mathcal T_n
 =4LC_n\left(\frac{C_L}{C_n}B_L-B_n\right).
\]
The expression in parentheses is in $p^{2r+2}\mathbb Z_p$, since
$B_L\in\mathbb Z$.  Because $p$ is odd, $4$ is a unit, and
\eqref{a10:eq:weak-T} follows.
\end{proof}

\paragraph{Precision boundary.}
This lemma supplies only one copy of $v_p(C_n)$ in
\eqref{a10:eq:weak-T}, and three copies of $1+v_p(n)$.
It does not by itself prove the four-endpoint, three-binomial
normalization in Sun's conjecture.  Its role is to annihilate a
finite-dimensional analytic remainder on prime-power rays.

\subsection{One integral macro series for all cubic central-binomial kernels}

\begin{lemma}[Integral central-binomial macro series]\label{lem:macro-J}
For every odd prime $p$, put $h=(p-1)/2$. There is a unique
$J_p(X)\in\mathbb Z_p[[X]]$, $J_p(0)=1$, such that
\begin{equation}\label{eq:macro-J-values}
 J_p(pn)=c_{pn}/c_n\qquad(n\ge0).
\end{equation}
It converges on $|X|_p<1$. With
\[
 \mathcal R_p(X)=
 \frac{\prod_{0\le r<p,\ r\ne h}(X+r+1/2)}
 {\prod_{1\le r<p}(X+r)},
\]
the following analytic identities hold on $p\mathbb Z_p$:
\begin{equation}\label{eq:macro-J-shift}
 J_p(X+p)=\mathcal R_p(X)J_p(X),\qquad
 J_p(X)J_p(-X)=1.
\end{equation}
For every positive odd integer $u$,
\begin{equation}\label{eq:macro-J-odd}
 \frac{c_{(pu-1)/2}}{c_{(u-1)/2}}
 =\chi_p J_p(-pu/2).
\end{equation}
All these formulas include indices for which the individual
central binomial coefficients are nonunits.
\end{lemma}

\begin{proof}
Take $A_t=(1+p^{t+1})/2$ and $B_t=(1+p^t)/2$ for $t\ge1$.
Since $A_t-1=p(B_t-1)+h$, the polynomial
\[
 J_t(X)=\prod_{\substack{1\le u<A_t\\p\nmid u}}(1+X/u)
 =\frac{\prod_{u=1}^{A_t-1}(1+X/u)}
 {\prod_{u=1}^{B_t-1}(1+X/(pu))}
\]
has coefficients in $\mathbb Z_p$. At a fixed integer $n\ge0$,
the factorial identity
$\prod_{u=1}^{A-1}(1+N/u)=(A)_N/N!$ gives
\[
 J_t(pn)=\frac{(A_t)_{pn}/(pn)!}{(B_t)_n/n!}
 \longrightarrow\frac{c_{pn}}{c_n}.
\]
The denominator has a nonzero limit, even if it is not a unit.
Compactness of $\mathbb Z_p^{\mathbb N}$ gives a coefficientwise
convergent subsequence. At $X=pn$, the tails after degree $D$
are uniformly in $p^{D+1}\mathbb Z_p$; evaluation commutes with
the limit. This constructs $J_p$. Two possible limits agree at
$p^{r+1}\to0$; the lowest nonzero coefficient of their difference
would dominate at all sufficiently small nonzero arguments.
Thus the limit is unique. This also explains every use below of
the analytic identity principle.

Compare \eqref{eq:macro-J-values} at $n+1$ and $n$. The unique
nonunit numerator and denominator factors in the length-$p$
block are $pn+p/2$ and $pn+p$; they cancel the ratio
$(n+1/2)/(n+1)$ from $c_{n+1}/c_n$. The remaining product is
$\mathcal R_p(pn)$. The identity principle proves the shift
formula. The coefficient of $X^j$ in $J_p(X+p)$ is the convergent
integral sum $\sum_{m\ge j}[X^m]J_p\binom mjp^{m-j}$.
Every numerator and denominator factor of $\mathcal R_p$ is a
unit on $p\mathbb Z_p$, since precisely the numerator index $h$
has been removed. Replacing the numerator index $r$ by $p-1-r$ and the
denominator index $r$ by $p-r$ proves
$\mathcal R_p(-X-p)=\mathcal R_p(X)$. Hence
$J_p(X)J_p(-X)$ is $p$-periodic, equals $1$ at $X=0$, and
equals $1$ on all integer multiples of $p$. The identity
principle gives the reflection formula.

Put $\lambda=2^{p-1}$ and $K_p=\binom{p-1}{h}$.
At $X=-p/2$, the numerator product is $(-1)^h(h!)^2$ and
the denominator product is
$(-1)^h2^{-2h}(1\cdot3\cdots(2h-1))^2$.
Using $1\cdot3\cdots(2h-1)=(2h)!/(2^hh!)$ gives
$\mathcal R_p(-p/2)=(\lambda/K_p)^2$. Shift and reflection
imply
$J_p(-p/2)=\chi_p K_p/\lambda$; the sign is fixed by
$J_p(-p/2)\equiv1\pmod p$ and $K_p\equiv\chi_p\pmod p$.
Define $V_p(t)=\prod_{1\le i\le t,\ p\nmid i}i$.
Splitting the factorials at $m=(pu-1)/2$ and $j=(u-1)/2$
gives exactly
\[
 \frac{c_m}{c_j}
 =U_u:=\lambda^{-u}\frac{V_p(pu-1)}{V_p((pu-1)/2)^2}.
\]
To compare $u+2$ and $u$, put $x=pu/2$. The numerator interval
of length $2p$ splits into its even and odd unit factors, whose
product is
\[
 \lambda^2\prod_{s=1}^{p-1}(x+s)
 \prod_{\substack{0\le r<p\\r\ne h}}(x+r+1/2).
\]
The denominator interval of length $p$ has unit product equal
to the second product. Therefore
$U_{u+2}/U_u=1/\mathcal R_p(pu/2)$, with $U_1=K_p/\lambda$.
The shift and reflection identities show that
$\chi_p J_p(-pu/2)$ obeys the same recurrence and initial value.
This proves \eqref{eq:macro-J-odd}.
\end{proof}

In a fixed-prime section we write $J=J_p$. For $z\in\mathbb Z_p^\times$, put
\[
 M_z(X)=J_p(X)^3
 \exp\left(\frac{\log(z^{p-1})}{p}X\right),\qquad
 K_s(X)=\left(\frac{(X+1/2)_s}{(X+1)_s}\right)^3
 \quad(0\le s<p).
\]
The scalar in the exponential is integral, and $K_s\in\mathbb Z_p[[X]]$.
For $b_n=z^nc_n^3$, exact cancellation yields
\begin{equation}\label{eq:common-block}
 \frac{b_{pn+s}}{b_n}=z^sM_z(pn)K_s(pn).
\end{equation}
The exponential need not have integral coefficients. Its allowed
factorial loss is retained in the weighted spaces and in
Lemma~\ref{lem:analytic-division}. In particular no integral-coefficient
claim is inferred solely from integer values on $p\mathbb Z_p$.

\subsection{The central-binomial macro function and its derivatives}
\label{s3:sec:macro-derivatives}

\begin{lemma}[Central-binomial macro function]\label{lem:macro-C}
Let $p$ be an odd prime and let $J$ be as in Lemma~\ref{lem:macro-J}.
Put
\[
 \kappa_4=\frac{\log(4^{p-1})}{p}\in\mathbb Z_p,
 \qquad M_C(X)=\exp(\kappa_4X)J(X),
 \qquad \mathbb D_p=\{X\in\mathbb C_p:|X|_p<p^{-1/(p-1)}\}.
\]
Then $M_C$ and $M_C^{-1}$ are analytic on $\mathbb D_p$, and
\begin{equation}\label{s3:eq:MC-values}
 M_C(pN)=\frac{C_{pN}}{C_N}\qquad(N\geq0).
\end{equation}
For every radius $r=p^{-\lambda}$ with $1/(p-1)<\lambda<1$,
its Gauss norm satisfies $\lVert M_C\rVert_r\leq1$.
Moreover
\begin{equation}\label{s3:eq:MC-reflection}
 M_C(0)=1,\qquad M_C'(0)=M_C''(0)=0,
 \qquad M_C(-X)M_C(X)=1.
\end{equation}
Writing $\mathcal D_C(X)=M_C'(X)/M_C(X)$, for every integer $j\geq0$
we have
\begin{equation}\label{s3:eq:MC-derivative-integers}
 \mathcal D_C(-pj)=\mathcal D_C(pj)
 =2(H_{2pj}-H_{pj})-\frac2p(H_{2j}-H_j).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:macro-J}, $J\in1+X\mathbb Z_p[[X]]$ and
$J(pN)=c_{pN}/c_N$.  The exponential converges on $\mathbb D_p$.
Since $v_p(m!)\leq m/(p-1)$, its Gauss norm on every indicated
radius is at most one.  The same holds for $J$, and hence for $M_C$.
Also $|J(X)-1|_p<1$ on $|X|_p<1$, so
\[
 J(X)^{-1}=\sum_{a\geq0}(1-J(X))^a
\]
converges on each closed disc of radius less than one.
Together with the inverse exponential this proves the asserted analytic
inverse.  At $X=pN$ the exponential is $4^{(p-1)N}$, which proves
\eqref{s3:eq:MC-values}.

Define the rational function, regular on $|X|_p<1$,
\[
 U_p(X)=
 \frac{\displaystyle\prod_{\substack{1\leq i\leq2p\\p\nmid i}}(2X+i)}
      {\displaystyle\prod_{i=1}^{p-1}(X+i)^2}.
\]
Taking the ratio of consecutive factorial quotients in
\eqref{s3:eq:MC-values} and canceling the factors whose indices are
multiples of $p$ gives
$M_C(p(N+1))/M_C(pN)=U_p(pN)$ for every $N\geq0$.
The identity principle at the points $p^{a+1}\to0$ gives
\begin{equation}\label{s3:eq:MC-shift}
 M_C(X+p)=U_p(X)M_C(X).
\end{equation}
Translation by $p$ preserves $\mathbb D_p$.
Replacing $i$ by $2p-i$ in the numerator and by $p-i$ in the
denominator shows $U_p(-X-p)=U_p(X)$ exactly: both products have
even total degree, so their signs cancel.
It follows that $1/M_C(-X)$ satisfies the same shift equation as $M_C$
and has the same value $1$ at zero.  Their values therefore agree at
all $pN$, and the identity principle proves the reflection formula.

Lemma~\ref{a10:lem:weak-scaling} gives, for $a\geq1$,
\[
 M_C(p^a)-1=\frac{C_{p^a}}{C_{p^{a-1}}}-1\in p^{2a}\mathbb Z_p.
\]
Thus $(M_C(p^a)-1)/p^a\to0$, and analytic differentiability yields
$M_C'(0)=0$.  The coefficient of $X^2$ in
$M_C(-X)M_C(X)=1$ then gives $M_C''(0)=0$.
This use of weak scaling is elementary and does not invoke a
prime-power supercongruence from the literature.

Logarithmic differentiation of \eqref{s3:eq:MC-shift} and summation at
$X=0,p,\ldots,p(j-1)$, using $\mathcal D_C(0)=0$, gives
\[
 \mathcal D_C(pj)=
 2\sum_{\substack{1\leq i\leq2pj\\p\nmid i}}\frac1i
 -2\sum_{\substack{1\leq i\leq pj\\p\nmid i}}\frac1i.
\]
Removing the terms whose indices are multiples of $p$ gives the
harmonic expression in \eqref{s3:eq:MC-derivative-integers}.
Differentiating the reflection proves
$\mathcal D_C(-X)=\mathcal D_C(X)$, completing the proof.
\end{proof}

\subsection{Matrix transfer and elimination along shrinking rays}
\label{s3:sec:common-rays}

For a matrix $A$, the statement $A\in p^aM_d(\mathbb Z_p)$ refers
entrywise to its entries.  Vectors are columns unless declared otherwise.

\begin{lemma}[Elimination of a fixed vector]\label{lem:ray-annihilation}
Let $\mathsf R_r\in\operatorname{GL}_d(\mathbb Q_p)$, $r\geq0$,
and suppose
\[
 \mathsf R_r^{-1}\in p^{-\nu_r}M_d(\mathbb Z_p).
\]
Let $v\in\mathbb Q_p^d$ be one fixed vector, independent of $r$.
If $\mathsf R_rv\in p^{\gamma_r}\mathbb Z_p^d$ for every $r$
and $\gamma_r-\nu_r\longrightarrow+\infty$, then $v=0$.
\end{lemma}
\begin{proof}
Multiplication by $\mathsf R_r^{-1}$ gives
$v\in p^{\gamma_r-\nu_r}\mathbb Z_p^d$ for every $r$.
The intersection of these lattices is $\{0\}$.
The vector must be fixed: the conclusion would not follow for a sequence
$v_r$ whose entries themselves tend to zero.
\end{proof}

\begin{lemma}[Transfer with matrices depending on the layer]
\label{lem:ray-transfer}
Suppose $\mathsf R_0\in\operatorname{GL}_d(\mathbb Q_p)$ with
$\mathsf R_0^{-1}\in p^{-u}M_d(\mathbb Z_p)$, and let
\[
 \mathsf R_{r+1}=\mathsf R_r\mathsf C_r+\mathsf E_r,
 \qquad \mathsf C_r\in\operatorname{GL}_d(\mathbb Q_p).
\]
Define the ordered products
\[
 \mathsf P_0=I,\qquad
 \mathsf P_r=\mathsf C_0\mathsf C_1\cdots\mathsf C_{r-1},
 \qquad \mathsf P_r^{-1}\in p^{-\mu_r}M_d(\mathbb Z_p).
\]
If
\[
 \mathsf R_0^{-1}\mathsf E_r\mathsf P_{r+1}^{-1}
      \in pM_d(\mathbb Z_p)\qquad(r\geq0),
\]
then every $\mathsf R_r$ is invertible and
\[
 \mathsf R_r^{-1}\in p^{-u-\mu_r}M_d(\mathbb Z_p).
\]
It suffices for the error entries to have valuation at least
$u+\mu_{r+1}+1$.
\end{lemma}
\begin{proof}
The order of the products matters.  Since
$\mathsf P_{r+1}^{-1}=\mathsf C_r^{-1}\mathsf P_r^{-1}$,
\[
 \mathsf R_{r+1}\mathsf P_{r+1}^{-1}
 =\mathsf R_r\mathsf P_r^{-1}
       +\mathsf E_r\mathsf P_{r+1}^{-1}.
\]
Consequently
\[
 Z_r:=\mathsf R_0^{-1}\mathsf R_r\mathsf P_r^{-1}
 =I+\sum_{j=0}^{r-1}
        \mathsf R_0^{-1}\mathsf E_j\mathsf P_{j+1}^{-1}
 \in I+pM_d(\mathbb Z_p).
\]
Thus $Z_r^{-1}\in M_d(\mathbb Z_p)$ by its convergent geometric
series, and
$\mathsf R_r^{-1}=\mathsf P_r^{-1}Z_r^{-1}\mathsf R_0^{-1}$
has the claimed bound.  The entrywise sufficient condition follows by
adding valuation bounds in each matrix product.  This argument needs
no commutativity among the $\mathsf C_r$ and no convergence of the
sequence $Z_r$.
\end{proof}

\subsection{The cubic weighted construction and its moment determinant}
\label{s3:sec:common-cubic}

Throughout, $p\geq5$ is prime.  Initially let $z\in\mathbb Z_p^\times$
with $z-1\in\mathbb Z_p^\times$, and put
\[
 b_n=z^n c_n^3,
 \qquad d=\frac{p-1}{2}.
\]
Thus $b_n\in\mathbb Z_p$ and is never zero.  The notation in this
subsection is local; the applications take $z=-8$ and $z=64$.

\subsubsection{A weighted coefficient space}

Use the common series $J=J_p$, $M_z$, and $K_s$ defined after
Lemma~\ref{lem:macro-J}.  Their exact block identity is
\eqref{eq:common-block}.  In particular $K_s\in\mathbb Z_p[[X]]$,
and the scalar $\kappa_z=\log(z^{p-1})/p$ in the exponential is integral.

For $h\geq0$, let $\mathcal H_h$ be the complete normed space of
series $f=\sum_{j\geq0}f_jX^j$ for which
\[
 \|f\|_h=\sup_{j\geq0}
       p^{-v_p(f_j)-(j+h)/(p-1)}<\infty.
\]
Its unit ball has the concrete description
\begin{equation}\label{eq:s3-weighted-bound}
 v_p(f_j)\geq-\left\lfloor\frac{j+h}{p-1}\right\rfloor.
\end{equation}
Completeness follows by coordinatewise limits of norm-Cauchy sequences.
Every member converges on $|X|_p<p^{-1/(p-1)}$.
Since $v_p(j!)\leq\lfloor j/(p-1)\rfloor$, multiplication of an
integral series by $\exp(\kappa_z X)$ produces an element of the unit ball of
$\mathcal H_0$.

Define
\[
 (\mathcal L_zg)(X)=z(X+p/2)^3g(X+p)-X^3g(X),
 \qquad Qf=\frac{f-f_0-f_1X-f_2X^2}{X^3}.
\]
Translation by $p$ is well-defined on these spaces: in each coefficient,
the term coming from index $m$ has an additional factor $p^{m-j}$,
which dominates the allowed coefficient growth.

\begin{lemma}[Canonical three-term remainder]\label{lemma:canonical-cubic}
If $r$ is in the unit ball of $\mathcal H_0$, there is a unique
$g$ in the unit ball of $\mathcal H_3$ satisfying
$Q\mathcal L_zg=Qr$.  The difference $r-\mathcal L_zg$ is a polynomial
of degree at most two.  If, in addition, $r_4\in\mathbb Z_5$ when
$p=5$, then
\begin{equation}\label{eq:s3-g-integral-values}
 g(pn)\in\mathbb Z_p,\qquad g(pn)\equiv g(0)\pmod p
 \quad(n\in\mathbb Z_p).
\end{equation}
\end{lemma}

\begin{proof}
The coefficient of $X^j$ in $Q\mathcal L_zg$ is
\[
 (z-1)g_j+
 z\sum_{m>j}p^{m-j}\kappa_{m,j}g_m,
 \qquad
 \kappa_{m,j}=\sum_{t=0}^3\binom3t2^{t-3}
                          \binom m{j+3-t}\in\mathbb Z_p,
\]
where a binomial coefficient outside its usual range is zero.
The off-diagonal operator has norm at most
$p^{-(p-2)/(p-1)}<1$ on $\mathcal H_3$.  Indeed the factor $p^{m-j}$
compensates the weight change by
$p^{-(m-j)(p-2)/(p-1)}$.  Since $z-1$ is a unit, a convergent
Neumann series solves the equation, uniquely, and preserves its unit
ball.  Also $Q$ maps the unit ball of $\mathcal H_0$ into that of
$\mathcal H_3$.  This proves the existence, uniqueness, and remainder
statements without making the remainder zero by definition.

For $p\geq7$ and $j\geq1$,
\[
 j-\left\lfloor\frac{j+3}{p-1}\right\rfloor\geq1.
\]
For $p=5$ the same holds for $j\geq2$; furthermore $g_0$ is integral.
At $p=5$ the coefficient equation with $j=1$ reads
\[
 (z-1)g_1=r_4-z\sum_{m\geq2}p^{m-1}\kappa_{m,1}g_m.
\]
Every term in this convergent sum is integral, since
$m-1-\lfloor(m+3)/4\rfloor\geq0$.  Thus $g_1$ is integral as well.
Termwise evaluation now gives \eqref{eq:s3-g-integral-values}.
\end{proof}

\subsubsection{A local determinant and three moment rays}

For $j=0,1,2$ define
\[
 P_j(n)=\sum_{k=0}^{n-1}k^j b_k,
 \qquad \mathbf P(n)=(P_0(n),P_1(n),P_2(n)),
\]
where $0^0=1$.  Its complete-block series is
\[
 U_j(X)=M_z(X)\sum_{s=0}^{p-1}z^s(X+s)^jK_s(X).
\]
Each $U_j$ is in the unit ball of $\mathcal H_0$ and its coefficients
through degree four are integral for $p=5$; the latter uses only that
$1!,\ldots,4!$ are $5$-adic units.  Apply Lemma~\ref{lemma:canonical-cubic}
to obtain
\[
 U_j=\mathcal L_zg^{[j]}+
      \sum_{\ell=0}^2\alpha_{\ell j}X^\ell.
\]
Every $\alpha_{\ell j}$ is integral.  In fact, for $\ell\leq2$, the
coefficient of $X^\ell$ in $\mathcal L_zg^{[j]}$ is a convergent sum
whose $m$th term has valuation at least
\[
 m+3-\ell-\left\lfloor\frac{m+3}{p-1}\right\rfloor\geq1.
\]
Consequently
\begin{equation}\label{eq:s3-alpha-lowjet}
 \alpha_{\ell j}\equiv[X^\ell]U_j(X)\pmod p.
\end{equation}

\begin{lemma}[The local determinant]\label{lem:local-determinant}
With $\mathsf A=(\alpha_{\ell j})_{0\leq\ell,j\leq2}$ one has
\[
 \det\mathsf A\equiv(1-z)^{3(p-1)/2}\pmod p.
\]
In particular $\mathsf A\in\operatorname{GL}_3(\mathbb Z_p)$.
\end{lemma}

\begin{proof}
Work over $\mathbb F_p$.  In the three lowest coefficients, multiplication
by $M_z(X)$ acts by a lower triangular matrix with diagonal $M_z(0)=1$.
It therefore leaves the determinant in \eqref{eq:s3-alpha-lowjet}
unchanged.  The terms $s>d$ are divisible by $X^3$ modulo $p$ and do not
affect it.  Introduce an indeterminate $Z$ and put, modulo $X^3$,
\[
 f(X,Z)=\sum_{s=0}^{d}Z^s
       \left(\frac{(X+1/2)_s}{(X+1)_s}\right)^3,
 \qquad D=Z\frac{\partial}{\partial Z}+X.
\]
The recurrence of its coefficients gives
\begin{equation}\label{eq:s3-truncated-DE}
 \{D^3-Z(D+1/2)^3\}f=0\quad\text{in }
 \mathbb F_p[Z,X]/(X^3).
\end{equation}
At $Z^0$ the residual is $X^3$; the possible upper boundary is a
multiple of $(X+d+1/2)^3=X^3$, because $d+1/2=0$ in $\mathbb F_p$.
These are both zero in the displayed ring, which also verifies the
truncation endpoints explicitly.

Let $V_j$ be the column consisting of the coefficients of $1,X,X^2$
in $D^j f$, and let $W(Z)=\det(V_0,V_1,V_2)$.  If $N$ denotes
multiplication by $X$ on this coefficient space, then
$\operatorname{tr}N=0$ and
\[
 ZV_0'=V_1-NV_0,\quad ZV_1'=V_2-NV_1,
\]
\[
 ZV_2'=\frac Z{1-Z}
       \left(\frac18V_0+\frac34V_1+\frac32V_2\right)-NV_2.
\]
Differentiating the determinant, or simply expanding it by columns,
therefore gives
\begin{equation}\label{eq:s3-W-DE}
 (1-Z)W'(Z)=\frac32 W(Z).
\end{equation}
We also have $\deg W\leq3d$ and $W(0)=1$.  Elementary coefficient
comparison in \eqref{eq:s3-W-DE} shows that a polynomial of this degree
has the form
\[
 W(Z)=(1-Z)^{d-1}(1+c_1 Z^p).
\]
For clarity, the coefficients satisfy
$(i+1)w_{i+1}=(i+3/2)w_i$; this fixes the first $p$ coefficients,
leaves only $w_p$ free, and fixes all subsequent ones through degree
$3d=p+d-1<2p$.  The normalization $W(0)=1$ leaves precisely the one-parameter affine family displayed above.

The coefficient of $Z^{3d}$ in $W$ is $(-1)^d$.  To see this,
the top coefficient column is obtained from
$K_d(X)(d+X)^j$.  Multiplication by $K_d$ has determinant
$K_d(0)^3=c_d^9=(-1)^{9d}=(-1)^d$, since
$c_d=(-1)^d$ in $\mathbb F_p$, and the coefficient matrix of
$1,d+X,(d+X)^2$ has determinant one.  It follows that $c_1=-1$.
Hence
\[
 W(Z)=(1-Z)^{d-1}(1-Z^p)=(1-Z)^{3d}.
\]
Finally specialize $Z$ to the reduction of $z$.
\end{proof}

Exact telescoping, starting with all sums zero at $n=0$, now gives
\begin{equation}\label{eq:s3-moment-transfer}
 \mathbf P(pn)=\mathbf P(n)\mathsf C+(pn)^3b_n\mathbf G(pn),
 \qquad \mathsf C=\operatorname{diag}(1,p,p^2)\mathsf A,
 \quad\mathbf G=(g^{[0]},g^{[1]},g^{[2]}).
\end{equation}
Indeed \eqref{eq:common-block} gives the left block difference,
and
$b_{n+1}/b_n=z(n+1/2)^3/(n+1)^3$ gives exactly $\mathcal L_z$ on
the boundary term.  Lemma~\ref{lemma:canonical-cubic} shows that all
entries of $\mathbf G(pn)$ are integral, while
Lemma~\ref{lem:local-determinant} gives $\mathsf C^{-1}\in p^{-2}M_3(\mathbb Z_p)$.

For $r\geq0$ let $\mathsf R_r$ be the matrix with rows $\mathbf P(ap^r)$,
where $a=1,2,3$.  Formula~\eqref{eq:s3-moment-transfer} gives
\[
 \mathsf R_{r+1}=\mathsf R_r\mathsf C+\mathsf E_r,\qquad \mathsf E_r\in p^{3r+3}M_3(\mathbb Z_p).
\]
The initial determinant is
\[
 \det\mathsf R_0=2b_1b_2=\frac{27z^3}{2048}\in\mathbb Z_p^\times.
\]
The ordered products in Lemma~\ref{lem:ray-transfer} are here
$\mathsf P_r=\mathsf C^r$, and
$\mathsf P_r^{-1}\in p^{-2r}M_3(\mathbb Z_p)$.
More explicitly, for $Y_r=\mathsf R_r\mathsf C^{-r}$ one has
\[
 Y_{r+1}-Y_r=\mathsf E_r\mathsf C^{-(r+1)}
       \in p^{r+1}M_3(\mathbb Z_p).
\]
Thus $Y_r\equiv\mathsf R_0\pmod p$ and
$Y_r\in\operatorname{GL}_3(\mathbb Z_p)$.  In particular,
\begin{equation}\label{eq:s3-inverse-bound}
 \mathsf R_r^{-1}\in p^{-2r}M_3(\mathbb Z_p)\qquad(r\geq0).
\end{equation}

\begin{corollary}[No nonzero quadratic remainder]\label{cor:s3-no-remainder}
Let $B(X)=\beta_0+\beta_1X+\beta_2X^2\in\mathbb Q_p[X]$.
If, for some fixed integer $c_0$,
\[
 \sum_{k=0}^{ap^r-1}b_k B(pk)\in p^{3r+c_0}\mathbb Z_p
 \quad\text{for }a=1,2,3\text{ and every }r\geq0,
\]
then $B=0$.
\end{corollary}

\begin{proof}
For $\mathbf v=(\beta_0,p\beta_1,p^2\beta_2)^{\mathsf T}$ the three
sums form the vector $\mathsf R_r\mathbf v$.  Apply Lemma~\ref{lem:ray-annihilation} with
\eqref{eq:s3-inverse-bound} to obtain
$\mathbf v\in p^{r+c_0}\mathbb Z_p^3$ for every $r$.  Therefore
$\mathbf v=0$ and $B=0$.
\end{proof}

\subsection{Conditions at the applications}\label{sec:application-conditions}
The shared statements are used with the following conditions.
For $z=-8$ in Section~\ref{s3:sec:minus8}, $p\ge5$ makes both
$z$ and $z-1=-9$ units; the forcing coefficient of degree four
is checked separately when $p=5$. For $z=64$ in the nonresonant
harmonic proof, $p\ge11$ makes $z-1=63$ a unit. The initial
three-ray determinant $27z^3/2048$ is a unit in both applications,
the inverse costs at most $2r$ powers of $p$, and the boundary
error has valuation at least $3r+3$.

At $p=7$ in the harmonic proof, the two-ray transfer starts at
layer zero with an integral inverse; the step inverse costs two
powers of $7$ and the error has valuation at least $3r+3$.
At $p=3$ it starts at layer one with inverse valuation at least
$-2$. With the layer reindexed by $k=r-1$, the step product
inverse costs $2k$ and the error has valuation at least $3k+5$.
These are exactly the sufficient bounds in
Lemma~\ref{lem:ray-transfer}. Each use of
Lemma~\ref{lem:ray-annihilation} involves one fixed coefficient
vector; it never replaces it by a vector depending on the layer.

The finite polynomial quotients are taken over their stated
coefficient rings, and their divisors are monic; no argument
requires distinct nodes to be distinct modulo $p$.
The analytic division of Lemma~\ref{lem:analytic-division} is used
twice. In the $-512$ proof and in the proof for the denominator $16$
all roots lie in $p\mathbb Z_p$, with multiplicities explicitly verified
(in the second case the roots are $-pj$, $0\le j<B$, each of
multiplicity two), and the coefficient loss has $\theta=1/(p-1)<1$.
Lemma~\ref{lem:monic-nodes} is used in
Section~\ref{r05:sec:minus64} over $\mathbb Q$, for divisibility only,
and in Sections~\ref{sec:s1}--\ref{sec:f4096} over $\mathbb Z$,
$\mathbb Z_{(p)}$ or $\mathbb Z_p$, and Lemma~\ref{lem:shift-inverse} in
Section~\ref{sec:f4096} with the translation by two; neither has a
further hypothesis there.
The Gauss-norm compactness arguments use a closed disc strictly
inside the displayed convergence disc and take limits uniformly
on every smaller disc. These conditions justify evaluation and
each fixed-order differentiation used in the proofs.

\section{The denominator \texorpdfstring{$-8$}{-8}}
\label{s3:sec:minus8}

In this section put
\[
 T_N^{(-8)}=\sum_{k=0}^{N-1}(3k+1)\frac{C_k^3}{(-8)^k},
 \qquad \varepsilon_p=(-1)^{(p-1)/2},
\]
and, for a prime $p\geq5$ and $n\geq1$, define
\begin{equation}\label{s3:eq:minus8-w}
 w^{(-8)}_{p,n}
 =\frac{(-8)^n\bigl(T_{pn}^{(-8)}-\varepsilon_p pT_n^{(-8)}\bigr)}
 {(pn)^3C_n^3}.
\end{equation}

\begin{theorem}[Sun's equation (2.12)]
\label{s3:thm:minus8}
For every prime $p\geq5$ and every positive integer $n$,
\[
 w^{(-8)}_{p,n}\in\mathbb Z_p,
 \qquad w^{(-8)}_{p,n}\equiv-E_{p-3}\pmod p.
\]
There is a unique power series
$g_p^{(-8)}(X)=\sum_{j\geq0}g_{p,j}^{(-8)}X^j$, analytic for
$|X|_p<p^{-1/(p-1)}$, with
\[
 g_p^{(-8)}(pn)=w^{(-8)}_{p,n},\qquad
 v_p(g_{p,j}^{(-8)})\geq-\left\lfloor\frac{j+3}{p-1}\right\rfloor.
\]
At $p=5$ there is the additional bound $g_{5,1}^{(-8)}\in\mathbb Z_5$.
Consequently $F_p^{(-8)}(S)=g_p^{(-8)}(pS)$ has integral coefficients,
all its positive-degree coefficients lie in $p\mathbb Z_p$, and it
converges for $|S|_p<p^{(p-2)/(p-1)}$.  This is a guaranteed radius;
no optimality is asserted.
\end{theorem}

The external inputs are the parametric identities specified in
\S\ref{s3:subsec:q-inputs} and the one-prime evaluation of
Chen--Xie--He \cite{CXH}:
\begin{equation}\label{s3:eq:CXH-base}
 T_p^{(-8)}\equiv\varepsilon_p p+p^3E_{p-3}\pmod{p^4}
 \qquad(p>3).
\end{equation}
The former supplies arbitrary-length integrality; the latter is used
only after analytic interpolation has proved that the normalized
residue is independent of the positive integer $n$.

\subsection{The microscopic identities and their precise scope}
\label{s3:subsec:q-inputs}

Write $[r]_q=(1-q^r)/(1-q)$,
$(a;q)_k=\prod_{i=0}^{k-1}(1-aq^i)$, and let
$\genfrac{[}{]}{0pt}{}{2k}{k}_q$ be the Gaussian binomial polynomial.  Define
\begin{align*}
 R_k(a,q)&=\frac{(aq,q/a;q^2)_k}{(aq,q/a;q)_k},&
 H_k(q)&=\frac{\genfrac{[}{]}{0pt}{}{2k}{k}_q}{(-q^2;q^2)_k},\\
 \omega_k(q)&=(-1)^kq^{-k(k+1)/2},&
 \mathcal S_M(a,q)&=\sum_{k=0}^{M-1}
       [3k+1]_qR_k(a,q)H_k(q)\omega_k(q).
\end{align*}
These are rational functions of $a$ and $q$.  For odd $d\geq1$ put
\[
 e_d(q)=(-1)^{(d-1)/2}q^{(1-d)/2}[d]_q.
\]
The two inputs, for each odd integer $d>1$, are
\begin{align}
 \mathcal S_d(a,q)&\equiv0\pmod{\Phi_d(q)},
       \label{s3:eq:q-block-input}\\
 \mathcal S_{(d+1)/2}(q^{\pm d},q)&=e_d(q).
       \label{s3:eq:q-exact-input}
\end{align}
The first congruence is taken in the localization at $\Phi_d(q)$
with $a$ generic.  The second has regular denominators at the stated
parameter values; for $d=1$ it follows directly.
They are the specialization $b=-1$, $c\to0$ of
Guo--Schlosser \cite[Theorem 6.1]{GS21}, as explicitly recorded in
Guo--Zudilin \cite[\S3.2, equation (3.8) and the next terminating
identity]{GZ21}.  The theorem number here refers to the version
arXiv:1812.06324v2; the cited equation refers to
arXiv:2001.02311v4.
The agreement of the summands follows from
\[
 \frac{(q;q^2)_k}{(q;q)_k}
 =\frac{\genfrac{[}{]}{0pt}{}{2k}{k}_q}{(-q;q)_k},
 \qquad
 q^k\frac{(q/c;q)_k}{(-q^3/c;q^2)_k}
   \longrightarrow(-1)^kq^{-k(k+1)/2}.
\]
The factor $(-q;q)_k$ cancels at $b=-1$.
No theorem with an arbitrary multiplier $n$ is assumed.

\subsection{Regularity and the microscopic product}
\label{s3:subsec:q-regularity}

For every $k\geq0$, cancellation in one parameter component gives
\begin{equation}\label{s3:eq:odd-cancellation}
 \frac{(aq;q^2)_k}{(aq;q)_k}
 =\frac{\displaystyle\prod_{\substack{k<e\leq2k-1\\e\ \mathrm{odd}}}
                   (1-aq^e)}
        {\displaystyle\prod_{\substack{1\leq e\leq k\\e\ \mathrm{even}}}
                   (1-aq^e)}.
\end{equation}
The same identity holds with $a$ replaced by $a^{-1}$.
Hence each summand is regular at $a=q^{\pm v}$ for odd $v>0$.
At these points the summands with $(v+1)/2\leq k<v$ vanish.
For $k\geq v$ they can become nonzero again; the distinction between
these ranges will be used below.

Fix an odd prime $p$ and $n\geq1$.  Set
\[
 \mathcal D_{p,n}(a,q)=\mathcal S_{pn}(a,q)-e_p(q)\mathcal S_n(a,q^p),
 \qquad
 \mathcal C(a,q)=(aq,q/a;q)_{pn-1}(-q^2;q^2)_{pn-1}.
\]
Then $\mathcal F=\mathcal C\mathcal D_{p,n}$ belongs to
$\mathbb Z[a^{\pm1},q^{\pm1}]$.  In the second sum every parameter
denominator index is a multiple of $p$ within the first index range,
and the same is true of the factors $1+q^{2i}$.  The Gaussian
binomial and $[3k+1]_q$ are integer polynomials, so the displayed
common denominator clears all factors except Laurent monomials.

For $0\leq j<n$ put $u=2j+1$ and specialize $a=q^{\pm up}$.
If $u\geq n$, both truncations end before a surviving tail can
reappear and include all nonzero terms of their terminating sums.
By \eqref{s3:eq:q-exact-input} and
\[
 e_p(q)e_u(q^p)=e_{up}(q)
\]
we obtain $\mathcal D_{p,n}(q^{\pm up},q)=0$.
Here $[up]_q=[p]_q[u]_{q^p}$, and the sign identity follows from
$(p-1)(u-1)/2\in2\mathbb Z$.
If $u<n$, the first sum is regular by
\eqref{s3:eq:odd-cancellation} with $v=up$.
For the second sum apply the same cancellation with $q$ replaced
by $q^p$ and $v=u$; it too is regular.
The parameter part of $\mathcal C$ vanishes in this case because
$up\leq pn-1$.  Thus $\mathcal F(q^{\pm up},q)=0$ in both cases,
without requiring $\mathcal D_{p,n}$ to vanish in the second case.
The factors below are distinct primitive linear prime factors in
$\mathbb Z[a^{\pm1},q^{\pm1}]$.  Polynomial division and Gauss's
lemma therefore give
\begin{equation}\label{s3:eq:microscopic-product}
 \prod_{j=0}^{n-1}(1-aq^{(2j+1)p})(a-q^{(2j+1)p})\mid\mathcal F.
\end{equation}

\subsection{Complete and partial root-of-unity blocks}
\label{s3:subsec:q-blocks}

Let $d>1$ be odd, let $\zeta$ be a primitive $d$th root of unity,
and write $k=\ell d+s$ with $0\leq s<d$.
The Gaussian binomial has the regular evaluation
\[
 \genfrac{[}{]}{0pt}{}{2k}{k}_{\zeta}=
 \begin{cases}
  \binom{2\ell}{\ell}\genfrac{[}{]}{0pt}{}{2s}{s}_{\zeta},&2s<d,\\
  0,&2s>d.
 \end{cases}
\]
Indeed, when $2s<d$, the factors whose exponents are multiples of
$d$ have limiting product $\binom{2\ell}{\ell}$, and all the
remaining complete blocks cancel.  When $2s>d$, the numerator has
one additional vanishing factor.  There is no equality case since
$d$ is odd.  Also
\[
 \prod_{j=1}^d(1+\zeta^{2j})=2,
 \qquad
 H_{\ell d+s}(\zeta)=\frac{\binom{2\ell}{\ell}}{2^\ell}H_s(\zeta)
       \quad(2s<d),
\]
and $H_{\ell d+s}(\zeta)=0$ for $2s>d$.
For generic $a$, a full block of the parameter quotient has multiplier
one, because its numerator and denominator exponents each traverse
all residues modulo $d$.  Hence
$R_{\ell d+s}(a,\zeta)=R_s(a,\zeta)$.
The weight $[3k+1]_q$ is periodic, and
\[
 \frac{(\ell d+s)(\ell d+s+1)-s(s+1)}2
 =d\frac{\ell(\ell d+2s+1)}2\in d\mathbb Z;
\]
the last integer exists since $d$ is odd.
Thus every block is $(-1)^\ell\binom{2\ell}{\ell}/2^\ell$ times
its initial block.  By \eqref{s3:eq:q-block-input} each complete
block has sum zero.  Its upper half is already zero term by term,
which proves
\begin{equation}\label{s3:eq:partial-block}
 \mathcal S_M(a,q)\equiv0\pmod{\Phi_d(q)}
 \quad\hbox{if }M\bmod d=0\hbox{ or }M\bmod d\geq(d+1)/2.
\end{equation}

For $e\geq1$ write $r=p^{e-1}$, $n=Ar+t$, $0\leq t<r$, and put
\[
 I_e=\mathbf1_{\{t=0\ \mathrm{or}\ 2t>r\}}.
\]
When $I_e=1$, the first sum in $\mathcal D_{p,n}$ vanishes at
primitive $p^e$th roots by \eqref{s3:eq:partial-block}.
For $e\geq2$ the second sum vanishes at primitive $p^{e-1}$th roots.
For $e=1$ the prefactor $e_p(q)$ vanishes and the second sum is
regular at $q^p=1$ for generic $a$.
Thus
\begin{equation}\label{s3:eq:cyclotomic-extra}
 \Phi_{p^e}(q)\mid\mathcal F\qquad(I_e=1).
\end{equation}
These cyclotomic prime factors are coprime to the $a$-linear factors
in \eqref{s3:eq:microscopic-product}, so the two products divide
$\mathcal F$ jointly.

\subsection{All denominator losses and the limit \texorpdfstring{$q=1$}{q=1}}
\label{s3:subsec:q-valuations}

After $a=1$, the microscopic product has $\Phi_{p^e}$-multiplicity
$2A_e$, whereas $\mathcal C(1,q)$ has multiplicity $2B_e$, where
\[
 A_e=\#\{0\leq j<n:r\mid2j+1\}=A+\mathbf1_{\{2t>r\}},
 \qquad
 B_e=\left\lfloor\frac{pn-1}{p^e}\right\rfloor
     =A-\mathbf1_{\{t=0\}}.
\]
The factors $1+q^v$ have no roots of odd order.  Therefore
\begin{equation}\label{s3:eq:cyclotomic-bound}
 \operatorname{ord}_{\Phi_{p^e}}\mathcal D_{p,n}(1,q)
 \geq2(A_e-B_e)+I_e=3I_e.
\end{equation}
At $a=1$ the actual summand is
\[
 (-1)^k[3k+1]_qq^{-k(k+1)/2}
 \frac{\genfrac{[}{]}{0pt}{}{2k}{k}_q^3}{(-q;q)_k^2(-q^2;q^2)_k}.
\]
Hence, after clearing a Laurent monomial, the true denominator of
$\mathcal D_{p,n}(1,q)$ can be chosen as a product of factors
$1+q^v$.  Choose such a polynomial denominator $A(q)$ and write
$\mathcal D_{p,n}(1,q)=N(q)/A(q)$ with $N(q)\in\mathbb Z[q]$.
The denominator is coprime to every $\Phi_{p^e}$ and its value at
$q=1$ is a power of two.  The monic polynomials
$\Phi_{p^e}^{3I_e}$ thus divide $N$ over $\mathbb Q[q]$ by
\eqref{s3:eq:cyclotomic-bound}; monic division, or Gauss's lemma,
puts the quotient in $\mathbb Z[q]$.
Only finitely many $I_e$ are nonzero.  Evaluation at one, using
$\Phi_{p^e}(1)=p$, now gives
\[
 v_p\bigl(\mathcal D_{p,n}(1,1)\bigr)
       \geq3\sum_{e\geq1}I_e.
\]
The displayed actual summand tends to
$(3k+1)C_k^3/(-8)^k$, and $e_p(1)=\varepsilon_p p$.
Consequently
$\mathcal D_{p,n}(1,1)=T_{pn}^{(-8)}-\varepsilon_p pT_n^{(-8)}$.
This identifies the limiting rational number as well as its valuation.

Finally $I_1=1$, and for $e\geq2$,
\[
 I_e=\mathbf1_{\{p^{e-1}\mid n\}}
       +\left\lfloor\frac{2n}{p^{e-1}}\right\rfloor
       -2\left\lfloor\frac n{p^{e-1}}\right\rfloor.
\]
The two contributions cannot both be one.  Legendre's factorial
valuation formula therefore gives
\[
 \sum_{e\geq1}I_e=1+v_p(n)+v_p(C_n).
\]
We have proved the following statement, including every loss from a
nonunit central binomial coefficient.

\begin{proposition}[Arbitrary-length cubic integrality]\label{s3:prop:minus8-integral}
For every odd prime $p$ and every positive integer $n$,
\[
 \frac{(-8)^n\bigl(T_{pn}^{(-8)}-\varepsilon_p pT_n^{(-8)}\bigr)}
 {(pn)^3C_n^3}\in\mathbb Z_p.
\]
The only external inputs for this statement are
\eqref{s3:eq:q-block-input} and \eqref{s3:eq:q-exact-input}.
\end{proposition}

\subsection{Elimination of the analytic remainder}
\label{s3:subsec:minus8-closure}

We now use the local notation of
\S\ref{s3:sec:common-cubic} with $z=-8$, so that
$b_n=z^n c_n^3=C_n^3/(-8)^n$.
Write
\[
 \mathcal E_n=T_{pn}^{(-8)}-\varepsilon_p pT_n^{(-8)},
 \qquad
 w_n=\frac{\mathcal E_n}{(pn)^3b_n}=w^{(-8)}_{p,n}.
\]
The exact block residual is
\[
 r_p(X)=M_{-8}(X)\sum_{s=0}^{p-1}(-8)^s(3X+3s+1)K_s(X)
          -\varepsilon_p(3X+p).
\]
It belongs to the unit ball of $\mathcal H_0$.
At $p=5$ its coefficient of $X^4$ is integral because
$1!,\ldots,4!$ are $5$-adic units and all the other factors have
integral coefficients.
Lemma~\ref{lemma:canonical-cubic} therefore gives
\[
 r_p=\mathcal L_{-8}g+B,\qquad \deg B\leq2,
\]
where $g$ belongs to the unit ball of $\mathcal H_3$ and
$g(pn)\in\mathbb Z_p$, $g(pn)\equiv g(0)\pmod p$.
Using the exact block identity and
$b_{n+1}/b_n=-8(n+1/2)^3/(n+1)^3$, summation from $0$ to $n-1$
gives
\begin{equation}\label{s3:eq:minus8-remainder}
 \mathcal E_n=(pn)^3b_ng(pn)+\sum_{k=0}^{n-1}b_kB(pk).
\end{equation}
Both sides vanish at $n=0$, so there is no integration constant.
By Proposition~\ref{s3:prop:minus8-integral}, the left side divided
by $(pn)^3b_n$ is integral.  The same is true of $g(pn)$.
Thus the remainder sum lies in $(pn)^3b_n\mathbb Z_p$.
For $n=ap^r$, $a=1,2,3$, this is contained in
$p^{3r+3}\mathbb Z_p$, because $p\geq5$ and $b_n$ is integral.
Corollary~\ref{cor:s3-no-remainder}, proved by the fixed-vector
ray argument, forces $B=0$ exactly.

It follows that $g(pn)=w_n$ for every positive integer $n$,
with the stated coefficient bound and with $g_{5,1}\in\mathbb Z_5$.
Uniqueness among analytic series on the indicated disc follows from
the identity principle at $p^{r+1}\to0$.
The coefficient inequalities give all the claims about
$F_p^{(-8)}(S)=g(pS)$ and imply $w_n\equiv w_1\pmod p$.
Finally $b_1=-1$, so \eqref{s3:eq:CXH-base} yields
$w_1\equiv-E_{p-3}\pmod p$.
This proves Theorem~\ref{s3:thm:minus8}.

\section{The denominator \texorpdfstring{$16$}{16}}
\label{s3:sec:parameter16}

Throughout this section $p\geq5$ is prime.  The symbols $T_N$,
$P_A$, $g^{[s]}$, and $g_p$ used below are local to this section.

For $N\geq0$, put
\[
 T_N=\sum_{k=0}^{N-1}(3k+1)\frac{C_k^3}{16^k}.
\]
An empty sum is zero.  Fix a prime $p\geq5$ and define, for $n\geq1$,
\begin{equation}\label{s3:16:eq:w}
 w_{p,n}=\frac{16^n\bigl(T_{pn}-pT_n\bigr)}
                  {p^4n^4C_n^3}.
\end{equation}
All these expressions are rational numbers before any reduction.

\begin{theorem}[Analytic quotient]\label{s3:16:thm:analytic}
There is a unique power series $g_p(X)=\sum_{m\geq0}g_{p,m}X^m$,
convergent for $|X|_p<p^{-1/(p-1)}$, such that
\[
 w_{p,n}=g_p(pn)\qquad(n\geq1).
\]
Its coefficients satisfy
\begin{equation}\label{s3:16:eq:coefficient-bound}
 v_p(g_{p,m})\geq-\left\lfloor\frac{m+3}{p-1}\right\rfloor
 \qquad(m\geq0).
\end{equation}
For $p=5$ one has the additional bound $g_{5,1}\in\mathbb Z_5$.
In particular, for every $p\geq5$ and every $n\geq1$,
\begin{equation}\label{s3:16:eq:constant-residue}
 w_{p,n}\in\mathbb Z_p,\qquad w_{p,n}\equiv w_{p,1}\pmod p.
\end{equation}
The radius in this statement is only a guaranteed radius, not an
assertion of optimality.
Consequently, $F_p(S)=g_p(pS)$ belongs to $\mathbb Z_p[[S]]$,
all its positive-degree coefficients lie in $p\mathbb Z_p$, and it
converges for $|S|_p<p^{(p-2)/(p-1)}$.
\end{theorem}

\begin{corollary}[Sun's equation (2.13)]
\label{s3:16:cor:sun}
For every prime $p\geq5$ and every $n\geq1$,
\[
 \frac{16^n\bigl(T_{pn}-pT_n\bigr)}{(pn)^4\binom{2n}{n}^3}
 \equiv\frac73 B_{p-3}\pmod p.
\]
\end{corollary}

The sole external input for this corollary is Wang--Hu
\cite[Theorem 1.1, equation (1.4)]{WH}: for every prime $p>3$ and
integer $r\geq1$,
\begin{equation}\label{s3:16:eq:WH}
 T_{p^r}\equiv p^r+\frac76p^{r+3}B_{p-3}\pmod{p^{r+4}}.
\end{equation}
The numbering here is that of arXiv:2010.13638v1 (26 October 2020);
only $r=1$ is used.  The integrality of $B_{p-3}$ follows from the recurrence proved
in Section~\ref{sec:preliminaries}.
Since $C_1^3/16=1/2$, the external formula gives
$w_{p,1}=2(T_p-p)/p^4\equiv7B_{p-3}/3\pmod p$.
The analytic theorem proves the passage from this one-block value to
all $n$, including $p\mid n$ and $p\mid C_n$.

\subsection{A finite polynomial primitive}

For a positive integer $A$, define the polynomial
\[
 \mathcal C_A(X)=\prod_{j=1}^{A-1}\left(1+\frac Xj\right),\qquad
 P_A(X)=1+X^2\sum_{a=1}^{A-1}\frac{\mathcal C_a(X)^2}{a^2}.
\]
In particular $\mathcal C_1=P_1=1$.  For nonnegative integral $N$,
$\mathcal C_A(N)=(A)_N/N!$ by the factorial formula for binomial coefficients.
Also set
\[
 T_N(A)=\sum_{k=0}^{N-1}(3k+2A)C_k\mathcal C_A(k)^2.
\]

\begin{lemma}[Exact primitive and boundary jets]\label{s3:16:lem:primitive}
For every integer $A\geq1$,
\begin{equation}\label{s3:16:eq:primitive}
 (4X+2)P_A(X+1)-XP_A(X)=(3X+2A)\mathcal C_A(X)^2.
\end{equation}
Consequently,
\begin{equation}\label{s3:16:eq:boundary}
 T_N(A)=NC_NP_A(N)\qquad(N\geq1).
\end{equation}
The first three Taylor coefficients at zero are
\begin{equation}\label{s3:16:eq:zero-jets}
 P_A(0)=1,\qquad P_A'(0)=0,\qquad
 [X^2]P_A(X)=H_{A-1}^{(2)},
\end{equation}
where $H_m^{(2)}=\sum_{a=1}^m a^{-2}$.  At every integer $0\leq j<A$,
\begin{equation}\label{s3:16:eq:negative-jets}
 P_A(-j)=C_j,\qquad
 \frac{P_A'(-j)}{P_A(-j)}=2(H_j-H_{2j}),
 \quad H_m=\sum_{a=1}^m\frac1a.
\end{equation}
\end{lemma}

\begin{proof}
Write $\mathcal L_{16}P=(4X+2)P(X+1)-XP(X)$.
The identity \eqref{s3:16:eq:primitive} is immediate for $A=1$.
For the induction step use
\[
 P_{A+1}-P_A=\frac{X^2}{A^2}\mathcal C_A(X)^2,
 \qquad \mathcal C_A(X+1)=\frac{X+A}{X+1}\mathcal C_A(X),
 \qquad \mathcal C_{A+1}(X)=\frac{X+A}{A}\mathcal C_A(X).
\]
The required polynomial certificate is
\[
 (4X+2)(X+A)^2-X^3
 =(3X+2A+2)(X+A)^2-A^2(3X+2A),
\]
which follows by expansion.  This proves \eqref{s3:16:eq:primitive}
by induction and supplies a finite polynomial certificate.
Since $(N+1)C_{N+1}=(4N+2)C_N$, the consecutive difference of
$NC_NP_A(N)$ equals the summand defining $T_N(A)$.  Both sequences
vanish at $N=0$, proving \eqref{s3:16:eq:boundary}.

Equation \eqref{s3:16:eq:zero-jets} is immediate from the definition.
For $1\leq j<A$, the right side of \eqref{s3:16:eq:primitive} has a zero
of order at least two at $X=-j$.  Thus
\[
 P_A(-j)=\frac{4j-2}{j}P_A(1-j).
\]
Together with $P_A(0)=1$, this is exactly the recurrence for $C_j$.
Differentiating \eqref{s3:16:eq:primitive} at $X=-j$, and dividing by
$jP_A(-j)\ne0$, gives
\[
 \frac{P_A'(-j)}{P_A(-j)}
 =\frac{P_A'(1-j)}{P_A(1-j)}+\frac1j-\frac2{2j-1}.
\]
Summation from $1$ to $j$, starting with $P_A'(0)=0$, gives
$H_j-2\sum_{a=1}^j(2a-1)^{-1}=2(H_j-H_{2j})$.
\end{proof}

\subsection{The central-binomial macro function}

Put $d=(p-1)/2$.  For $s\geq1$ let
\begin{equation}\label{s3:16:eq:A-B}
 A_s=\frac{p^s+1}{2},\qquad B_s=\frac{p^{s-1}+1}{2},
 \qquad A_s=pB_s-d.
\end{equation}
In the notation of the proof of Lemma~\ref{lem:macro-J}, whose defining
formulas we also use for $t=0$, these are $A_{s-1}$ and $B_{s-1}$, and the
polynomial $J_s$ below is $J_{s-1}$.
The cancellation of the factors whose index is a multiple of $p$
gives the polynomial identity
\begin{equation}\label{s3:16:eq:J-polynomial}
 J_s(X):=\frac{\mathcal C_{A_s}(X)}{\mathcal C_{B_s}(X/p)}
 =\prod_{\substack{1\leq k<A_s\\p\nmid k}}
                 \left(1+\frac Xk\right)\in\mathbb Z_p[X].
\end{equation}

We use the function $M_C$ and the disc $\mathbb D_p$ of
Lemma~\ref{lem:macro-C}.  In particular,
$M_C(pN)=C_{pN}/C_N$, $M_C(-X)M_C(X)=1$,
$M_C'(0)=M_C''(0)=0$, and the logarithmic derivative
$\mathcal D_C=M_C'/M_C$ has the integer values
\eqref{s3:eq:MC-derivative-integers}.

\subsection{Every terminal denominator root cancels}

For the remainder of the construction fix $s\geq1$, write
$A=A_s$, $B=B_s$, and define
\[
 F_s(X)=M_C(X)P_A(X)-P_B(X/p).
\]

\begin{lemma}[Double cancellation and the remaining quadratic jet]
\label{s3:16:lem:cancellation}
At every point $X=-pj$ with $0\leq j<B$, the function $F_s$ has
a zero of order at least two.  The quotient
\begin{equation}\label{s3:16:eq:Q}
 Q_s(X)=\frac{F_s(X)}{X^2\mathcal C_B(X/p)^2}
\end{equation}
is therefore analytic on $\mathbb D_p$.  Its value at zero is
\begin{equation}\label{s3:16:eq:S}
 S_s:=Q_s(0)
 =\sum_{\substack{1\leq a\leq(p^s-1)/2\\p\nmid a}}\frac1{a^2}
 \in p^s\mathbb Z_p.
\end{equation}
\end{lemma}

\begin{proof}
Since $A-1=p(B-1)+d$, all the indices $pj$ in question satisfy
$pj<A$.  Lemma~\ref{s3:16:lem:primitive}, the macro reflection, and
\eqref{s3:eq:MC-values} give
\[
 M_C(-pj)=\frac{C_j}{C_{pj}},\qquad
 P_A(-pj)=C_{pj},\qquad P_B(-j)=C_j.
\]
Thus $F_s(-pj)=0$, including $j=0$.
For the derivative, divide by $C_j\ne0$ and use
\eqref{s3:16:eq:negative-jets} and \eqref{s3:eq:MC-derivative-integers}:
\begin{align*}
 \frac{F_s'(-pj)}{C_j}
 &=\mathcal D_C(-pj)+2(H_{pj}-H_{2pj})
                 -\frac2p(H_j-H_{2j})\\
 &=0.
\end{align*}
The denominator of \eqref{s3:16:eq:Q} is a nonzero constant times
$\prod_{j=0}^{B-1}(X+pj)^2$.  Its only zeros lie in
$p\mathbb Z_p\subset\mathbb D_p$, and every one has just been canceled.
Lemma~\ref{lem:analytic-division}, applied successively at these
repeated roots, therefore extends \eqref{s3:16:eq:Q} analytically throughout
$\mathbb D_p$.

At zero, \eqref{s3:16:eq:zero-jets} and $M_C'(0)=M_C''(0)=0$ give
\[
 Q_s(0)=H_{A-1}^{(2)}-p^{-2}H_{B-1}^{(2)}.
\]
The indices divisible by $p$ in $1,\ldots,A-1$ are exactly
$p,2p,\ldots,p(B-1)$, so this is the unit sum in
\eqref{s3:16:eq:S}.
To prove its divisibility, the full unit sum modulo $p^s$ is zero:
choose an integer $u$ with $p\nmid u$ and $u^2\not\equiv1\pmod p$,
which exists because $p\geq5$.
Multiplication by $u$ permutes the units modulo $p^s$, so
\[
 (1-u^{-2})\sum_{\substack{1\leq a<p^s\\p\nmid a}}a^{-2}
 \equiv0\pmod{p^s}.
\]
The first factor is a unit, proving the assertion for the full sum.
Pairing $a$ and $p^s-a$ shows that the full sum is congruent to
$2S_s$ modulo $p^s$.  As $2$ is a unit, $S_s\in p^s\mathbb Z_p$.
\end{proof}

\subsection{A uniform analytic bound and the limit}

For a series convergent on the closed disc of radius $r$ write
$\lVert \sum f_mX^m\rVert_r=\max_m |f_m|_p r^m$.
We use multiplicativity of the Gauss norm from
Lemma~\ref{lem:gauss-compactness} and analytic division by roots in
$p\mathbb Z_p$ from Lemma~\ref{lem:analytic-division}.
The latter applies after every denominator root has been canceled,
with its full multiplicity.

\begin{lemma}[Uniform bound]\label{s3:16:lem:norm}
Set
\begin{equation}\label{s3:16:eq:gs}
 g^{[s]}(X)=\frac{Q_s(X)-S_s}{X}.
\end{equation}
Then $g^{[s]}$ is analytic on $\mathbb D_p$.  For every
$r=p^{-\lambda}$, $1/(p-1)<\lambda<1$,
\begin{equation}\label{s3:16:eq:gauss-bound}
 \lVert g^{[s]}\rVert_r\leq r^{-3},
\end{equation}
uniformly in $s$.  In particular, writing $g^{[s]}=\sum_mg_m^{[s]}X^m$,
\begin{equation}\label{s3:16:eq:gs-coeff}
 v_p(g_m^{[s]})\geq-\left\lfloor\frac{m+3}{p-1}\right\rfloor.
\end{equation}
\end{lemma}

\begin{proof}
The subtraction in \eqref{s3:16:eq:gs} removes the constant term, so
the asserted analyticity follows from Lemma~\ref{s3:16:lem:cancellation}.
First observe the general polynomial bound, valid for any positive
integer $A$ and any positive radius $r$:
\begin{equation}\label{s3:16:eq:P-bound}
 \lVert P_A\rVert_r\leq\lVert \mathcal C_A\rVert_r^2.
\end{equation}
Indeed, each factor $1+X/j$ has Gauss norm at least one, so
$\lVert \mathcal C_a\rVert_r$ is nondecreasing in $a$.
Also $\mathcal C_{a+1}=(X+a)\mathcal C_a/a$ and
$\lVert X\rVert_r\leq\lVert X+a\rVert_r$, whence
\[
 \lVert X\mathcal C_a/a\rVert_r\leq\lVert \mathcal C_{a+1}\rVert_r\leq\lVert \mathcal C_A\rVert_r
 \qquad(1\leq a<A).
\]
The constant term $1$ also has norm at most $\lVert \mathcal C_A\rVert_r^2$.
Taking the maximum of the terms in the defining sum for $P_A$
proves \eqref{s3:16:eq:P-bound} without assuming that $p\nmid a$.

For $r<1$, every factor of $J_s$ in \eqref{s3:16:eq:J-polynomial}
has norm one; hence
\[
 \lVert \mathcal C_A\rVert_r=\lVert \mathcal C_B(X/p)\rVert_r.
\]
Using \eqref{s3:16:eq:P-bound} at the radii $r$ and $r/|p|_p=pr$ gives
\[
 \lVert P_A\rVert_r\leq\lVert \mathcal C_B(X/p)\rVert_r^2,
 \qquad
 \lVert P_B(X/p)\rVert_r\leq\lVert \mathcal C_B(X/p)\rVert_r^2.
\]
Together with $\lVert M_C\rVert_r\leq1$, these imply
$\lVert F_s\rVert_r\leq\lVert \mathcal C_B(X/p)\rVert_r^2$.
The canceled quotient $Q_s$ is analytic on this closed disc;
multiplicativity now gives
\[
 \lVert Q_s\rVert_r\leq r^{-2}.
\]
Since $S_s\in\mathbb Z_p$ and $r<1$, subtracting $S_s$ does not increase
this upper bound.  Division by $X$ gives
\eqref{s3:16:eq:gauss-bound}.
It follows that $v_p(g_m^{[s]})\geq-\lambda(m+3)$ for every
$\lambda>1/(p-1)$ sufficiently close to $1/(p-1)$.
Taking the limit and using that the valuation is integral proves
\eqref{s3:16:eq:gs-coeff}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{s3:16:thm:analytic}]
For each $m$, the bound \eqref{s3:16:eq:gs-coeff} confines $g_m^{[s]}$ to
a fixed compact subset of $\mathbb Q_p$.  A diagonal subsequence therefore
converges coefficientwise to a series $g_p$ satisfying
\eqref{s3:16:eq:coefficient-bound}.  This bound proves convergence on
$\mathbb D_p$.  Moreover, for any $n\in\mathbb Z_p$, the terms of degree
$m$ after evaluation at $pn$ have valuation at least
\[
 m-\left\lfloor\frac{m+3}{p-1}\right\rfloor\longrightarrow+\infty,
\]
uniformly in $s$.  Thus $g^{[s]}(pn)\longrightarrow g_p(pn)$ along the
chosen subsequence.

For every fixed positive integer $n$, the exact boundary formula
\eqref{s3:16:eq:boundary} first gives
\[
 F_s(pn)=\frac{T_{pn}(A_s)-pT_n(B_s)}{pnC_n}.
\]
The definitions of $Q_s$ and $g^{[s]}$ then give
\[
 g^{[s]}(pn)+\frac{S_s}{pn}
 =\frac{Q_s(pn)}{pn}
 =\frac{F_s(pn)}{(pn)^3\mathcal C_{B_s}(n)^2}.
\]
Combining these two exact identities yields
\begin{equation}\label{s3:16:eq:finite-quotient}
 g^{[s]}(pn)+\frac{S_s}{pn}
 =\frac{T_{pn}(A_s)-pT_n(B_s)}
        {p^4n^4 C_n\mathcal C_{B_s}(n)^2}.
\end{equation}
Here no integrality is assumed and every denominator is nonzero.
The left correction $S_s/(pn)$ tends to zero by
\eqref{s3:16:eq:S}, even when $p\mid n$, since $n$ is fixed in this limit.  For any fixed integer $k$, $(a)_k/k!$ is a
polynomial in $a$ with fixed rational coefficients.  Therefore
\[
 T_{pn}(A_s)\longrightarrow T_{pn},\qquad
 T_n(B_s)\longrightarrow T_n,\qquad
 \mathcal C_{B_s}(n)\longrightarrow\frac{(1/2)_n}{n!}=\frac{C_n}{4^n}\ne0.
\]
Passing to the limit in \eqref{s3:16:eq:finite-quotient} proves
$g_p(pn)=w_{p,n}$ with precisely the normalization
\eqref{s3:16:eq:w}.  The identity theorem at the points
$X=p^{t+1}\longrightarrow0$ proves uniqueness.

If $p\geq7$, then $g_{p,0}\in\mathbb Z_p$, and for every $m\geq1$,
\[
 m-\left\lfloor\frac{m+3}{p-1}\right\rfloor\geq1.
\]
Consequently $g_p(pn)\equiv g_{p,0}\pmod p$ for all $n\in\mathbb Z_p$.
For $p=5$, the same inequality holds for $m\geq2$, while
$g_{5,0}\in\mathbb Z_5$ and $5g_{5,1}\in\mathbb Z_5$.
Thus initially
\[
 w_{5,n}\equiv g_{5,0}+5n g_{5,1}\pmod5.
\]
This is already an integrality assertion for all $n$.
The exceptional coefficient is settled by two exact rational values.
For a finite certificate, set $\mathcal B_N=16^{N-1}T_N$ for $N\geq1$.
Directly from the defining sum,
\[
 \mathcal B_1=1,\qquad
 \mathcal B_{N+1}=16\mathcal B_N+(3N+1)C_N^3.
\]
Together with $C_{N+1}=2(2N+1)C_N/(N+1)$, $C_0=1$,
this finite recurrence gives
\[
\begin{array}{c|rrrr}
 N&1&2&5&10\\\hline
 \mathcal B_N&1&48&6322680&4383297641191040
\end{array}
\]
Substitution into \eqref{s3:16:eq:w} gives
\[
 w_{5,1}=\frac{1199}{4096},\qquad
 w_{5,2}=\frac{54778335613}{7247757312},\qquad
 w_{5,2}-w_{5,1}
 =\frac{52656738685}{7247757312}\in5\mathbb Z_5.
\]
The displayed denominators are units at $5$.
Subtracting the two affine residues forces
$5g_{5,1}\in5\mathbb Z_5$, or $g_{5,1}\in\mathbb Z_5$.
It follows that $w_{5,n}\equiv g_{5,0}\pmod5$ for all $n$ as well.
This proves \eqref{s3:16:eq:constant-residue} and completes the theorem.
\end{proof}

\subsection{What supplies the extra power}

The exact double-root cancellation supplies
$X^2\mathcal C_{B_s}(X/p)^2$ in \eqref{s3:16:eq:Q}.  The primitive boundary
$T_N(A)=NC_NP_A(N)$ supplies one additional endpoint factor.
The further factor required by the fourth-power normalization is
the limiting equality $Q_s(0)=S_s\longrightarrow0$, proved by the
unit half-interval quadratic harmonic sum.  Thus the extra factor
is an exact structural limiting cancellation; it is not inferred
from a finite list of prime powers.

\section{The denominator \texorpdfstring{$-64$}{-64}}
\label{r05:sec:minus64}

In this section write
\[
 b_n=(-1)^nc_n^3=\frac{C_n^3}{(-64)^n},\qquad
 T_N=\sum_{k=0}^{N-1}(4k+1)b_k,
 \qquad \varepsilon_p=(-1)^{(p-1)/2}.
\]
The normalization in Sun's equation (2.14) is
\begin{equation}\label{r05:eq:original-w}
 w_{p,n}^{(-64)}
 =\frac{(-64)^{n-1}\bigl(T_{pn}-\varepsilon_p pT_n\bigr)}{(pn)^3D_n^3}
 =-\frac{T_{pn}-\varepsilon_p pT_n}{8p^3n^3b_n}.
\end{equation}
The equality uses $D_n=C_n/2$.
All displayed quotients are rational numbers regarded in $\mathbb Q_p$.

\begin{theorem}[Integral interpolation]
\label{r05:thm:interpolation}
For every odd prime $p$ there is a unique
$g_p^{(-64)}\in\mathbb Z_p[[X]]$ such that
$w_{p,n}^{(-64)}=g_p^{(-64)}(pn)$ for every $n\geq1$.
In particular,
\begin{equation}\label{r05:eq:factorial-band}
 \Delta^j w_{p,n}^{(-64)}\in p^j j!\mathbb Z_p
       \qquad(n\geq1,\ j\geq0).
\end{equation}
The three coefficients of the canonical quadratic residual defined in
\S\ref{r05:subsec:canonical-remainder} vanish exactly.
\end{theorem}

\begin{corollary}[Sun's equation (2.14)]
\label{r05:cor:Sun}
For every prime $p\geq5$ and every $n\geq1$,
\[
 w_{p,n}^{(-64)}\equiv E_{p-3}\pmod p.
\]
The external input is Sun's one-prime evaluation
\eqref{r05:eq:Sun-base}.
\end{corollary}

\subsection{An integer-parameter polynomial proof}
\label{r05:subsec:polynomial-proof}
The notation $\mathcal C_a$, $T_N(a)$,
$P_A$, and $g_{A,B}$ is local to this section.

For $a\in\mathbb Q_p$, write
\[
 \mathcal C_a(N)=\frac{(a)_N}{N!},\qquad
 b_a(N)=(-1)^N \mathcal C_a(N)^3,\qquad
 T_N(a)=\sum_{k=0}^{N-1}(4k+2a)b_a(k).
\]
If $A\ge1$ is an integer, also use the polynomial
\[
 \mathcal C_A(X)=\binom{X+A-1}{A-1}
       =\frac{\prod_{j=1}^{A-1}(X+j)}{(A-1)!}.
\]
For nonnegative integers $N$, this agrees with $(A)_N/N!$.

\subsubsection{A finite summation, with a certificate}

For generic parameters $a,b$ and every integer $n\ge0$, one has
\begin{equation}\label{r05:eq:finite-whipple-selfcontained}
 \sum_{k=0}^{n}(-1)^k\frac{a+2k}{a}
 \frac{(a)_k(b)_k(-n)_k}
      {k!(1+a-b)_k(1+a+n)_k}
 =\frac{(1+a)_n}{(1+a-b)_n}.
\end{equation}
Here and below a generic-parameter identity is an identity of rational
functions, so it extends to every regular specialization.

To prove \eqref{r05:eq:finite-whipple-selfcontained}, divide its summand by the
right-hand side and call the result $F(n,k)$; set $F(n,k)=0$ when $k>n$.
For $0\le k\le n$ its two ratios are
\[
 \frac{F(n+1,k)}{F(n,k)}
 =\frac{(n+1)(a-b+n+1)}{(n+1-k)(a+n+k+1)},
\]
\[
 \frac{F(n,k+1)}{F(n,k)}
 =\frac{(a+2k+2)(a+k)(b+k)(n-k)}
 {(a+2k)(k+1)(a-b+k+1)(a+n+k+1)}.
\]
Set
\[
 R(n,k)=-\frac{k(a-b+k)}{(a+2k)(n+1-k)},\qquad
 G(n,k)=R(n,k)F(n,k).
\]
For $1\le k\le n+1$ the canceled formula defining the boundary value is
\[
 G(n,k)=-\frac{k(a-b+k)}{a}
 \frac{(a)_k(b)_k}{k!(1+a-b)_k(1+a+n)_k}
 \frac{n!}{(n+1-k)!}\frac{(1+a-b)_n}{(1+a)_n}.
\]
Set $G(n,0)=G(n,n+2)=0$.
For clarity, the canceled formulas give directly
\[
 \frac{G(n,k+1)}{F(n,k)}
 =-\frac{(a+k)(b+k)}{(a+2k)(a+n+k+1)}
 \qquad(0\leq k\leq n).
\]
This formula remains valid at $k=n$, where an uncanceled product
would contain a zero factor and a pole.
Substitution of these ratios gives
\[
 F(n+1,k)-F(n,k)=G(n,k+1)-G(n,k)\qquad(0\le k\le n).
\]
Indeed, after canceling denominators the required polynomial identity is
\[
 -(a+k)(b+k)(n+1-k)+k(a-b+k)(a+n+k+1)
 =(a+2k)\{k(a+k)-b(n+1)\}.
\]
The canceled formula also gives
$G(n,n+1)=-F(n+1,n+1)$, so the same WZ relation holds at $k=n+1$.
Summing over $0\le k\le n+1$ shows that $\sum_kF(n,k)$ is independent of
$n$.  At $n=0$ it is $1$, proving the summation.

Let $H_j=\sum_{i=1}^{j}1/i$, with $H_0=0$.  A consequence needed below is
\begin{equation}\label{r05:eq:harmonic-cube-identity}
 \sum_{k=0}^{m}\binom{m}{k}^{\!3}
       \{1+3(m-2k)H_k\}=(-1)^m\qquad(m\ge0).
\end{equation}
For $m=0$ this is immediate.  For $m\ge1$, put $n=m$, $b=-m$ in
\eqref{r05:eq:finite-whipple-selfcontained}, differentiate with respect to $a$,
and then set $a=-m$.  At this point all summands and both sides are
regular.  Write $u_k=\binom{m}{k}^3$ and $v_k=1-2k/m$.  The derivative of
the $k$th summand is exactly
\[
 u_k\left\{-\frac{2k}{m^2}
       +v_k(H_{m-k}-H_m-2H_k)\right\}.
\]
The symmetry $u_k=u_{m-k}$ gives
\[
 \sum_ku_kv_k=0,\quad
 \sum_kku_k=\frac m2\sum_ku_k,\quad
 \sum_ku_kv_kH_{m-k}=-\sum_ku_kv_kH_k.
\]
Consequently the derivative of the left-hand side is $-1/m$ times the
left-hand side of \eqref{r05:eq:harmonic-cube-identity}.  The derivative of
$(1+a)_m/(1+a+m)_m$ at $a=-m$ is
$(-1)^{m-1}(m-1)!/m!=(-1)^{m-1}/m$.  This proves
\eqref{r05:eq:harmonic-cube-identity}.

\subsubsection{The three boundary jets of an alternating polynomial primitive}

For every integer $A\ge1$, there is a unique polynomial $P_A\in\mathbb Q[X]$
satisfying
\begin{equation}\label{r05:eq:alternating-polynomial-primitive}
 P_A(X+1)+P_A(X)=(4X+2A)\mathcal C_A(X)^3.
\end{equation}
Existence and uniqueness follow by descending coefficients: translation
preserves degree, and the diagonal coefficient of this operator is $2$.
Its degree is $3A-2$, and its leading coefficient is $2/(A-1)!^3$.
We shall prove the exact identities
\begin{equation}\label{r05:eq:primitive-jets}
 P_A(0)=P_A''(0)=0,\qquad P_A'(0)=2(-1)^{A-1}.
\end{equation}

Write $m=A-1$ and $W_A(X)=(4X+2A)\mathcal C_A(X)^3$.
Directly from its factors,
$W_A(-X-A)=(-1)^AW_A(X)$.
Uniqueness in \eqref{r05:eq:alternating-polynomial-primitive} therefore gives
\begin{equation}\label{r05:eq:primitive-reflection}
 P_A(X)=(-1)^AP_A(1-A-X).
\end{equation}
At every $X=-j$ with $1\le j\le m$, the polynomial $W_A$ has a zero of
order at least three.  Taking zero, one, or two derivatives of
\eqref{r05:eq:alternating-polynomial-primitive} yields
\begin{equation}\label{r05:eq:jets-at-all-roots}
 P_A^{(r)}(-j)=(-1)^jP_A^{(r)}(0)
       \quad(0\le j\le m,\ 0\le r\le2).
\end{equation}
For $r=0,2$, comparison at $j=m$ with
\eqref{r05:eq:primitive-reflection} forces $P_A^{(r)}(0)=0$.
This includes $A=1$, for which the reflection is about zero and
$P_1(X)=2X$.

Put $\mathcal D_A(X)=X\mathcal C_A(X)$ and $c=P_A'(0)$.
The roots of $\mathcal D_A$ are the simple roots $-j$, $0\le j\le m$, and
\[
 \mathcal D_A'(-j)=\frac{(-1)^j}{\binom mj},\qquad
 \frac{\mathcal D_A''(-j)}{2\mathcal D_A'(-j)}=H_{m-j}-H_j.
\]
Using \eqref{r05:eq:jets-at-all-roots} and the two already proved zero jets,
the complete principal part at $X=-j$ of $P_A(X)/\mathcal D_A(X)^3$ is
\[
 c\binom mj^3\left\{
       \frac1{(X+j)^2}
       +\frac{3(H_j-H_{m-j})}{X+j}\right\}.
\]
There are no other poles and the rational function vanishes at infinity,
so its partial fraction decomposition is the sum of these principal
parts.  Its leading term at infinity is $2X^{-2}$.  Equating the
coefficient of $X^{-2}$ gives
\[
 2=c\sum_{j=0}^m\binom mj^3
       \{1-3j(H_j-H_{m-j})\}
  =c\sum_{j=0}^m\binom mj^3\{1+3(m-2j)H_j\}.
\]
The second equality uses $j\mapsto m-j$, and
\eqref{r05:eq:harmonic-cube-identity} now gives $c=2(-1)^m$.
This completes \eqref{r05:eq:primitive-jets}, including all three required jets.

Finally, summing \eqref{r05:eq:alternating-polynomial-primitive} with alternating
signs and using $P_A(0)=0$ gives the exact boundary formula
\begin{equation}\label{r05:eq:integer-parameter-boundary}
 T_N(A)=(-1)^{N-1}P_A(N)\qquad(N\ge1).
\end{equation}

\subsubsection{Integral polynomial quotients at integer parameters}

Fix an odd prime $p$, an integer $0\le\rho<p$, and an integer $B\ge1$.
Set
\[
 A=pB-\rho,\qquad e=(-1)^\rho.
\]
Then $A\ge1$ and $(-1)^{A-B}=e$.
Define
\begin{equation}\label{r05:eq:integer-quotient}
 g_{A,B}(X)=
 \frac{P_A(X)-epP_B(X/p)}{8X^3\mathcal C_B(X/p)^3}.
\end{equation}
This is a polynomial over $\mathbb Q$.  To prove that assertion, the
denominator is a nonzero constant times
$\prod_{j=0}^{B-1}(X+pj)^3$.
Since $p(B-1)\le A-1$, all the points $-pj$ are among the roots considered
in \eqref{r05:eq:jets-at-all-roots}.  At each such point the numerator has
zero value and second derivative.  Its first derivative is
\[
 2(-1)^{A-1+pj}-2e(-1)^{B-1+j}=0,
\]
because $p$ is odd and $(-1)^{A-B}=e$.
The numerator thus has a zero of order at least three at each denominator
root.  Repeated monic division as in Lemma~\ref{lem:monic-nodes}
proves polynomial divisibility.

It remains essential to prove coefficientwise $p$-integrality; polynomial
divisibility over $\mathbb Q$ alone is insufficient.
For $0\le s<p$, cancellation gives
\[
 \frac{\mathcal C_A(X+s)}{\mathcal C_B(X/p)}
 =\frac{p^{B-1}(B-1)!}{(A-1)!}
   \frac{\prod_{k=1}^{A-1}(X+s+k)}
        {\prod_{j=1}^{B-1}(X+pj)}.
\]
Every denominator factor appears in the numerator: take $k=pj-s$, which
satisfies $1\le k\le A-1$ for $1\le j<B$ and $0\le s<p$.
Furthermore $\lfloor(A-1)/p\rfloor=B-1$, so
\[
 v_p((A-1)!)=(B-1)+v_p((B-1)!),
\]
and the displayed prefactor is a $p$-adic unit.
It follows that each quotient $\mathcal C_A(X+s)/\mathcal C_B(X/p)$ is in $\mathbb Z_p[X]$.
In particular
\[
 V_{A,B}(X)=\sum_{s=0}^{p-1}(-1)^s(4X+4s+2A)
       \left(\frac{\mathcal C_A(X+s)}{\mathcal C_B(X/p)}\right)^3
 \in\mathbb Z_p[X].
\]
By \eqref{r05:eq:integer-parameter-boundary} and
$b_B(n+1)/b_B(n)=-(n+B)^3/(n+1)^3$, the polynomial in
\eqref{r05:eq:integer-quotient} satisfies
\begin{equation}\label{r05:eq:integer-operator}
 (X+pB)^3g_{A,B}(X+p)+X^3g_{A,B}(X)
 =\frac{V_{A,B}(X)-e(4X+2pB)}8.
\end{equation}
One can obtain this first at $X=pn$ for all $n\ge1$ from the difference of
$T_{pn}(A)-epT_n(B)$; equality of polynomials then gives it identically.
The right-hand side belongs to $\mathbb Z_p[X]$ because $p$ is odd.

Descending through the coefficients of \eqref{r05:eq:integer-operator} now
shows that $g_{A,B}\in\mathbb Z_p[X]$.
Indeed, if its top degree is $d$, the coefficient of $X^{d+3}$ is twice
its leading coefficient.  Once all coefficients above degree $j$ have
been proved integral, the coefficient of $X^{j+3}$ is $2g_j$ plus an
integral linear combination of those known coefficients.
All entries of the operator are integral, and $2$ is a unit, completing
the descent.  In particular, for every $n\ge1$,
\begin{equation}\label{r05:eq:integer-original-quotient}
 -\frac{T_{pn}(A)-epT_n(B)}{8p^3n^3b_B(n)}
   =g_{A,B}(pn),\qquad g_{A,B}\in\mathbb Z_p[X].
\end{equation}

\subsubsection{Passage to arbitrary nonterminating parameters}

\begin{theorem}[Integral analytic quotient]\label{r05:thm:general-integral-quotient}
Let $p$ be an odd prime, $0\le\rho<p$, and
$\alpha\in\mathbb Z_p\setminus\{0,-1,-2,\ldots\}$.
Set $a=p\alpha-\rho$ and $e=(-1)^\rho$.
There is a unique $g\in\mathbb Z_p[[X]]$ such that, for every integer
$n\ge1$,
\begin{equation}\label{r05:eq:general-integral-quotient}
 -\frac{T_{pn}(a)-epT_n(\alpha)}{8p^3n^3b_\alpha(n)}=g(pn).
\end{equation}
Consequently, writing the quotient on the left as $w_n(a,\alpha)$,
\[
 \Delta^j w_n(a,\alpha)\in p^j j!\mathbb Z_p
       \qquad(n\ge1,\ j\ge0).
\]
\end{theorem}

\begin{proof}
Choose positive integers $B_t\to\alpha$ in $\mathbb Z_p$, and set
$A_t=pB_t-\rho$.
The previous subsection supplies $g_t=g_{A_t,B_t}\in\mathbb Z_p[X]$.
Pad each coefficient sequence by zero after its degree.
By the compactness of $\mathbb Z_p$ and a diagonal subsequence argument,
there is a subsequence on which every coefficient converges.
Write the coefficientwise limit as $g\in\mathbb Z_p[[X]]$.
For fixed $n\ge1$, all tails after degree $D$ of the evaluations at $pn$
have valuation at least $D+1$, uniformly in $t$.
Hence coefficientwise convergence implies $g_t(pn)\to g(pn)$.

For fixed $n$, the values $\mathcal C_{A_t}(k)=(A_t)_k/k!$ and
$\mathcal C_{B_t}(k)=(B_t)_k/k!$ are polynomials in their parameters, with fixed
rational coefficients.  Therefore the left side of
\eqref{r05:eq:integer-original-quotient} tends to the left side of
\eqref{r05:eq:general-integral-quotient}.
Its denominator has a nonzero limit because $(\alpha)_n\ne0$.
This proves the asserted interpolation for every $n$.
Uniqueness follows from the identity theorem for a power series convergent
on $p\mathbb Z_p$, since the points $X=p^{t+1}$ approach zero.

For completeness, if $g(X)=\sum_{m\ge0}g_mX^m$ with integral coefficients,
then
\[
 \Delta^j g(pn)=\sum_{m\ge0}g_mp^m\Delta^j(n^m).
\]
For integers $n$, the integer $\Delta^j(n^m)$ is divisible by $j!$ and
is zero when $m<j$.  The first claim follows, for example, by expanding
$(n+i)^m$ and using
$\sum_{i=0}^j(-1)^{j-i}\binom ji i^r=j!\left\{\begin{smallmatrix}r\\j\end{smallmatrix}\right\}$.
Thus every term of the convergent sum is in $p^jj!\mathbb Z_p$.
\end{proof}

For the original sum take $\rho=(p-1)/2$ and $a=\alpha=1/2$.
Then $T_N(1/2)=T_N$, $b_{1/2}(n)=b_n$, and
$(-1)^\rho=\varepsilon_p$.
The general theorem therefore proves the interpolation and factorial
forward-difference assertions of Theorem~\ref{r05:thm:interpolation}.

\subsection{The canonical quadratic residual}
\label{r05:subsec:canonical-remainder}

Use the common integral macro series $J$ from
Lemma~\ref{lem:macro-J}, and put $M_*(X)=J(X)^3$.
Then
\begin{equation}\label{r05:eq:macro-values}
 M_*(pn)=\frac{c_{pn}^3}{c_n^3},\qquad M_*(0)=1.
\end{equation}
Define
\begin{align}
 V_p(X)&=M_*(X)\sum_{s=0}^{p-1}(-1)^s(4X+4s+1)
       \prod_{j=1}^{s}\left(\frac{X+j-1/2}{X+j}\right)^3,
       \label{r05:eq:V}\\
 r_p(X)&=\frac{V_p(X)-\varepsilon_p(4X+p)}8.
       \label{r05:eq:r}
\end{align}
Every factor $X+j$, $1\leq j<p$, has unit constant term, so
$V_p,r_p\in\mathbb Z_p[[X]]$ for every odd prime $p$.
The exact coefficient ratios and \eqref{r05:eq:macro-values} give
\[
 V_p(pn)=\frac{T_{p(n+1)}-T_{pn}}{b_n}\qquad(n\geq0).
\]
Here $(-1)^{pn-n}=1$, so no extra sign occurs.

On the complete normed module $\mathcal B=\mathbb Z_p[[X]]$ with
coefficient supremum norm put
\[
 Qf=\sum_{j\geq0}f_{j+3}X^j,\qquad
 \mathcal L_pf=(X+p/2)^3f(X+p)+X^3f(X),
 \qquad \mathcal K_p=\mathcal L_p-2X^3.
\]
Completeness means that a norm-Cauchy sequence converges uniformly in
all coefficients to another integral coefficient sequence.
The coefficient of $X^j$ in $f(X+p)$ is the convergent sum
$\sum_{m\geq j}f_m\binom mjp^{m-j}$.
Translation has norm at most one, and
$f(X+p)-f(X)\in p\mathcal B$.
Expanding $(X+p/2)^3-X^3$ then shows
$\mathcal K_p\mathcal B\subset p\mathcal B$.
Since $2$ is a unit, the series
\begin{equation}\label{r05:eq:canonical-series}
 g_{\rm can}=\frac12\sum_{\nu\geq0}
       \left(-\frac12Q\mathcal K_p\right)^\nu Qr_p
       \quad\in\mathcal B
\end{equation}
converges and is the unique solution of
$Q\mathcal L_pg=Qr_p$ in $\mathcal B$.
Its residual is the uniquely defined polynomial
\begin{equation}\label{r05:eq:beta-definition}
 r_p-\mathcal L_pg_{\rm can}=\beta_0+\beta_1X+\beta_2X^2.
\end{equation}

\begin{proposition}[Exact disappearance of the residual]\label{r05:prop:beta-zero}
For every odd prime $p$, the coefficients in
\eqref{r05:eq:beta-definition} satisfy
$\beta_0=\beta_1=\beta_2=0$.
\end{proposition}
\begin{proof}
Let $g_p^{(-64)}$ be the series already proved by
Theorem~\ref{r05:thm:general-integral-quotient}, and set
\[
 \mathcal E_n=T_{pn}-\varepsilon_p pT_n
       =-8p^3n^3b_ng_p^{(-64)}(pn).
\]
Taking consecutive differences and using
$b_{n+1}/b_n=-(n+1/2)^3/(n+1)^3$ gives
\[
 \mathcal E_{n+1}-\mathcal E_n
 =8b_n\mathcal L_pg_p^{(-64)}(pn)=8b_nr_p(pn)
       \qquad(n\geq1).
\]
All series involved are analytic on $p\mathbb Z_p$.
Their difference has zeros at $X=p^{a+1}\to0$, so the identity
principle gives $\mathcal L_pg_p^{(-64)}=r_p$.
The uniqueness of the high-degree solution identifies
$g_p^{(-64)}=g_{\rm can}$.
Substitution into \eqref{r05:eq:beta-definition} proves all three
vanishing identities and completes Theorem~\ref{r05:thm:interpolation}.
\end{proof}

\subsection{The one-prime Euler value}
\label{r05:subsec:euler}

The following congruence is part of Theorem~1.1 of
Sun~\cite{Sun2012}. The theorem is stated there for odd primes $p$, and
we use it for $p\ge5$:
\begin{equation}\label{r05:eq:Sun-base}
 T_p\equiv\varepsilon_p p+p^3E_{p-3}\pmod{p^4}
       \qquad(p\geq5).
\end{equation}
As $b_1=-1/8$ and $T_1=1$, \eqref{r05:eq:original-w} gives
\[
 w_{p,1}^{(-64)}=\frac{T_p-\varepsilon_p p}{p^3}
       \equiv E_{p-3}\pmod p.
\]
The integral interpolation proves
$w_{p,n}^{(-64)}\equiv g_p^{(-64)}(0)\equiv w_{p,1}^{(-64)}\pmod p$
for every positive integer $n$.  This proves
Corollary~\ref{r05:cor:Sun}, including $p\mid n$ and $p\mid C_n$.
The restriction to $p\ge5$ is necessary. For $p=3$, direct evaluation gives
\[
 T_3=\frac{435}{512},\qquad
 w_{3,1}^{(-64)}=\frac{73}{512}\equiv2\pmod3,
 \qquad E_0=1.
\]
Thus the structural interpolation theorem includes $p=3$, while the
Euler congruence is asserted for $p\geq5$.

\section{The denominator \texorpdfstring{$256$}{256}}
\label{sec:s1}
This section proves Sun's formula (2.15) by finite polynomial methods.
All polynomial and deformation symbols introduced here are local to this section;
$C_n$, $D_n=C_n/2$, $c_n=C_n/4^n$, Euler numbers and $v_p$ retain their global meanings.
The valuation budget is $\nu=1+v_p(n)+v_p(C_n)$.
The Euler constant is obtained from a finite reciprocal-binomial identity,
so no prime-level supercongruence is an external input to this proof.

\subsection{Finite identities and a preliminary valuation bound}
\label{s1:sec:256route}
The deformation \eqref{s1:eq:256deform} and its terminating values
\eqref{s1:eq:256termination} follow Long \cite[Lemmas~4.2 and~4.3]{Long11},
where the terminating value is proved for a prime~$x$. Complete proofs for
all odd $x$ are given here.

Within this section put
\[
 b_j=\frac{C_j^3}{256^j},\qquad
 T_N=\sum_{j=0}^{N-1}(6j+1)b_j.
\]
For a formal parameter $x$, define the rational function
\begin{equation}\label{s1:eq:256deform}
 \mathcal S_N(x)=\sum_{k=0}^{N-1}(6k+1)
 \frac{(1/2)_k((1-x)/2)_k((1+x)/2)_k}
      {k!(1-x/4)_k(1+x/4)_k}\,4^{-k}.
\end{equation}
Thus $\mathcal S_N(0)=T_N$. The useful canceled form is
\begin{equation}\label{s1:eq:256deformcancel}
 \mathcal S_N(x)=\sum_{k=0}^{N-1}(6k+1)c_k
 \prod_{i=1}^k\frac{(2i-1)^2-x^2}{16i^2-x^2}.
\end{equation}
Every identity of rational functions is interpreted at its regular
specializations; in particular every odd integer $x$ is regular.

\subsubsection{A terminating identity with a step-two certificate}

For every integer $m\ge0$,
\begin{equation}\label{s1:eq:256termination}
 \mathcal S_{m+1}(2m+1)=(-1)^m(2m+1).
\end{equation}
In fact let $u_m(k)$ be the $k$th summand on the left, with $u_m(k)=0$
for $k>m$, and set $f_m(k)=u_m(k)/((-1)^m(2m+1))$.
At regular interior indices the ratios are
\[
 \frac{f_{m+2}(k)}{f_m(k)}
 =\frac{(m+k+1)(m+k+2)(2m+1-4k)}
 {(m-k+1)(m-k+2)(2m+5+4k)},
\]
\[
 \frac{f_m(k+1)}{f_m(k)}
 =\frac{2(6k+7)(2k+1)(k-m)(k+m+1)}
 {(6k+1)(k+1)(4k+3-2m)(4k+5+2m)}.
\]
Use the certificate
\[
 R(m,k)=\frac{2k(2k-1)(4k-2m-1)}
 {(6k+1)(k-m-2)(k-m-1)}.
\]
To avoid a zero multiplied by a pole, define its product with $f_m(k)$
by the canceled expression
\[
 G_m(k)=-\frac{2k(2k-1)(4k+2m+5)}
 {(6k+1)(m+k+1)(m+k+2)}\,f_{m+2}(k)
 \quad(0\le k\le m+2),
\]
and put $G_m(m+3)=0$. The WZ identity is
\begin{equation}\label{s1:eq:256step2wz}
 f_{m+2}(k)-f_m(k)=G_m(k+1)-G_m(k).
\end{equation}
For $0\le k\le m$, divide by $f_{m+2}(k)$ and use the first
ratio together with the second ratio with $m$ replaced by $m+2$.
All factors in $f_{m+2}(k+1)/f_{m+2}(k)$ are regular on this range,
including $k=m$.  The resulting identity is the polynomial identity
\begin{align*}
 &2(2k+1)(k+m+1)(k-m-2)(4k+2)\\
 &\quad-k(4k-2m-1)(4k+2m+5)(4k-2)\\
 &=-2(6k+1)(4k^3+2k^2-k+2m^2+6m+4).
\end{align*}
At $k=m+2$, $G_m(m+2)=-f_{m+2}(m+2)$ proves the identity.
At $k=m+1$, the identities
\[
 G_m(m+1)=-\frac{3(2m+1)}{6m+7}f_{m+2}(m+1),\qquad
 \frac{f_{m+2}(m+2)}{f_{m+2}(m+1)}=-\frac4{6m+7}
\]
prove it as well. Summing \eqref{s1:eq:256step2wz} shows that the normalized
sum is unchanged when $m$ increases by two. The cases $m=0,1$ have
unnormalized sums $1,-3$, respectively. This proves
\eqref{s1:eq:256termination} for every $m$.

\subsubsection{An auxiliary Gosper identity and a full block zero}

For $m\ge0$, put
\[
 B_m^{\mathrm{aux}}(x)=\frac{(3/4)_m(5/4)_m}{(1-x/4)_m(1+x/4)_m}
\]
and
\[
 v_m(k,x)=(6k+1)
 \frac{(1/2)_k((1-x)/2)_k((1+x)/2)_k(-m)_k}
 {k!(1-x/4)_k(1+x/4)_k(2m+3/2)_k}\,4^{-k}.
\]
Then
\begin{equation}\label{s1:eq:256gosper}
 \sum_{k=0}^m v_m(k,x)=B_m^{\mathrm{aux}}(x).
\end{equation}
Here is a self-contained certificate. Set $h_m(k)=v_m(k,x)/B_m^{\mathrm{aux}}(x)$,
zero for $k>m$. Its ratios are
\[
 \frac{h_{m+1}(k)}{h_m(k)}
 =\frac{(m+1)(16(m+1)^2-x^2)}
 {(m+1-k)(4m+2k+3)(4m+2k+5)},
\]
\[
 \frac{h_m(k+1)}{h_m(k)}
 =\frac{(6k+7)(2k+1)((2k+1)^2-x^2)(k-m)}
 {(6k+1)(k+1)(16(k+1)^2-x^2)(4m+2k+3)}.
\]
Take
\[
 R_*(m,k)=\frac{k(16k^2-x^2)}
 {(6k+1)(k-m-1)(4m+2k+3)}.
\]
Its regular boundary product is
\[
 G^*_m(k)=-\frac{k(16k^2-x^2)(4m+2k+5)}
 {(6k+1)(m+1)(16(m+1)^2-x^2)}\,h_{m+1}(k)
 \quad(0\le k\le m+1),
\]
with $G^*_m(m+2)=0$. For $0\le k\le m$, divide by
$h_{m+1}(k)$ and use $h_{m+1}(k)/h_m(k)$ together with
$h_{m+1}(k+1)/h_{m+1}(k)$, obtained by replacing $m$ by $m+1$
in the second ratio. These ratios are regular throughout this range.
Substitution proves
\[
 h_{m+1}(k)-h_m(k)=G^*_m(k+1)-G^*_m(k).
\]
For clarity, the cleared polynomial identity is
\begin{align*}
 &(2k+1)((2k+1)^2-x^2)(k-m-1)\\
 &\qquad-k(16k^2-x^2)(4m+2k+5)\\
 &=(6k+1)\bigl(-(m+1)(16(m+1)^2-x^2)\\
 &\hspace{38mm}-(k-m-1)(4m+2k+3)(4m+2k+5)\bigr).
\end{align*}
At the last index $G^*_m(m+1)=-h_{m+1}(m+1)$, and both outer
boundary terms vanish. Summation and the case $m=0$ establish
\eqref{s1:eq:256gosper} as an identity of rational functions.

Fix an odd prime $p$ and put ${h}=(p-1)/2$.
Every denominator of \eqref{s1:eq:256gosper} at $m={h}$ has nonzero
reduction in $\mathbb F_p(x)$; the numerical factors
$(p+1/2)_k$ and $k!$ are units for $0\le k\le{h}$. Also
\[
 \frac{(-{h})_k}{(p+1/2)_k}\equiv1\pmod p.
\]
The numerator $(3/4)_{h}(5/4)_{h}$ is divisible by $p$:
for $p\equiv1\pmod4$ the factor $p/4$ is in $(5/4)_{h}$;
for $p\equiv3\pmod4$ it is in $(3/4)_{h}$.
Consequently \eqref{s1:eq:256gosper} gives
\[
 \mathcal S_{{h}+1}(x)\equiv0\quad\hbox{in }\mathbb F_p(x).
\]
For ${h}<k<p$, $p\mid C_k$, so the canceled formula
\eqref{s1:eq:256deformcancel} proves the stronger block statement
\begin{equation}\label{s1:eq:256blockzero}
 \mathcal S_p(x)\equiv0\quad\hbox{in }\mathbb F_p(x).
\end{equation}
This is an algebraic congruence of rational functions, not a claim that
one may invert their denominators at a pole in $\mathbb F_p$.

\subsubsection{A uniform valuation theorem for all multipliers}

\begin{theorem}\label{s1:thm:256twolayers}
Let $p$ be an odd prime, $n\ge1$, $\varepsilon=(-1)^{(p-1)/2}$, and
\[
 \nu=1+v_p(n)+v_p\binom{2n}{n}.
\]
Then
\begin{equation}\label{s1:eq:256partialval}
 v_p(T_{pn}-\varepsilon pT_n)\ge 2\nu+1.
\end{equation}
In particular the original normalized Sun quotient is $p$-integral
when $p\nmid n\binom{2n}{n}$. In general its valuation is at least
$1-\nu$. No constancy modulo $p$ is asserted by this theorem.
\end{theorem}

\begin{proof}
Work in $R=\mathbb Z_{(p)}$. Set
\[
 Q(x)=\prod_{i=1}^{pn-1}(16i^2-x^2),\quad
 \mathcal D(x)=\mathcal S_{pn}(x)-\varepsilon p\mathcal S_n(x/p),\quad
 A(x)=Q(x)\mathcal D(x).
\]
By \eqref{s1:eq:256deformcancel}, $A\in R[x]$.
Indeed the short-sum factors after multiplication by $p^2$ are
\[
 \frac{p^2(2i-1)^2-x^2}{16p^2i^2-x^2};
\]
their denominators occur among the long factors at index $pi$.
The coefficients $c_k$ are all in $R$.

For $0\le j<n$, specialize $x=p(2j+1)$. The long sum terminates at
$pj+{h}<pn$ and the short sum at $j<n$. None of the denominators
vanishes over $\mathbb Q$, since $p(2j+1)$ is odd whereas $4i$ is even.
By \eqref{s1:eq:256termination},
\[
 \mathcal S_{pn}(p(2j+1))=(-1)^{pj+{h}}p(2j+1)
 =\varepsilon p(-1)^j(2j+1)
 =\varepsilon p\mathcal S_n(2j+1).
\]
Evenness gives the same zero at $x=-p(2j+1)$.
Thus the monic polynomial
\[
 P(x)=\prod_{j=0}^{n-1}\bigl(x^2-p^2(2j+1)^2\bigr)
\]
divides $A$ in $\mathbb Q[x]$. Lemma~\ref{lem:monic-nodes}, applied over $R$, then gives $A=P H$ with $H\in R[x]$.

We next prove that all coefficients of $A$, and hence of $H$, are
divisible by $p$. Define
\[
 W_k(x)=\prod_{i=1}^k\frac{(2i-1)^2-x^2}{16i^2-x^2}.
\]
In $\mathbb F_p(x)$, one full block of $p$ factors equals one: both
$2i-1$ and $4i$ run through $\mathbb F_p$. Consequently
$W_{pj+s}(x)=W_s(x)$ for $0\le s<p$.
The elementary Lucas relation gives
\[
 C_{pj+s}\equiv C_j C_s\pmod p.
\]
For $s>{h}$ both sides vanish; for $s\le{h}$ the relation follows
by comparing coefficients in
$(1+t)^{2pj+2s}\equiv(1+t^p)^{2j}(1+t)^{2s}$.
Moreover $4^{pj+s}\equiv4^{j+s}$ and
$6(pj+s)+1\equiv6s+1$. Hence
\[
 \mathcal S_{pn}(x)\equiv
 \left(\sum_{j=0}^{n-1}c_j\right)\mathcal S_p(x)=0
 \quad\hbox{in }\mathbb F_p(x)
\]
by \eqref{s1:eq:256blockzero}.
The short part of $A$ has an explicit factor $p$ and, after clearing
its subset of denominators, has coefficients in $R$. Thus
$A\in pR[x]$. Applying Lemma~\ref{lem:monic-nodes} to $A/p$ yields
$H/p\in R[x]$. In particular $v_p(H(0))\ge1$.

Finally,
\begin{align*}
 v_p(P(0))&=2n+2\bigl(v_p((2n)!)-v_p(n!)\bigr),\\
 v_p(Q(0))&=2v_p((pn-1)!)
 =2(n-1)+2v_p((n-1)!),
\end{align*}
so $v_p(P(0)/Q(0))=2\nu$. As $\mathcal D(0)=P(0)H(0)/Q(0)$,
\eqref{s1:eq:256partialval} follows. The denominator of the original
Sun quotient has valuation $3\nu$; its extra powers of $2$ are units.
\end{proof}

\paragraph{What the partial bound alone leaves.}
For $\nu>1$, the bound $2\nu+1$ alone lacks $\nu-1$ powers of $p$ even
for integrality, and for $\nu=1$ it does not determine the residue.
Sections~\ref{s1:sec:poly-content-256} and~\ref{s1:sec:256residue} close both
gaps by an integer polynomial expansion and a coefficient congruence.
The weaker bound is included because its block-zero proof is independent
of that expansion and allows a comparison with the $-512$ family.

\subsection{An integral polynomial expansion for the 256 deformation}
\label{s1:sec:poly-content-256}

Define polynomials and rational functions in $Y$ by
\[
 U_j(Y)=\prod_{\ell=0}^{j-1}\bigl((2\ell+1)^2-Y\bigr),\qquad
 \mathscr D_N(Y)=\prod_{i=1}^{N-1}(16i^2-Y),
\]
\[
 K_k(Y)=C_k\frac{U_k(Y)}{\prod_{i=1}^{k}(16i^2-Y)},\qquad
 \mathcal T_N(Y)=\sum_{k=0}^{N-1}\frac{6k+1}{4^k}K_k(Y),\qquad
 A_N(Y)=\mathscr D_N(Y)\mathcal T_N(Y).
\]
The variable here is $Y=x^2$: thus $\mathcal T_N(x^2)=\mathcal S_N(x)$ in the notation of Section~\ref{s1:sec:256route}. Empty products are $1$.  Direct cancellation shows
$A_N\in\mathbb Z[1/2][Y]$ and $\deg A_N\le N-1$.
At $Y=0$ one has $K_k(0)=C_k^3/64^k$, so
\[
 \mathcal T_N(0)=\sum_{k=0}^{N-1}\frac{6k+1}{256^k}C_k^3.
\]

\begin{theorem}[An integer expansion]\label{s1:thm:poly-content-256}
For every $N\ge1$,
\begin{equation}\label{s1:eq:poly-content-expansion}
 B_N(Y):=\frac{2\cdot4^{N-1}A_N(Y)}{NC_N}
       =\sum_{j=0}^{N-1}c_{N,j}U_j(Y),
\end{equation}
where
\begin{equation}\label{s1:eq:poly-content-c}
 c_{N,j}=\frac{(N-1)!(N-j)!(4N-2j-2)!}
 {(2j)!(2N-2j)!(2N-j-1)!}\in\mathbb Z.
\end{equation}
In particular,
\[
 \frac{A_N(Y)}{NC_N}\in\mathbb Z[1/2][Y],\qquad
 [Y^{N-1}]B_N(Y)=(-1)^{N-1}(2N-1).
\]
\end{theorem}

\begin{proof}
The defining finite sum gives
\[
 A_{N+1}=(16N^2-Y)A_N+(6N+1)4^{-N}C_NU_N.
\]
Since $(N+1)C_{N+1}=2(2N+1)C_N$, this is equivalent to
\begin{equation}\label{s1:eq:poly-content-B-recurrence}
 (2N+1)B_{N+1}=2N(16N^2-Y)B_N+(6N+1)U_N,\qquad B_1=1.
\end{equation}
The basis satisfies
\[
 YU_j=(2j+1)^2U_j-U_{j+1}.
\]
With $c_{N,-1}=0$, the coefficient recurrence to be checked for $0\le j<N$ is
\begin{equation}\label{s1:eq:poly-content-c-recurrence}
 (2N+1)c_{N+1,j}
 =2N\bigl((16N^2-(2j+1)^2)c_{N,j}+c_{N,j-1}\bigr).
\end{equation}
For the factorial expression in \eqref{s1:eq:poly-content-c}, cancellation gives
\[
 \frac{c_{N+1,j}}{c_{N,j}}
 =\frac{2N(4N-2j-1)(4N-2j+1)}{2N-2j+1},
\]
\[
 \frac{c_{N,j-1}}{c_{N,j}}
 =\frac{2j(2j-1)(4N-2j-1)}{2N-2j+1}\quad(j\ge1).
\]
For $j=0$ the second expression is zero, as required.
After canceling $2Nc_{N,j}$, the recurrence is precisely
\begin{align*}
 &(2N+1)(4N-2j-1)(4N-2j+1)\\
 &\quad=(2N-2j+1)\bigl(16N^2-(2j+1)^2\bigr)
       +2j(2j-1)(4N-2j-1),
\end{align*}
an identity obtained by expansion.
At the highest basis index, $c_{N,N-1}=2N-1$ and
$c_{N+1,N}=2N+1$, and
\[
 (2N+1)^2=2N(2N-1)+(6N+1).
\]
The initial value $c_{1,0}=1$ and these recurrences prove
\eqref{s1:eq:poly-content-expansion} over $\mathbb Q[Y]$.

It remains to prove the asserted integrality of its coefficients.
Set $r=N-j\ge1$.  Cancellation of the even factors in
\eqref{s1:eq:poly-content-c} yields the exact product
\begin{equation}\label{s1:eq:poly-content-c-product}
 c_{N,j}=2^{r-1}(j+1)_{r-1}
 \frac{\displaystyle\prod_{\ell=0}^{2r-2}(2j+2\ell+1)}{(2r-1)!!}.
\end{equation}
The ratio in this expression is an integer.  Indeed, let $q=\ell_0^e$
be any power of an odd prime.  Its numerator consists of $2r-1$
consecutive terms of an arithmetic progression of difference $2$.
Because $2$ is invertible modulo $q$, at least
$\lfloor(2r-1)/q\rfloor$ of those terms are divisible by $q$.
The denominator $(2r-1)!!$ contains only the odd integers between
$1$ and $2r-1$, so it contains at most that many multiples of $q$.
Summing these inequalities over $e$ proves that the numerator has
at least the denominator's valuation at every odd prime.
There is no factor $2$ in the denominator.
Thus the ratio, and hence every $c_{N,j}$, is integral.
Since the leading coefficient of $U_{N-1}$ is $(-1)^{N-1}$,
the stated leading coefficient of $B_N$ follows as well.
\end{proof}

\subsubsection{The complete third layer of divisibility}

The only finite summation used in the following corollary is
\begin{equation}\label{s1:eq:poly-content-terminating-input}
 \mathcal T_{(q+1)/2}(q^2)=(-1)^{(q-1)/2}q
             \qquad(q\ge1\text{ odd}).
\end{equation}
Identity~\eqref{s1:eq:poly-content-terminating-input} was proved self-containedly in \eqref{s1:eq:256termination}. Thus the following theorem is proved; there is no external summation or supercongruence input.

\begin{theorem}[All-length integrality for the $256$ sum]
\label{s1:thm:poly-content-integrality}
For every odd prime $p$ and every positive integer $n$, put
\[
 \varepsilon_p=(-1)^{(p-1)/2},\qquad
 T_N=\mathcal T_N(0),\qquad
 \nu=1+v_p(n)+v_p(C_n).
\]
Then
\[
 v_p(T_{pn}-\varepsilon_p pT_n)\ge3\nu.
\]
Consequently Sun's complete normalized quotient in (2.15),
\[
 w_{p,n}=\frac{256^{n-1}}
 {(pn)^3\binom{2n-1}{n-1}^{\!3}}
       (T_{pn}-\varepsilon_p pT_n),
\]
is $p$-integral, including when $p\mid n$ or $p\mid C_n$.
\end{theorem}

\begin{proof}
In the variable $x$, define
\[
 \mathcal N(x)=\mathscr D_{pn}(x^2)
     \bigl(\mathcal T_{pn}(x^2)-\varepsilon_p p\mathcal T_n(x^2/p^2)\bigr),
\qquad
 P(x)=\prod_{j=0}^{n-1}\bigl(x^2-p^2(2j+1)^2\bigr).
\]
Both are polynomials over $\mathbb Q$.
At $x=p(2j+1)$, the two finite sums terminate at
$(p(2j+1)-1)/2$ and $j$, respectively.  Their denominators are nonzero
because all $p(2j+1)$ are odd while the denominator roots are even.
Using \eqref{s1:eq:poly-content-terminating-input} and
\[
 (-1)^{(p(2j+1)-1)/2}=\varepsilon_p(-1)^j,
\]
the two values cancel exactly.  Evenness supplies the negative roots.
All $2n$ roots are distinct, so $P$ divides $\mathcal N$ over $\mathbb Q[x]$.

We now track the coefficient content before this division.
Legendre's formula gives $v_p(C_{pn})=v_p(C_n)$, so the long term
$A_{pn}(x^2)$ lies in $pnC_n\mathbb Z_{(p)}[x]$ by
Theorem~\ref{s1:thm:poly-content-256}.
For the short term, put
\[
 \mathscr D_{\mathrm{unit}}(x)=
    \prod_{\substack{1\le i<pn\\p\nmid i}}(16i^2-x^2)\in\mathbb Z[x].
\]
Exact cancellation gives
\[
 \mathscr D_{pn}(x^2)\mathcal T_n(x^2/p^2)
 =\mathscr D_{\mathrm{unit}}(x)\,p^{2(n-1)} A_n(x^2/p^2).
\]
Since $\deg_Y A_n\le n-1$ and
$A_n/(nC_n)\in\mathbb Z[1/2][Y]$, the polynomial
$p^{2(n-1)}A_n(x^2/p^2)$ still lies in
$nC_n\mathbb Z_{(p)}[x]$: its coefficient of $x^{2j}$ acquires
the nonnegative power $p^{2(n-1-j)}$.
Multiplication by $p\varepsilon_p$ gives the same content $pnC_n$
as for the long term.  Therefore
\[
 \mathcal N\in pnC_n\mathbb Z_{(p)}[x].
\]
The polynomial $P$ is monic and integral.  Lemma~\ref{lem:monic-nodes} preserves the coefficient ideal over $\mathbb Z_{(p)}$, hence
\[
 \mathcal N=P H,\qquad H\in pnC_n\mathbb Z_{(p)}[x].
\]
This step is stronger than divisibility only over $\mathbb Q[x]$.

Write $O_n=\prod_{j=0}^{n-1}(2j+1)=n!C_n/2^n$.
At zero,
\[
 P(0)=(-1)^n p^{2n}O_n^2,\qquad
 \mathscr D_{pn}(0)=16^{pn-1}((pn-1)!)^2.
\]
Using
\[
 v_p((pn-1)!)=n-1+v_p((n-1)!),
\]
we obtain the exact valuation difference
\[
 v_p(P(0))-v_p(\mathscr D_{pn}(0))
 =2n+2v_p(O_n)-2v_p((pn-1)!)
 =2\bigl(1+v_p(n)+v_p(C_n)\bigr)=2\nu.
\]
The content estimate gives $v_p(H(0))\ge \nu$.
Since $T_{pn}-\varepsilon_p pT_n=P(0)H(0)/\mathscr D_{pn}(0)$,
the sum of these bounds is $3\nu$.
Finally $\binom{2n-1}{n-1}=C_n/2$, and every omitted power of $2$
is a $p$-adic unit.  The normalized denominator has valuation $3\nu$,
which proves the last assertion.
\end{proof}

\subsection{Propagation of the 256 Euler residue to every multiplier}
\label{s1:sec:256residue}

Write
\[
 U_j(Y)=\prod_{i=1}^j((2i-1)^2-Y),\qquad
 Q_N(x)=\prod_{i=1}^{N-1}(16i^2-x^2),\qquad
 L_N=\frac{N\binom{2N}{N}}{2\,4^{N-1}}.
\]
The integer polynomial formula proved in the preceding section is
\begin{equation}\label{s1:eq:256Bexpforpropagation}
 Q_N(x)\mathcal S_N(x)=L_N B_N(x^2),\qquad
 B_N(Y)=\sum_{j=0}^{N-1}c_{N,j}U_j(Y)\in\mathbb Z[Y],
\end{equation}
where
\[
 c_{N,j}=\frac{(N-1)!(N-j)!(4N-2j-2)!}
 {(2j)!(2N-2j)!(2N-j-1)!}.
\]
In particular $\deg B_N=N-1$, and its leading coefficient is
$(-1)^{N-1}(2N-1)$, since $c_{N,N-1}=2N-1$.
This section proves residue propagation from this explicit formula.

\subsubsection{An exact polynomial congruence}

\begin{theorem}\label{s1:thm:256Brecursion}
Let $p$ be an odd prime, ${h}=(p-1)/2$, and $n\ge1$. Set
$W(Y)=-Y(1-Y^{h})^2$. Then in $\mathbb F_p[Y]$,
\begin{equation}\label{s1:eq:256Brecursion}
 B_{pn}(Y)=W(Y)^{n-1}
 \bigl(B_p(Y)+2(n-1)B_p(0)(1-Y^{h})\bigr).
\end{equation}
For $p\ge5$ this implies
\begin{equation}\label{s1:eq:256coefficientpropagation}
 [Y^n]B_{pn}(Y)=(-1)^{n-1}[Y]B_p(Y)\pmod p.
\end{equation}
\end{theorem}

\begin{proof}
Put $N=pn$ and $r=N-j$. The factorial formula for $c$ can be rewritten
\begin{equation}\label{s1:eq:256crform}
 c_{N,N-r}=2^{r-1}(N-r+1)_{r-1}
 \frac{\displaystyle\prod_{\ell=0}^{2r-2}(2N-2r+1+2\ell)}
 {(2r-1)!!}.
\end{equation}
The odd quotient in this formula is an integer, independently of $N$.
For completeness, for every odd prime power $q$ its numerator contains
at least $\lfloor(2r-1)/q\rfloor$ multiples of $q$, whereas its
denominator contains exactly
$\lfloor(r+(q-1)/2)/q\rfloor$.
The first quantity is at least the second: writing $r=tq+s$,
$0\le s<q$, their difference is $t-1$ if $s=0$ and $t$ otherwise;
when $s=0$ one has $t\ge1$. Thus every odd prime has nonnegative
valuation in the quotient. Its denominator is odd, proving the assertion.

If $r\ge p+1$, the integer rising-factorial factor in
\eqref{s1:eq:256crform} contains $N-p$, a multiple of $p$.
Therefore $c_{N,N-r}=0\pmod p$.
If ${h}+2\le r\le p$, the odd numerator contains both
$2N-p$ and $2N+p$, whereas $(2r-1)!!$ contains exactly one multiple
of $p$. It has no multiple of $p^2$, since $2r-1<2p\le p^2$.
Again $c_{N,N-r}=0\pmod p$.

If $1\le r\le{h}$, the denominator in \eqref{s1:eq:256crform} is
a unit, and replacing $N=pn$ by $p$ leaves all its factors unchanged
modulo $p$. Hence
\[
 c_{pn,pn-r}\equiv c_{p,p-r}\pmod p.
\]
For $r={h}+1$, the denominator contains the single factor $p$;
the odd numerator ranges from $(2n-1)p$ to $(2n+1)p-2$ in steps of
two and contains the unique multiple $(2n-1)p$.
Canceling this factor against the denominator's $p$ leaves $2n-1$,
and all remaining denominator factors are units. Therefore
\[
 c_{pn,p(n-1)+{h}}\equiv(2n-1)c_{p,{h}}\pmod p.
\]
This argument remains valid when $p\mid2n-1$; the displayed residue
then vanishes. Thus the only possibly surviving indices are
$j=p(n-1)+s$, ${h}\le s<p$.

One complete block of $p$ odd factors satisfies
\[
 \prod_{i=1}^p((2i-1)^2-Y)
 =-Y(1-Y^{h})^2=W(Y)\quad\hbox{in }\mathbb F_p[Y],
\]
so $U_{p(n-1)+s}(Y)=W(Y)^{n-1}U_s(Y)$.
Using the preceding coefficient congruences in
\eqref{s1:eq:256Bexpforpropagation} yields
\[
 B_{pn}=W^{n-1}\bigl(B_p+2(n-1)c_{p,{h}}U_{h}\bigr).
\]
The odd residues $1,3,\ldots,p-2$ contain exactly one member from
each pair $\{a,-a\}$ of nonzero residues, so their squares run once
through the nonzero squares. Consequently
\[
 U_{h}(Y)=U_{h}(0)(1-Y^{h}).
\]
All terms of $B_p$ other than the $j={h}$ term vanish at $Y=0$
modulo $p$: terms $j<{h}$ have coefficient divisible by $p$, and
terms $j>{h}$ contain the factor $p^2-Y$.
Thus $B_p(0)=c_{p,{h}}U_{h}(0)$, giving
\eqref{s1:eq:256Brecursion}.
For $p\ge5$, ${h}\ge2$. After factoring out
$(-1)^{n-1}Y^{n-1}$, all factors $1-Y^{h}$ have zero linear
coefficient. Taking the coefficient of $Y^n$ proves
\eqref{s1:eq:256coefficientpropagation}.
\end{proof}

\subsubsection{The complete denominator and the exact normalization unit}

Fix an odd prime $p$ and $n\ge1$, and put
\[
 \varepsilon=(-1)^{(p-1)/2},\quad
 \mathcal D(x)=\mathcal S_{pn}(x)-\varepsilon p\mathcal S_n(x/p),\quad
 P(x)=\prod_{j=0}^{n-1}(x^2-p^2(2j+1)^2).
\]
The terminating identity already proved shows that $P$ divides
$Q_{pn}(x)\mathcal D(x)$ over $\mathbb Q[x]$.
Let
\[
 R_{p,n}(x)=\prod_{\substack{1\le i<pn\\p\nmid i}}(16i^2-x^2).
\]
There is an exact canceled formula
\begin{equation}\label{s1:eq:256normalizednumerator}
 \frac{Q_{pn}(x)\mathcal D(x)}{L_{pn}}
 =B_{pn}(x^2)
 -\varepsilon 4^{(p-1)n}\frac{C_n}{C_{pn}}
     p^{2n-2}B_n(x^2/p^2)R_{p,n}(x),
\end{equation}
where $C_n=\binom{2n}{n}$.
To see the power of $p$, use
\[
 Q_n(x/p)=p^{-2n+2}\prod_{i=1}^{n-1}(16p^2i^2-x^2),
\]
whose latter product is a subset of the long denominator factors.

Both sides of \eqref{s1:eq:256normalizednumerator} have coefficients
in $\mathbb Z_p$. Indeed $\deg B_n=n-1$, so
$p^{2n-2}B_n(x^2/p^2)$ has integral coefficients.
Moreover $C_{pn}/C_n$ is a $p$-adic unit and is $1\pmod p$.
For an elementary verification, write
\[
 (pm)!=p^m m!\mathfrak U_p(pm),\quad
 \mathfrak U_p(pm)=\prod_{\substack{1\le i\le pm\\p\nmid i}}i.
\]
Then $C_{pn}/C_n=\mathfrak U_p(2pn)/\mathfrak U_p(pn)^2$, and complete blocks give
$\mathfrak U_p(pm)\equiv(-1)^m\pmod p$.

Lemma~\ref{lem:monic-nodes} therefore gives
\begin{equation}\label{s1:eq:256Jdef}
 J_{p,n}(x):=\frac{Q_{pn}(x)\mathcal D(x)}{L_{pn}P(x)}
 \in\mathbb Z_p[x].
\end{equation}
This also proves the full integrality bound, with no restriction on $n$:
\[
 v_p(T_{pn}-\varepsilon pT_n)
 \ge3\bigl(1+v_p(n)+v_p(C_n)\bigr).
\]
Indeed $v_p(L_{pn})=1+v_p(n)+v_p(C_n)$, while
$v_p(P(0)/Q_{pn}(0))$ is twice that number.

For $p\ge5$, the constant coefficient of $J_{p,n}$ is especially simple.
Modulo $p$, $P(x)=x^{2n}$ and
\[
 R_{p,n}(x)=(1-x^{p-1})^{2n}.
\]
The normalized short term in \eqref{s1:eq:256normalizednumerator} is
\[
 \varepsilon(2n-1)(-x^2)^{n-1}(1-x^{p-1})^{2n}\pmod p.
\]
Here only the top coefficient of $B_n$ survives the multiplication by
$p^{2n-2}$. Since $p-1\ge4$, this short term has zero coefficient
at $x^{2n}$. Hence
\begin{equation}\label{s1:eq:256Jconstant}
 J_{p,n}(0)\equiv[x^{2n}]B_{pn}(x^2)=[Y^n]B_{pn}(Y)\pmod p.
\end{equation}

The original Sun normalization is
\[
 w_{p,n}=\frac{T_{pn}-\varepsilon pT_n}{32p^3n^3b_n},
 \qquad b_n=\frac{C_n^3}{256^n}.
\]
By \eqref{s1:eq:256Jdef}, it is exactly
\begin{equation}\label{s1:eq:256unitidentity}
 w_{p,n}=\mathcal U_{p,n}J_{p,n}(0),\qquad
 \mathcal U_{p,n}
 =(-1)^n64^{(1-p)n}
 \frac{p^{2n}(2pn)!(n!)^4}{((pn)!)^4(2n)!}.
\end{equation}
This unit formula follows by substituting
\[
 P(0)=(-1)^np^{2n}\left(\frac{(2n)!}{2^n n!}\right)^2,
 \quad Q_{pn}(0)=16^{pn-1}((pn-1)!)^2,
 \quad L_{pn}=\frac{pnC_{pn}}{2\,4^{pn-1}}.
\]
It does not invert $n$ or $C_n$ modulo $p$.
Factorial splitting simplifies the factorial ratio in
\eqref{s1:eq:256unitidentity} to
$\mathfrak U_p(2pn)/\mathfrak U_p(pn)^4$, which is a unit congruent to one.
Also $64^{(1-p)n}\equiv1\pmod p$.
Therefore
\[
 \mathcal U_{p,n}\equiv(-1)^n\pmod p.
\]
Combining this with \eqref{s1:eq:256Jconstant} gives
\begin{equation}\label{s1:eq:256wcoefficient}
 w_{p,n}\equiv(-1)^n[Y^n]B_{pn}(Y)\pmod p.
\end{equation}

\subsubsection{Integral residue propagation}

For every prime $p\ge5$ and every integer $n\ge1$,
\[
 w_{p,n}\in\mathbb Z_p,\qquad w_{p,n}\equiv w_{p,1}\pmod p.
\]
Indeed the integrality follows from \eqref{s1:eq:256Jdef} and
\eqref{s1:eq:256unitidentity}. Equations
\eqref{s1:eq:256coefficientpropagation} and \eqref{s1:eq:256wcoefficient} give
\[
 w_{p,n}\equiv(-1)^n(-1)^{n-1}[Y]B_p(Y)
 =-[Y]B_p(Y)\equiv w_{p,1}\pmod p.
\]
This proof covers $p\mid n$ and $p\mid C_n$ without a separate
unit-denominator assumption.

The remaining Euler coefficient is evaluated below.

\subsubsection{An elementary evaluation of the remaining Euler coefficient}
\label{s1:sec:256selfcontainedseed}

Let $p>3$ be prime and ${h}=(p-1)/2$.  We prove
\begin{equation}\label{s1:eq:256eulercoefficient}
 [Y]B_p(Y)\equiv E_{p-3}\pmod p,
\end{equation}
with the Euler convention of Lemma~\ref{lem:euler-basic}.
Combined with the already proved congruence
$w_{p,n}\equiv-[Y]B_p(Y)\pmod p$, this proves Sun's (2.15)
for every positive integer $n$ without an external $n=1$ seed.

\paragraph{The coefficient as a reciprocal-binomial sum}

Recall
\[
 B_p(Y)=\sum_{j=0}^{p-1}c_{p,j}U_j(Y),\qquad
 U_j(Y)=\prod_{l=0}^{j-1}((2l+1)^2-Y).
\]
The coefficient-support argument already proved gives
$c_{p,j}\equiv0\pmod p$ for $j<{h}$.
For $1\le r\le{h}$, the integral product formula for $c$ gives
\begin{align*}
 c_{p,p-r}
 &\equiv 2^{r-1}(-1)^{r-1}(r-1)!
  \frac{(-1)^r(2r-1)!!(2r-3)!!}{(2r-1)!!}\\
 &=-(2r-2)!\pmod p.
\end{align*}
Here $(-1)!!=1$, and every canceled denominator is a $p$-adic unit.
The product $U_{h}(Y)$ has the nonzero squares in $\mathbb F_p$
as its roots, so it is a constant multiple of $1-Y^{h}$.
Since ${h}\ge2$, its linear coefficient is zero.

On the other hand,
\[
 U_p(Y)=-Y(1-Y^{h})^2\quad\hbox{in }\mathbb F_p[Y].
\]
For $1\le r\le{h}$, the omitted last $r$ factors in
$U_p/U_{p-r}$ have constant product $((2r-1)!!)^2$ modulo $p$.
As $U_{p-r}(0)=0$, differentiating this finite product at zero gives
\[
 [Y]U_{p-r}(Y)=-\frac1{((2r-1)!!)^2}\quad\hbox{in }\mathbb F_p.
\]
Consequently
\begin{equation}\label{s1:eq:256inversebinomial}
 [Y]B_p(Y)\equiv
 \sum_{r=1}^{{h}}\frac{(2r-2)!}{((2r-1)!!)^2}
 =\sum_{k=0}^{{h}-1}\frac{4^k}{(2k+1)^2\binom{2k}{k}}
 \pmod p.
\end{equation}
All displayed denominators are prime to $p$.
For $0\le k\le{h}$,
\[
 \frac1{4^k}\binom{2k}{k}
 =\frac{(1/2)_k}{k!}\equiv(-1)^k\binom{{h}}{k}\pmod p.
\]
Replacing $k$ by ${h}-j$ in \eqref{s1:eq:256inversebinomial}, and
using $2k+1\equiv-2j\pmod p$, therefore gives
\begin{equation}\label{s1:eq:256Fhalf}
 [Y]B_p(Y)\equiv\frac{(-1)^{h}}{4}
 \sum_{j=1}^{{h}}\frac{(-1)^j}{j^2\binom{{h}}{j}}
 \pmod p.
\end{equation}

\paragraph{Two finite identities proved from polynomial integration}

For $m\ge1$, set
\[
 S_m=\sum_{j=1}^m\frac{(-1)^j}{j\binom mj},\qquad
 F_m=\sum_{j=1}^m\frac{(-1)^j}{j^2\binom mj},
\]
and put $S_0=F_0=0$.  Repeated integration by parts gives the finite
polynomial integral
\[
 \frac1{j\binom mj}=
 \int_0^1 t^{j-1}(1-t)^{m-j}\,dt.
\]
There are only finitely many terms.  The finite geometric identity
\[
 \sum_{j=1}^m(-1)^j t^{j-1}(1-t)^{m-j}
 =-\bigl((1-t)^m-(-t)^m\bigr)
\]
thus gives the exact rational identity
\begin{equation}\label{s1:eq:256Sm}
 S_m=\frac{(-1)^m-1}{m+1}.
\end{equation}
For $1\le j<m$, use
$\binom mj^{-1}=(m-j)/(m\binom{m-1}{j})$ to obtain
\[
 F_m-F_{m-1}=-\frac1m S_{m-1}+\frac{(-1)^m}{m^2}
 =\frac{1+2(-1)^m}{m^2}.
\]
Summing from $m=1$ yields another exact identity:
\begin{equation}\label{s1:eq:256Fm}
 F_m=\sum_{j=1}^m\frac1{j^2}
       +2\sum_{j=1}^m\frac{(-1)^j}{j^2}.
\end{equation}
In $\mathbb F_p$, the sum of the inverse squares of all nonzero
elements is zero, and pairing $j$ with $p-j$ gives
\[
 \sum_{j=1}^{{h}}\frac1{j^2}=0.
\]
For example, the full sum is zero because multiplication by an
element $a$ with $a^2\ne1$ permutes the nonzero field elements and
multiplies this sum by $a^{-2}\ne1$; such an element exists for
$p>3$.  Combining \eqref{s1:eq:256Fhalf} and \eqref{s1:eq:256Fm} gives
\begin{equation}\label{s1:eq:256alternatinghalf}
 [Y]B_p(Y)\equiv\frac{(-1)^{h}}{2}
 \sum_{j=1}^{{h}}\frac{(-1)^j}{j^2}\pmod p.
\end{equation}

\paragraph{The Euler polynomial finite difference}

By Lemma~\ref{lem:euler-basic}, the polynomials $E_m(x)$ belong to
$\mathbb Z[1/2][x]$ and satisfy
\[
 E_m(x+1)+E_m(x)=2x^m,\qquad
 E_m(1/2)=2^{-m}E_m,\qquad
 E_m(1-x)=(-1)^mE_m(x).
\]
For positive even $m$, these identities give $E_m(1)=E_m(0)=0$.

Take $m=p-3$, which is positive and even.  Alternating and summing
the finite differences at $j=1,\ldots,{h}$ gives the exact identity
\[
 2\sum_{j=1}^{{h}}(-1)^j j^m
 =(-1)^{h}E_m({h}+1)-E_m(1).
\]
Since ${h}+1\equiv1/2\pmod p$ and all polynomial denominators
are powers of two, Fermat's theorem now gives
\[
 2\sum_{j=1}^{{h}}\frac{(-1)^j}{j^2}
 \equiv(-1)^{h}2^{-(p-3)}E_{p-3}
 \equiv4(-1)^{h} E_{p-3}\pmod p.
\]
Substitution in \eqref{s1:eq:256alternatinghalf} proves
\eqref{s1:eq:256eulercoefficient}.  In particular the already proved
arbitrary-multiplier reduction yields
\[
 w_{p,n}\in\mathbb Z_p,\qquad
 w_{p,n}\equiv-E_{p-3}\pmod p
 \qquad(p>3,\ n\ge1).
\]
This finite argument completes the Euler evaluation without an external prime-level supercongruence.

\begin{theorem}[Sun's (2.15)]\label{s1:thm:256complete}
For every prime $p>3$ and every integer $n\ge1$,
\[
 \boxed{\frac{256^{n-1}}
 {(pn)^3\binom{2n-1}{n-1}^{\!3}}
 \left(T_{pn}-\left(\frac{-1}{p}\right)pT_n\right)
 \equiv-E_{p-3}\pmod p.}
\]
The normalized left side is $p$-integral for every such $n$, including
$p\mid n$ and $p\mid\binom{2n}{n}$.
\end{theorem}
\begin{proof}
Integrality and the coefficient reduction were proved in
\eqref{s1:eq:256Jdef}--\eqref{s1:eq:256wcoefficient}.
The polynomial congruence \eqref{s1:eq:256coefficientpropagation} gives
$w_{p,n}\equiv-[Y]B_p(Y)\pmod p$, and
\eqref{s1:eq:256eulercoefficient} identifies this coefficient with $E_{p-3}$.
\end{proof}

\section{The denominator \texorpdfstring{$-512$}{-512}}
\label{sec:m512}
Throughout this section $p>3$ is prime, $n\ge1$,
$\varepsilon=\left(\frac{-1}{p}\right)$, and
$\eta=\left(\frac{-2}{p}\right)=\varepsilon\left(\frac2p\right)$.
Put
\[
 T_N^-=\sum_{j=0}^{N-1}(6j+1)\frac{C_j^3}{(-512)^j},\qquad
 w_{p,n}^-=\frac{(-512)^n(T_{pn}^--\eta pT_n^-)}{p^3n^3C_n^3}.
\]
All polynomial symbols below are local to this section. Unit factorials
are denoted by $\mathfrak U_p(t)=\prod_{1\le i\le t,\,p\nmid i}i$,
so they cannot be confused with the deformed sums $V_N(a)$.

\begin{theorem}[Sun's formula (2.16)]\label{m512:thm:target}
For every $p>3$ and $n\ge1$,
\[
 w_{p,n}^-\in\mathbb Z_p,\qquad
 w_{p,n}^-\equiv w_{p,1}^-\equiv-4E_{p-3}(1/4)\pmod p.
\]
The integrality and propagation to $n=1$ are proved below without an
external summation identity. The last equality uses only Mao's
prime-level theorem \cite[Theorem~1.5, equation~(1.7)]{Mao2024}:
\begin{equation}\label{m512:eq:mao}
 T_p^-\equiv\eta p+\frac{p^3}{16}E_{p-3}(1/4)\pmod{p^4}
 \qquad(p>3).
\end{equation}
Its truncation is the full range $0\le j\le p-1$.
\end{theorem}

\subsection{A finite deformation and its elementary certificate}

For \(N\ge1\), set \[
P_j(a)=\frac{(a)_j^2(1-a)_j}{j!^2(a+1/2)_j}(-1/8)^j,
\qquad V_N(a)=\sum_{j<N}(3j+a)P_j(a).
\] All assertions below are rational identities in \(a\); evaluation at the integers used below is regular. In particular, \(2V_N(1/2)=T_N^-\).

Let \(r_0(a)=0\) and \(r_j(a)=4(2a+1)j^2/(j-a)\) for \(j\ge1\).

\begin{lemma}[Finite certificate and node data]\label{m512:lem:certificate}
Let $N\ge1$. For every $j\ge0$,
\begin{equation}\label{m512:eq:1}
a(3j+a+1)P_j(a+1)-(2a+1)(3j+a)P_j(a)
 =r_{j+1}(a)P_{j+1}(a)-r_j(a)P_j(a),
\end{equation}
and consequently
\begin{equation}\label{m512:eq:2}
aV_N(a+1)-(2a+1)V_N(a)
 =\frac{(-1)^N8^{1-N}(a)_N^2(1-a)_{N-1}}
 {(N-1)!^2(a+3/2)_{N-1}}.
\end{equation}
For every integer $m$ with $0\le m<N$,
\begin{equation}\label{m512:eq:3}
V_N(-m)=0,\qquad
V_N'(-m)=\frac{2^m}{C_m},
\end{equation}
\begin{equation}\label{m512:eq:4}
V_N(m+1)=\frac{(2m+1)C_m}{2^m}.
\end{equation}
\end{lemma}
\begin{proof}
To check \eqref{m512:eq:1}, use
\[
\frac{P_{j+1}(a)}{P_j(a)}
 =-\frac{(a+j)^2(j+1-a)}{4(j+1)^2(2a+2j+1)},\qquad
\frac{P_j(a+1)}{P_j(a)}
 =-\frac{(a+j)^2(2a+1)}{a(j-a)(2a+2j+1)}.
\]
After clearing denominators, the only remaining identity is
\((a+j)^2+(3j+a)(j-a)-4j^2=0\). Summing \eqref{m512:eq:1} over
$0\le j<N$ and cancelling the removable factors in its endpoint gives
\eqref{m512:eq:2}.

For every integer \(0\le m<N\), the right side of \eqref{m512:eq:2} has a
double zero at \(a=-m\). Since \(V_N(1)=1\), evaluation and
differentiation of \eqref{m512:eq:2} at zero give \(V_N(0)=0\) and
\(V_N'(0)=1\). For \(1\le m<N\), evaluation at $a=-m$ gives
\(V_N(-m)=mV_N(1-m)/(2m-1)\), which is zero by induction, and
differentiation then gives \(V_N'(-m)=mV_N'(1-m)/(2m-1)\). Induction down
the negative integers proves \eqref{m512:eq:3}. For integers
\(1\le m<N\), the right side of \eqref{m512:eq:2} vanishes at \(a=m\), so
$V_N(m+1)=(2m+1)V_N(m)/m$. Upward induction from $V_N(1)=1$ proves
\eqref{m512:eq:4}.
\end{proof}

\subsection{Integer polynomials and their block propagation}
For $N\ge1$ put
\[
L_N(a)=(N-1)!^2\, 8^{N-1}(a+1/2)_{N-1}.
\]

\begin{lemma}[Integer quotient and block propagation]\label{m512:lem:integer}
For every $N\ge1$ there is a monic polynomial $B_N\in\mathbb Z[a]$ of
degree $2N-2$ such that
\begin{equation}\label{m512:eq:5}
L_N(a)V_N(a)=(a)_N B_N(a).
\end{equation}
One has $B_1=1$ and
\begin{equation}\label{m512:eq:6}
(a+N)B_{N+1}(a)
 =4N^2(2a+2N-1)B_N(a)+(a+3N)(a-N)_{2N}.
\end{equation}
Let $p$ be an odd prime and put \(f(a)=a^p-a\in\mathbb F_p[a]\). Then, for
all $m\ge0$ and $n\ge1$,
\begin{equation}\label{m512:eq:7}
B_{pm+s}(a)\equiv f(a)^{2m}B_s(a)
 \quad(1\le s\le p),\qquad
B_{pn}(a)\equiv f(a)^{2n-2}B_p(a)\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Clearing each summand shows that \(L_NV_N\in\mathbb Z[a]\): its \(j\)-th
term is
\[
(-1)^j8^{N-1-j}\left(\frac{(N-1)!}{j!}\right)^2
 (a)_j^2(1-a)_j(a+j+1/2)_{N-1-j}(3j+a).
\]
The powers of 8 clear all powers of 2 in the remaining half-integer
factors. The polynomial is monic of degree \(3N-2\). By
\eqref{m512:eq:3}, it is divisible by the monic polynomial \((a)_N\).
Lemma~\ref{lem:monic-nodes}, over $\mathbb Z$, therefore gives
\eqref{m512:eq:5}, and $B_1=1$. Comparing consecutive partial sums gives
the recurrence \eqref{m512:eq:6}. No division by a nonunit coefficient
occurs: the divisor \(a+N\) is monic.

For $m\ge1$, at $N=pm$, \eqref{m512:eq:6} gives $B_{pm+1}\equiv f^{2m}$;
the case $m=0$ follows from $B_1=1$. For \(1\le s<p\), use
\((a-pm-s)_{2pm+2s}\equiv f^{2m}(a-s)_{2s}\) modulo \(p\) in
\eqref{m512:eq:6} and induct on \(s\). Cancellation of the nonzero
polynomial \(a+s\) in \(\mathbb F_p[a]\) is valid. This proves
\eqref{m512:eq:7}.
\end{proof}

\subsection{The analytic node multiplier}

Let $J\in\mathbb Z_p[[X]]$ be the series of Lemma~\ref{lem:macro-J}.
Thus $J(0)=1$, $J(pM)=c_{pM}/c_M$, and $J(X)J(-X)=1$.
For every positive odd integer $u$, write
$m=(pu-1)/2$ and $j=(u-1)/2$; the same lemma gives the exact identity
\[
 \frac{c_m}{c_j}=\varepsilon J(-pu/2),\qquad
 \varepsilon=\left(\frac{-1}{p}\right).
\]
In this application $p>3$, so $2$ is a unit, both arguments lie in
$p\mathbb Z_p$, and no assumption that $c_j$ is a unit is required.

Define the analytic series on \(p\mathbb Z_p\) \begin{equation}\label{m512:eq:11}
\lambda=2^{p-1},\qquad\kappa_p=\frac{\log\lambda}{p}\in\mathbb Z_p,\qquad
\mathcal R_-(X)=\eta\exp(-\kappa_p X/2)J(X/2)=\sum_{k\ge0}r_kX^k.
\end{equation} Writing $J(X)=\sum_{j\ge0}j_jX^j$, its coefficient of $X^k$ is
\[
 r_k=\eta\sum_{i=0}^k\frac{(-\kappa_p/2)^i}{i!}
                 \frac{j_{k-i}}{2^{k-i}}.
\]
Every $j_{k-i}$ is integral and $v_p(i!)\le v_p(k!)$. The reflection
identity for $J$ cancels the two exponential factors. Consequently it satisfies \begin{equation}\label{m512:eq:12}
\mathcal R_-(0)=\eta,\quad \mathcal R_-(X)\mathcal R_-(-X)=1,\quad
v_p(r_k)\ge-v_p(k!).
\end{equation} In particular, it is not claimed that \(\mathcal R_-\in\mathbb Z_p[[X]]\). The factorial loss in \eqref{m512:eq:12} is retained in every estimate below. Using Lemma~\ref{lem:macro-J}, Euler's criterion for \((2/p)\), and the fact that \(u\) is odd, one obtains the exact node ratios \begin{equation}\label{m512:eq:13}
\mathcal R_-(pu)=\frac{2^m/C_m}{2^j/C_j},\qquad
\mathcal R_-(-pu)=\frac{C_m/2^m}{C_j/2^j}.
\end{equation} Indeed \(2^{(p-1)/2}=(2/p)\exp(\tfrac12\log\lambda)\) in \(\mathbb Z_p^\times\). Writing $h=(p-1)/2$, we have $hu=m-j$ and
\[
\begin{aligned}
 \mathcal R_-(-pu)
 &=\eta\varepsilon\left(\frac2p\right)^u2^{hu}\frac{c_m}{c_j}\\
 &=2^{m-j}4^{j-m}\frac{C_m}{C_j}
  =\frac{C_m/2^m}{C_j/2^j}.
\end{aligned}
\]
Here $u$ is odd and $\eta\varepsilon(2/p)=1$.
Reflection in \eqref{m512:eq:12} gives the ratio at $pu$, completing
the proof of \eqref{m512:eq:13}.

\subsection{The long-minus-short expression and its exact roots}

Set \[
\begin{aligned}
a&=(1-X)/2,\qquad \Psi_N(X)=2V_N((1-X)/2),\\
Q_N(X)&=L_N((1-X)/2)\Psi_N(X)=2(a)_NB_N(a).
\end{aligned}
\] Thus \(\Psi_N(0)=T_N^-\), \(Q_N\in\mathbb Z[1/2][X]\), and \(\deg Q_N=3N-2\). Define \begin{equation}\label{m512:eq:14}
A(X)=p\frac{L_{pn}((1-X)/2)}{L_n((1-X/p)/2)}Q_n(X/p),
\qquad F(X)=Q_{pn}(X)-\mathcal R_-(X)A(X).
\end{equation} The quotient in \eqref{m512:eq:14} is a polynomial; explicitly it is \begin{equation}\label{m512:eq:15}
\left(\frac{(pn-1)!}{(n-1)!}\right)^2
8^{(p-1)n}p^{n-1}
\prod_{1\le i<pn,\ p\nmid i}(i-X/2).
\end{equation} If \(D=3n-2\) and \(A(X)=\sum_l A_lX^l\), \eqref{m512:eq:15} gives \begin{equation}\label{m512:eq:16}
v_p(A_l)\ge\max(D-l,0).
\end{equation} This follows because the scalar in \(p\) times \eqref{m512:eq:15} has valuation exactly \(D\), while the coefficient of \(X^j\) in \(Q_n(X/p)\) has valuation at least \(-j\), with \(0\le j\le D\).

For each $u=2j+1$, $0\le j<n$, put $m=(pu-1)/2$.
Near $X=pu$ all denominators below are nonzero, and
\[
 F(X)=L_{pn}(a)\{\Psi_{pn}(X)-p\mathcal R_-(X)\Psi_n(X/p)\},
 \qquad a=(1-X)/2.
\]
The two summands in braces vanish at $X=pu$ by \eqref{m512:eq:3}. The chain rule gives
\[
 \Psi_{pn}'(X)=-V_{pn}'(a),\qquad
 \frac{d}{dX}\{p\Psi_n(X/p)\}=-V_n'((1-X/p)/2).
\]
Hence, at $X=pu$,
\begin{align*}
 F'(pu)&=L_{pn}(-m)\{-V_{pn}'(-m)+\mathcal R_-(pu)V_n'(-j)\}\\
 &=L_{pn}(-m)\left\{-\frac{2^m}{C_m}
                  +\mathcal R_-(pu)\frac{2^j}{C_j}\right\}=0.
\end{align*}
The $L_{pn}'$ and $\mathcal R_-'$ contributions vanish because the
corresponding zero values have already been proved. This establishes
at least a double zero. At $X=-pu$, \eqref{m512:eq:4} gives
\[
 \Psi_{pn}(-pu)=2pu\,C_m/2^m,\qquad
 p\Psi_n(-u)=2pu\,C_j/2^j;
\]
the second ratio in \eqref{m512:eq:13} makes their difference zero, establishing
at least a simple zero. The integer parameters $-m,m+1,-j,j+1$
avoid every half-integer denominator root. These are identities in
$\mathbb Q_p$, including when $p\mid u$; no denominator is being
inverted modulo $p$.
Consequently the analytic function \(F\) is divisible by \begin{equation}\label{m512:eq:17}
P(X)=\prod_{j=0}^{n-1}
 (X-p(2j+1))^2(X+p(2j+1)),\qquad d:=\deg P=3n.
\end{equation}

\subsection{Analytic monic division with a factorial coefficient loss}

Let $\alpha_1,\ldots,\alpha_d\in p\mathbb Z_p$ be the roots of $P$,
with multiplicities, and let $h_t(\alpha)$ be the complete homogeneous
symmetric polynomial of degree $t$. Thus $h_t(\alpha)\in p^t\mathbb Z_p$.
By \eqref{m512:eq:12} and \eqref{m512:eq:16}, the coefficients of $F=\sum f_jX^j$ satisfy
$v_p(f_j)\ge-j/(p-1)$. Since $1/(p-1)<1$, Lemma~\ref{lem:analytic-division}
applies; the exact node values and derivatives established above make its
remainder zero. It gives $F=PH$ with a convergent analytic quotient and
\begin{equation}\label{m512:eq:18}
H(0)=\sum_{t\ge0}f_{d+t}h_t(\alpha).
\end{equation}
We now check the stronger integrality estimate required at the constant term;
this does not follow merely from the existence of an analytic quotient.

The polynomial part \(Q_{pn}\) has integral coefficients. For the \(\mathcal R_-A\) part of \(f_{d+t}h_t\), put \(k+l=d+t\). If \(l\le D\), then \(k\ge t+2\) and \eqref{m512:eq:12}, \eqref{m512:eq:16} give \begin{equation}\label{m512:eq:19}
v_p(A_lr_kh_t)\ge k-2-v_p(k!).
\end{equation} If \(l>D\), then \(k\le t+1\) and the bound is \begin{equation}\label{m512:eq:20}
v_p(A_lr_kh_t)\ge t-v_p(k!).
\end{equation} For \(p\ge5\), these bounds are nonnegative. They are at least one for every \(t\ge1\); they tend to infinity with \(t\). For \eqref{m512:eq:19}, $k\ge t+2\ge2$; if $k\ge3$, the bound
$v_p(k!)\le(k-1)/(p-1)\le(k-1)/4$ gives a positive integer
$k-2-v_p(k!)$. For \eqref{m512:eq:20}, $k=0$ gives the bound $t$ directly,
and $1\le k\le t+1$ gives
$t-v_p(k!)\ge t-t/(p-1)\ge3t/4$.
This is at least one as an integer when $t\ge1$.
At $t=0$, the possible surviving cases are exactly $k=0,1,2$. At \(t=0\), \eqref{m512:eq:19} is at least one whenever \(k\ge3\). Thus \begin{equation}\label{m512:eq:21}
H(0)\in\mathbb Z_p,\qquad
H(0)\equiv[X^{3n}]Q_{pn}
 -\bigl(r_0A_{3n}+r_1A_{3n-1}+r_2A_{3n-2}\bigr)\pmod p.
\end{equation} This is the step that permits an analytic multiplier with controlled denominators. It proves that the constant term $H(0)$ is integral and makes no statement about the other coefficients of \(H\).

\subsection{Residue propagation and exact normalization}

Under \(a=(1-X)/2\), one has in \(\mathbb F_p[X]\) \[
f(a)=\frac X2(1-X^{p-1}).
\] The full-block identity $(a)_{pn}\equiv(a^p-a)^n\pmod p$, together with \eqref{m512:eq:7}, gives \begin{equation}\label{m512:eq:22}
Q_{pn}(X)=f(a)^{3n-3}Q_p(X)\pmod p,
\qquad
[X^{3n}]Q_{pn}=2^{3-3n}[X^3]Q_p\pmod p.
\end{equation} The second identity uses only \(p-1\ge4\). The leading coefficient of \(Q_n\) is \((-1)^n2^{3-3n}\). Factoring the factorial in \eqref{m512:eq:15} gives the unit scalar \(\mathfrak U_p(pn)^2 8^{(p-1)n}\equiv1\pmod p\) after its power of \(p\) is removed. Each complete unit block in its remaining product is \(X^{p-1}-1\). Therefore \begin{equation}\label{m512:eq:23}
A(X)\equiv2^{3-3n}X^{3n-2}(1-X^{p-1})^n\pmod p.
\end{equation} In particular, \(A_{3n}=A_{3n-1}=0\pmod p\). From \eqref{m512:eq:21}--\eqref{m512:eq:23}, \begin{equation}\label{m512:eq:24}
H(0)\equiv2^{3-3n}\bigl([X^3]Q_p-r_2\bigr)\pmod p.
\end{equation}

At zero, the exact quantities are \[
F(0)=(pn-1)!^3 8^{pn-1}(T_{pn}^--\eta pT_n^-),\qquad
P(0)=p^{3n}\left(\frac{n!C_n}{2^n}\right)^3.
\] Using \((pn-1)!=p^{n-1}(n-1)!\mathfrak U_p(pn)\) in \(F(0)=P(0)H(0)\) gives the exact equality \begin{equation}\label{m512:eq:25}
w_{p,n}^-=\mathcal U_{p,n}^{-}H(0),\qquad
\mathcal U_{p,n}^{-}=\frac{(-512)^n}{2^{3n}8^{pn-1}\mathfrak U_p(pn)^3}
 \in\mathbb Z_p^\times.
\end{equation} There has been no cancellation of a putative unit \(n\) or \(C_n\). Since \(\mathfrak U_p(pn)\equiv(-1)^n\pmod p\), \[
\mathcal U_{p,n}^{-}\equiv8^{n+1}\pmod p.
\] Equations \eqref{m512:eq:24} and \eqref{m512:eq:25} now give, for every positive \(n\), \[
w_{p,n}^-\equiv64\bigl([X^3]Q_p-r_2\bigr)
 \equiv w_{p,1}^-\pmod p.
\] This proves the propagation assertion of Theorem~\ref{m512:thm:target}. At $n=1$, Mao's input in \eqref{m512:eq:mao} yields $w_{p,1}^{-}=-64(T_p^{-}-\eta p)/p^3\equiv-4E_{p-3}(1/4)\pmod p$, completing its proof.

The precision needed to test or restate Theorem~\ref{m512:thm:target} before normalization is \begin{equation}\label{m512:eq:26}
T_{pn}^--\eta pT_n^-
 \equiv -\frac{4p^3n^3C_n^3}{(-512)^n}
 E_{p-3}(1/4)
 \pmod{p^{4+3v_p(n)+3v_p(C_n)}}.
\end{equation} In particular a bare modulus \(p^4\) does not verify the normalized claim when \(p\mid nC_n\).

\section{The full-length congruence with denominator 4096}
\label{sec:f4096}

In this section write
\[
 T_N=\sum_{k=0}^{N-1}(42k+5)\frac{C_k^3}{4096^k},\qquad
 T_0=0,\qquad \chi_p=(-1)^{(p-1)/2},
\]
and retain the common notation $C_n=\binom{2n}{n}$ and $D_n=C_n/2$.
Define
\begin{equation}\label{f4096:eq:w}
 w_{p,n}=\frac{4096^{n-1}}{(pn)^3D_n^3}
             \bigl(T_{pn}-\chi_p pT_n\bigr).
\end{equation}

\begin{theorem}\label{f4096:thm:target}
For every prime $p>3$ and every positive integer $n$,
\begin{equation}\label{f4096:eq:target}
 w_{p,n}\in\mathbb Z_p,\qquad w_{p,n}\equiv-E_{p-3}\pmod p.
\end{equation}
Thus, writing $r_p(n)=1+v_p(n)+v_p(C_n)$, one has
\[
 v_p(T_{pn}-\chi_p pT_n)\ge3r_p(n).
\]
At $p=7$ the normalized residue is $2$ and, for every $n\ge1$,
\[
 v_7(T_{7n}+7T_n)=3r_7(n).
\]
\end{theorem}

The congruence is Sun's equation (2.17) in Conjecture 22(i)
\cite{Sun2019}.  Its prime-length case was proved by Hu and Mao
\cite[Theorem~1.1]{HuMao2017}.  The proof here evaluates the Euler
coefficient for all lengths directly, including $n=1$, and uses no
external arithmetic input.  In particular, it applies at $p=7$ without
division by $1-1/64$.

The proof has three parts.  Lemma~\ref{f4096:lem:shift} gives the finite
shift identity, and Lemma~\ref{f4096:lem:jets} gives the exact odd-node
derivatives.  The cleared polynomial and its triple-root quotient give
an exact unit normalization in Theorem~\ref{f4096:thm:integrality}.
Theorem~\ref{f4096:thm:euler-coefficient} evaluates its required coefficient
over $\mathbb F_p$.

\subsection{The finite even polynomial}
The following polynomials come from the second Wilf--Zeilberger seed in
Example~VII of Au \cite{Au26}: specialize its parameters to $a=d=0$,
$b=X/2$, $c=-X/2$, keep the factors of its WZ mate that depend on the
summation index, and apply the additional telescoping step described in
footnote~14 of that paper. No summation formula from that paper is used: everything
needed is proved in Lemma~\ref{f4096:lem:shift}.

For $k\ge0$ define
\begin{align}
 V_k(X)&=\frac{\displaystyle\prod_{j=0}^{k-1}
                   ((2j+1)^2-X^2)^3}
                  {64^k((2k+1)!)^3},\label{f4096:eq:V}\\
 P_k(X)&=(42k+5)(2k+1)^3-6(2k+1)^2X^2+X^4,\label{f4096:eq:P}\\
 \Phi_N(X)&=\sum_{k=0}^{N-1}V_k(X)P_k(X)\qquad(N\ge1).
 \label{f4096:eq:Phi}
\end{align}
Empty products are $1$.  This is an even polynomial in $\mathbb Q[X]$ of degree
at most $6N-2$.  Since
\[
 \prod_{j=0}^{k-1}(2j+1)=\frac{(2k)!}{2^k k!},
\]
its constant term is exactly
\begin{equation}\label{f4096:eq:constant}
 \Phi_N(0)=T_N.
\end{equation}

\begin{lemma}[Finite shift certificate]\label{f4096:lem:shift}
For every $N\ge1$, the following identity holds in $\mathbb Q[X]$:
\begin{equation}\label{f4096:eq:shift}
 \Phi_N(X+2)+\Phi_N(X)=
 \frac{2(X+1)(X+2N-1)^3}
      {64^{N-1}((2N-1)!)^3}
 \prod_{j=0}^{N-2}((2j+1)^2-X^2)^3.
\end{equation}
\end{lemma}
\begin{proof}
For each integer $k\ge0$, set in $\mathbb Q(X)$
\[
 R_k(X)=\frac{1024k^3(2k+1)^3(X+1)}{(2k-X-1)^3}.
\]
The two term ratios are
\[
 \frac{V_{k+1}(X)}{V_k(X)}
 =\frac{((2k+1)^2-X^2)^3}
        {64(2k+2)^3(2k+3)^3},\qquad
 \frac{V_k(X+2)}{V_k(X)}
 =-\frac{(2k+X+1)^3}{(2k-X-1)^3}.
\]
The second ratio follows from the two telescoping products
\[
 \prod_{j<k}\frac{2j-1-X}{2j+1-X}
      =\frac{-1-X}{2k-1-X},\qquad
 \prod_{j<k}\frac{2j+3+X}{2j+1+X}
      =\frac{2k+1+X}{1+X};
\]
their product is $-(2k+X+1)/(2k-X-1)$, and one then cubes.
For $k=0$ these are identities of rational functions with both empty
products equal to one.
Direct expansion gives the following identity in $\mathbb Z[k,X]$,
which can be specialized at every integer $k\ge0$:
\begin{align*}
 &(2k-X-1)^3P_k(X)-(2k+X+1)^3P_k(X+2)\\
 &\quad=2(X+1)(2k+X+1)^3(2k-X-1)^3
          -1024k^3(2k+1)^3(X+1).
\end{align*}
Consequently
\[
 V_{k+1}(X)R_{k+1}(X)-V_k(X)R_k(X)
   =V_k(X)P_k(X)+V_k(X+2)P_k(X+2).
\]
Define $G_0(X)=0$ and $G_k(X)=V_k(X)R_k(X)$ for $k\ge1$.
Canceling the last cubic factor gives the polynomial expression
\[
 G_k(X)=2(X+1)(X+2k-1)^3V_{k-1}(X)\qquad(k\ge1).
\]
Thus the telescoping equality is an identity in $\mathbb Q[X]$,
including every apparent pole of its intermediate ratios.
Summing over $0\le k<N$ leaves $G_N-G_0$.
The displayed formula for $G_N$ is the right side of
\eqref{f4096:eq:shift}, since the denominator of $V_{N-1}$ is
$64^{N-1}((2N-1)!)^3$.  This proves the identity at all $X$.
\end{proof}

\begin{lemma}[Exact three jets at odd nodes]\label{f4096:lem:jets}
If $0\le m<N$ and $q=2m+1$, then
\begin{equation}\label{f4096:eq:jets}
 \Phi_N(q)=0,\qquad
 \Phi_N'(q)=-8(-1)^m,\qquad
 \Phi_N''(q)=0.
\end{equation}
The values at negative odd nodes follow from the evenness of $\Phi_N$.
\end{lemma}
\begin{proof}
Every summand with $k\ge1$ is divisible by $(1-X^2)^3$.
The term with $k=0$ is $X^4-6X^2+5$, whose value, first derivative, and
second derivative at $X=1$ are respectively $0,-8,0$.
For $0\le m\le N-2$, the right side of \eqref{f4096:eq:shift} is divisible by
$(X-(2m+1))^3$.  Evaluation of that identity and its first two derivatives
at $X=2m+1$ changes each of the three jets by a sign when the node is
increased by $2$.  This proves \eqref{f4096:eq:jets} by induction.
\end{proof}

\subsection{Integer coefficients and complete third-layer integrality}

Let $p$ be an odd prime and $n\ge1$.  Introduce
\begin{align}
 \mathcal D_{p,n}(X)&=\Phi_{pn}(X)-\chi_p p\Phi_n(X/p),\\
 L_{p,n}&=64^{pn-1}((2pn-1)!)^3,\\
 A_{p,n}(X)&=L_{p,n}\mathcal D_{p,n}(X),\label{f4096:eq:A}\\
 J_{p,n}(X)&=\prod_{j=0}^{n-1}
                    (X^2-p^2(2j+1)^2)^3.\label{f4096:eq:J}
\end{align}

\begin{lemma}\label{f4096:lem:integer}
One has $A_{p,n}\in\mathbb Z[X]$ and $J_{p,n}\mid A_{p,n}$ in $\mathbb Z[X]$.
\end{lemma}
\begin{proof}
The first term $L_{p,n}\Phi_{pn}$ plainly has integer coefficients.
Consider the $k$th summand of $pL_{p,n}\Phi_n(X/p)$, where $0\le k<n$.
Before substituting $X/p$, its numerator has integer coefficients and
degree at most $6k+4$.  A coefficient of degree $d$ after substitution has
the integer factors $64^{pn-1-k}$ and
$((2pn-1)!/(2k+1)!)^3$, together with $p^{1-d}$.
All possible nonintegral denominators are therefore powers of $p$.
The exact factorial identity
\begin{equation}\label{f4096:eq:vp-factorial}
 v_p((2pn-1)!)=2n-1+v_p((2n-1)!)
\end{equation}
follows by separating the multiples of $p$.  Thus the $p$-valuation of
this coefficient's scalar factor is at least
\begin{align*}
 1-d+3v_p\left(\frac{(2pn-1)!}{(2k+1)!}\right)
 &=1-d+3(2n-1)
      +3v_p\left(\frac{(2n-1)!}{(2k+1)!}\right)\\
 &\ge6n-2-d\ge0.
\end{align*}
This proves $A_{p,n}\in\mathbb Z[X]$.

For $q=2j+1$, $0\le j<n$, the node $pq$ equals $2m+1$ with
$m=pj+(p-1)/2<pn$, and $(-1)^m=\chi_p(-1)^j$.
Lemma~\ref{f4096:lem:jets} therefore gives
\[
 \mathcal D_{p,n}(pq)=\mathcal D_{p,n}'(pq)
   =\mathcal D_{p,n}''(pq)=0.
\]
Indeed the first-derivative factor from $\chi_p p\Phi_n(X/p)$ is
$\chi_p$, and both second derivatives are zero.
Evenness gives the same triple zeros at $-pq$.
The $2n$ roots $\pm p(2j+1)$ are distinct in characteristic zero.
Apply the common monic-node lemma, Lemma~\ref{lem:monic-nodes},
over $\mathbb Z$, with multiplicity three at each root.  Its hypotheses
are satisfied by the integrality just proved and the three exact
vanishing derivatives; it gives
\begin{equation}\label{f4096:eq:Q}
 Q_{p,n}(X):=A_{p,n}(X)/J_{p,n}(X)\in\mathbb Z[X].
\end{equation}
\end{proof}

\begin{theorem}[An exact integral quotient]\label{f4096:thm:integrality}
For every odd prime $p$ and every $n\ge1$, define the $p$-adic unit integer
\[
 U_{p,n}=\frac{(2pn-1)!}{p^{2n-1}(2n-1)!}
        =\prod_{\substack{1\le a\le2pn-1\\p\nmid a}}a.
\]
Then
\begin{equation}\label{f4096:eq:unit-normalization}
 w_{p,n}=(-1)^n64^{-(p-1)n}U_{p,n}^{-3}Q_{p,n}(0).
\end{equation}
In particular $w_{p,n}\in\mathbb Z_p$ without any restrictions on $n$ or $C_n$.
Equivalently, for $r=1+v_p(n)+v_p(C_n)$,
\[
 v_p(T_{pn}-\chi_p pT_n)\ge3r.
\]
\end{theorem}
\begin{proof}
Put $O_n=\prod_{j=0}^{n-1}(2j+1)$.  Equations
\eqref{f4096:eq:A}--\eqref{f4096:eq:Q}, evaluated at zero, give
\[
 T_{pn}-\chi_p pT_n
  =\frac{(-1)^n p^{6n}O_n^6}{64^{pn-1}((2pn-1)!)^3}
       Q_{p,n}(0).
\]
Use $C_n=2^n O_n/n!$ in \eqref{f4096:eq:w}, and
$O_n n!/n=2^{1-n}(2n-1)!$, to obtain
\eqref{f4096:eq:unit-normalization}.  All its factors other than $Q_{p,n}(0)$
are $p$-adic units.  This proves the assertion.  The same calculation
expressed as a valuation is
\[
 6n+6v_p(O_n)-3v_p((2pn-1)!)
   =3+3v_p(n)+3v_p(C_n)=3r.
\]
\end{proof}

\subsection{A finite-field inverse for the Euler residue}
\label{f4096:sec:euler-shift}

Let $p>3$ be prime, $n\ge1$, and $N=pn$.  Write
\[
 L_N=64^{N-1}((2N-1)!)^3,\qquad \mathcal A_N(X)=L_N\Phi_N(X)\in\mathbb Z[X].
\]
Multiplying the proved identity of Lemma~\ref{f4096:lem:shift} by $L_N$ gives
\begin{equation}\label{f4096:eq:euler-input-shift}
 \mathcal A_N(X+2)+\mathcal A_N(X)=
 2(X+1)(X+2N-1)^3
 \prod_{j=0}^{N-2}((2j+1)^2-X^2)^3.
\end{equation}
\begin{theorem}[Coefficient evaluation]\label{f4096:thm:euler-coefficient}
For every prime $p>3$ and every $n\ge1$,
\begin{equation}\label{f4096:eq:euler-coefficient}
 [X^{6n}]\mathcal A_{pn}(X)\equiv(-1)^{n+1}E_{p-3}\pmod p.
\end{equation}
\end{theorem}
In particular, this evaluates the normalized root quotient without using a
one-block supercongruence or an infinite hypergeometric summation.

\begin{proof}
\medskip
\noindent\textit{Reduction of the shift.} 
All equations in this paragraph are in $\mathbb F_p[X]$.  Because $2$ is
invertible, every successive group of $p$ odd integers gives all residues.
Thus
\[
 \prod_{j=0}^{pn-1}((2j+1)^2-X^2)
 =\left(\prod_{a\in\mathbb F_p}(a-X)(a+X)\right)^n
 =(-1)^n(X^p-X)^{2n}.
\]
Deleting the last factor, whose reduction is $1-X^2$, and cubing gives
\[
 \prod_{j=0}^{pn-2}((2j+1)^2-X^2)^3
 =\frac{(-1)^n(X^p-X)^{6n}}{(1-X^2)^3}.
\]
These quotients are polynomial quotients; the displayed denominators divide
 their numerators.  Consequently \eqref{f4096:eq:euler-input-shift} becomes
\begin{equation}\label{f4096:eq:euler-shift-modp}
 \mathcal A_N(X+2)+\mathcal A_N(X)
 =2(-1)^{n+1}\frac{(X^p-X)^{6n}}{(X+1)^2}.
\end{equation}

\medskip
\noindent\textit{Exact inverse of translation plus identity.} 
Let $\tau f(X)=f(X+2)$ on $\mathbb F_p[X]$.
Lemma~\ref{lem:shift-inverse} applies with step $2$ because $p$ is odd;
it gives $(I+\tau)^{-1}=\tfrac12\sum_{j=0}^{p-1}(-1)^j\tau^j$
on the entire polynomial ring, with no degree restriction.
Since $(X+2j)^p-(X+2j)=X^p-X$, applying this inverse to
\eqref{f4096:eq:euler-shift-modp} gives the exact polynomial identity
\begin{equation}\label{f4096:eq:euler-resolvent}
 \mathcal A_{pn}(X)=(-1)^{n+1}(X^p-X)^{6n}
 \sum_{j=0}^{p-1}\frac{(-1)^j}{(X+2j+1)^2}
 \quad\text{in }\mathbb F_p[X].
\end{equation}
Each summand on the right is itself a polynomial after multiplication by
$(X^p-X)^{6n}$; this is not an identity obtained by testing the $p$ field
points.

\medskip
\noindent\textit{The required coefficient.} 
Put $h=(p-1)/2$.  For $j\ne h$, the denominator in
\eqref{f4096:eq:euler-resolvent} is a unit in $\mathbb F_p[[X]]$ and
\[
 [X^{6n}]\frac{(X^p-X)^{6n}}{(X+2j+1)^2}
 =\frac1{(2j+1)^2}.
\]
For $j=h$, the denominator reduces to $X^2$.  Its quotient is
\[
 X^{6n-2}(X^{p-1}-1)^{6n},
\]
whose monomials have degrees $6n-2+r(p-1)$.  Since $p-1\ge4$, none has
degree $6n$.  Therefore
\begin{equation}\label{f4096:eq:euler-odd-sum}
 [X^{6n}]\mathcal A_{pn}(X)
 =(-1)^{n+1}\sum_{\substack{0\le j<p\\j\ne h}}
 \frac{(-1)^j}{(2j+1)^2}\quad\text{in }\mathbb F_p.
\end{equation}

\medskip
\noindent\textit{Euler convention and a finite generating-function proof.} 
Use the Euler-number convention of Lemma~\ref{lem:euler-basic}.
The finite geometric identity, first written in $\mathbb Q[[t]]$, is
\[
 (1+e^{2t})\sum_{j=0}^{p-1}(-1)^j e^{(2j+1)t}
       =e^t(1+e^{2pt}).
\]
All coefficients of both sides through degree $p-3$ lie in
$\mathbb Z_{(p)}$, because the needed factorials are prime to $p$.
We may therefore truncate into
$\mathbb Z_{(p)}[t]/(t^{p-2})$ and reduce modulo $p$.
In this ring
$e^{2pt}\equiv1\pmod p$.  The denominator $1+e^{2t}$ has constant term $2$
and is invertible.  Hence, coefficientwise through degree $p-3$,
\[
 \sum_{j=0}^{p-1}(-1)^j e^{(2j+1)t}
 \equiv\frac{2e^t}{1+e^{2t}}
 =\frac{2}{e^t+e^{-t}}\pmod p.
\]
Taking degree $p-3$ and multiplying by the unit $(p-3)!$ proves
\[
 E_{p-3}\equiv\sum_{j=0}^{p-1}(-1)^j(2j+1)^{p-3}
 =\sum_{\substack{0\le j<p\\j\ne h}}
   \frac{(-1)^j}{(2j+1)^2}\pmod p,
\]
where the last equality is Fermat's theorem, and the omitted term is zero
because $p-3>0$.  Substitution in \eqref{f4096:eq:euler-odd-sum} proves
\eqref{f4096:eq:euler-coefficient}.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{f4096:thm:target}]
Use the fixed character $\chi_p=(-1)^{(p-1)/2}$ and
\[
 A(X)=L_{pn}\bigl(\Phi_{pn}(X)-\chi_p p\Phi_n(X/p)\bigr),\qquad
 J_{p,n}(X)=\prod_{j=0}^{n-1}(X^2-p^2(2j+1)^2)^3.
\]
Lemma~\ref{f4096:lem:integer} gives $A=J_{p,n}Q$ with
$Q\in\mathbb Z[X]$.  Since $J_{p,n}\equiv X^{6n}\pmod p$ and
$\deg\Phi_n\le6n-2$, we get
\[
 Q(0)\equiv[X^{6n}]A(X)=[X^{6n}]\mathcal A_{pn}(X)
 \equiv(-1)^{n+1}E_{p-3}\pmod p.
\]
For completeness, the exact normalization of the desired quotient is
\[
 w_{p,n}=(-1)^n Q(0)\,64^{-(p-1)n}
 \left(\frac{p^{2n-1}(2n-1)!}{(2pn-1)!}\right)^3.
\]
The ratio in parentheses is the reciprocal of
$\prod_{1\le j\le2pn-1,\ p\nmid j}j$.  There are $2n$ complete blocks of
nonzero residues, so Wilson's theorem gives this ratio $\equiv1\pmod p$;
also $64^{(p-1)n}\equiv1\pmod p$.  Thus $w_{p,n}\equiv(-1)^nQ(0)$, and
\[
 \boxed{\displaystyle
 w_{p,n}\equiv-E_{p-3}\pmod p\qquad(p>3,\ n\ge1).}
\]
Every step applies when $p\mid n$ and when $p\mid\binom{2n}{n}$: the exact
normalization isolates all their valuations before reduction modulo $p$.
The valuation lower bound follows from Theorem~\ref{f4096:thm:integrality}.
At $p=7$, $-E_4=-5\equiv2\pmod7$ is a unit, so the normalized
quotient has valuation zero; the numerator consequently has valuation
exactly $3r_7(n)$.

\end{proof}

\section{The harmonic-number congruence with weight \texorpdfstring{$21k+8$}{21k+8}}\label{sec:sun21}
In this section put
\[
 T_N=T_N^{(1)}=\mathcal T_N=\sum_{k=0}^{N-1}(21k+8)C_k^3,
 \qquad
 w_{p,n}=\frac{T_{pn}-pT_n}{(pn)^4C_n^3}\quad(n\ge1).
\]
This is Sun's Conjecture~21(i) \cite[p.~17]{Sun2019}.

\begin{theorem}[All lengths]\label{a10:thm:full}
For every prime $p\ne2,5$ and every positive integer $n$,
\[
 w_{p,n}\in\mathbb Z_p,\qquad
 w_{p,n}\equiv-\frac{6H_{p-1}}{p^2}\pmod{p^2}.
\]
There is no restriction on $v_p(n)$ or $v_p(C_n)$.
The branches $p=3,7$ are proved here without an external congruence.
For $p\ge11$, the only external input is Zhang--Zhang--Wu
\cite[Theorem~1]{ZZW}, used at $n=1,2$; its precise statement and
domain are given in Section~\ref{sec:external-inputs}.
\end{theorem}

For $p\ge5$, one has $H_{p-1}\in p^2\mathbb Z_p$.
Indeed, pairing $j$ and $p-j$ gives
$2H_{p-1}\equiv-p\sum_{j=1}^{p-1}j^{-2}\pmod{p^2}$.
Multiplication by a nonzero residue whose square is not one
permutes $\mathbb F_p^\times$ and proves that the latter sum is
zero modulo $p$. At $p=3$ the right side of the theorem is
exactly $-1$.

\begin{theorem}[The analytic quotient]\label{a10:thm:analytic}
For every prime $p\ge11$ there is a unique analytic series
$g_p(X)=\sum_{m\ge0}g_{p,m}X^m$ on
$|X|_p<p^{-1/(p-1)}$ such that
\begin{equation}\label{a10:eq:g-bound}
 w_{p,n}=g_p(pn),\qquad
 v_p(g_{p,m})\ge-\left\lfloor\frac{m+4}{p-1}\right\rfloor.
\end{equation}
Its values at every positive length are integral, and modulo
$p^2$ they are affine in $n$.
\end{theorem}

\begin{corollary}[The nonresonant residue]
\label{a10:cor:nonresonant}
For $p\ge11$ the residue is the constant
$-6H_{p-1}/p^2$ modulo $p^2$ at every positive length.
More precisely $g_{p,1}\in p\mathbb Z_p$ and
$g_{p,0}\equiv-6H_{p-1}/p^2\pmod{p^2}$.
\end{corollary}

The proof first combines the elementary scaling lemma with moment
inversion to obtain an exact analytic quotient with three endpoint
factors. The next proposition supplies the fourth factor by exact
vanishing at zero. The two resonant primes then require a different
polynomial division and finite-dimensional moment matrices, all
computed below. The calculations in their small rational tables are
explicit finite certificates inside the argument; broad scans are
reported separately in Section~\ref{sec:numerics}.

\subsection{A self-contained vanishing limit on one prime-power ray}
\label{a10:sec:origin-vanishing}

\begin{lemma}[Unit harmonic sums at every odd prime]
\label{a10:lem:unit-harmonic-bound}
Let $p$ be odd, let $M\geq1$ be divisible by $p$, and put
$t=v_p(M)\geq1$.  For $j=1,2$ set
\[
 H_j^*(M)=\sum_{\substack{1\leq u<M\\p\nmid u}}u^{-j}.
\]
Then
\begin{equation}\label{a10:eq:unit-harmonic-bound}
 v_p(H_2^*(M))\geq t-1,\qquad
 v_p(H_1^*(M))\geq2t-1.
\end{equation}
The second elementary symmetric function of the unit reciprocals
$u^{-1}$, $1\leq u<M$, has valuation at least $t-1$.
\end{lemma}

\begin{proof}
Write $S_t=H_2^*(p^t)$.  For $t\geq2$, group each unit modulo
$p^{t-1}$ with its $p$ lifts.  The expansion
\[
 (a+jp^{t-1})^{-2}
 \equiv a^{-2}-2jp^{t-1}a^{-3}\pmod{p^t}
\]
is valid because its omitted terms have valuation at least
$2t-2\geq t$.  Summing $j=0,\ldots,p-1$, the linear term vanishes
modulo $p^t$, since $\sum_jj=p(p-1)/2$ is divisible by $p$.
Thus $S_t\equiv pS_{t-1}\pmod{p^t}$.
The base case $S_1\in\mathbb Z_p$ yields
$S_t\in p^{t-1}\mathbb Z_p$.  For general $M$ of valuation $t$,
each unit class modulo $p^t$ occurs exactly $M/p^t$ times, so
$H_2^*(M)\equiv(M/p^t)S_t\pmod{p^t}$ and the first bound follows.

Pairing $u$ with $M-u$ gives
\[
 2H_1^*(M)=\sum_{\substack{1\leq u<M\\p\nmid u}}
          \frac{M}{u(M-u)}
 \equiv-MH_2^*(M)\pmod{p^{2t}}.
\]
This proves the second bound because $2$ is a unit.  Finally the
second elementary symmetric function is
$((H_1^*(M))^2-H_2^*(M))/2$, which has the asserted valuation.
\end{proof}

\begin{proposition}[Quantitative origin vanishing]
\label{a10:prop:origin-vanishing}
For every odd prime $p$ and every integer $r\geq0$, put
$n=p^r$, $L=p^{r+1}$.  Then
\begin{equation}\label{a10:eq:origin-quantitative}
 v_p\left(\frac{T_L-pT_n}{L^3C_n^3}\right)
 \geq\left\lfloor\frac{r+1}{2}\right\rfloor.
\end{equation}
In particular,
\begin{equation}\label{a10:eq:origin-limit}
 \frac{T_{p^{r+1}}-pT_{p^r}}
 {p^{3r+3}\binom{2p^r}{p^r}^{3}}\longrightarrow0
 \qquad\text{in }\mathbb Q_p.
\end{equation}
Consequently, any analytic identity
$T_{pn}-pT_n=(pn)^3C_n^3h(pn)$ valid for all positive integer $n$
forces $h(0)=0$.
\end{proposition}

\begin{proof}
The case $r=0$ of the inequality follows from
Lemma~\ref{a10:lem:weak-scaling}, so suppose $r\geq1$.
The ratio $C_{pn}/C_n$ is always a $p$-adic unit by its exact unit
product in that lemma.  Thus $C_n$ is a unit for $n=p^r$, starting
with $C_1=2$.

We first strengthen the estimates for indices divisible by $p$ in
$B_L-B_n$.  In the notation of \eqref{a10:eq:binomial-ratio}, let
$1\leq j<n$ and $s=v_p(j)\leq r-1$.  Apply
Lemma~\ref{a10:lem:unit-harmonic-bound} to $M=pj$, of valuation $s+1$.
The linear and quadratic terms in the product $R_j$ have valuations
at least $r+2s+2$ and $2r+s+2$, respectively, and every higher term
has valuation at least $3r+3$.  Therefore
\[
 v_p(R_j-1)\geq\min(r+2s+2,\,2r+s+2,\,3r+3).
\]
Multiplication by $\binom{-n}{j}^{2}$ gains at least $2r-2s$,
so every difference
$\binom{-L}{pj}^{2}-\binom{-n}{j}^{2}$ lies in
$p^{3r+2}\mathbb Z_p$.  This follows term by term from
$3r+2$, $4r-s+2\geq3r+2$, and $5r-2s+3\geq3r+2$.
The $j=0$ terms cancel exactly.

The same product estimate at $M=L$, now of valuation $r+1$, gives
\begin{equation}\label{a10:eq:origin-macro}
 C_L/C_n-1\in p^{3r+2}\mathbb Z_p.
\end{equation}

It remains to sum the indices $p\nmid k$ in $B_L$.  Write
\[
 P_k=\prod_{u=1}^{k-1}\left(1+\frac Lu\right),
 \qquad \binom{-L}{k}^{2}=\frac{L^2}{k^2}P_k^2.
\]
Because $L$ is a power of $p$ and $u<L$, every $L/u$ is
$p$-integral; hence every $P_k$ is $p$-integral.
Let $K=\lfloor(r+1)/2\rfloor\geq1$ and $Q=p^{K+1}$.
Then $Q\mid L$ and $r+1-K\geq K$.
Split the unit indices into blocks $aQ<k<(a+1)Q$.
Inside a block, every integer $u$ with $aQ<u<(a+1)Q$ has
$v_p(u)\leq K$.  Therefore $L/u\in p^K\mathbb Z_p$ and
\[
 P_k^2\equiv P_{aQ+1}^2\pmod{p^K}
 \quad\text{for each unit }k\text{ in that block}.
\]
The reciprocal-square sum over the unit indices in the block is
congruent modulo $Q$ to $H_2^*(Q)$, which belongs to
$p^K\mathbb Z_p$ by Lemma~\ref{a10:lem:unit-harmonic-bound}.
The preceding constant-weight congruence therefore shows
\[
 \sum_{\substack{aQ<k<(a+1)Q\\p\nmid k}}k^{-2}P_k^2
 \in p^K\mathbb Z_p.
\]
Summing the finitely many blocks proves that the nonmultiple part
of $B_L$ lies in $L^2p^K\mathbb Z_p$.

Together with the divisible-index estimate, this gives
\[
 \frac{B_L-B_n}{L^2}\in p^{\min(r,K)}\mathbb Z_p
 =p^K\mathbb Z_p.
\]
The same conclusion for $(C_L/C_n-1)B_L/L^2$ follows from
\eqref{a10:eq:origin-macro}, since $B_L\in\mathbb Z$ and $r\geq K$.
Finally the exact Andersen identity gives
\[
 \frac{T_L-pT_n}{L^3C_n^3}
 =\frac4{C_n^2}\left(
    \frac{B_L-B_n}{L^2}
   +\frac{(C_L/C_n-1)B_L}{L^2}\right).
\]
Both $4$ and $C_n$ are units.  This proves
\eqref{a10:eq:origin-quantitative}, and then \eqref{a10:eq:origin-limit}.
The final assertion follows from continuity at zero.
\end{proof}

\subsection{The nonresonant primes \texorpdfstring{$p\ge11$}{p >= 11}}\label{a10:sec:nonresonant}
Set $z=64$ and $b_n=z^nc_n^3=C_n^3$. The common block construction
\eqref{eq:common-block}, the weighted spaces, and
Lemma~\ref{lemma:canonical-cubic} apply: $p\ge11$, $z$ and
$z-1=63$ are units, and the special coefficient condition at $p=5$
is irrelevant. In the notation of the common construction put
$M=M_{64}$, $R_s=K_s$, and use the operator $\mathcal L_{64}$.
The complete-block identity reads
\[
 M(pn)R_s(pn)=\frac{C_{pn+s}^3}{64^s C_n^3}.
\]
In particular $M(pn)=(C_{pn}/C_n)^3$: its exponential factor
is exactly $64^{(p-1)n}$, canceling the powers of $4$ in $J(pn)^3$.
The common local determinant is $(1-64)^{3(p-1)/2}\ne0$ modulo $p$.
The initial three-ray determinant is
$27\cdot64^3/2048=3456$, a unit for every $p\ge11$.
Thus the common inverse bound and Corollary~\ref{cor:s3-no-remainder}
hold for this kernel, including every length with $p\mid C_n$.
\subsubsection{Eliminating the obstructions and gaining one endpoint factor}

Set $E_n=T_{pn}-pT_n$.  Its exact complete-block residual is
\begin{equation}\label{a10:eq:residual}
 r(X)=M(X)\sum_{s=0}^{p-1}z^s\bigl(21(X+s)+8\bigr)R_s(X)
            -21X-8p.
\end{equation}
It belongs to the unit ball of $\calH_0$.  Write
$r=\mathcal L_{64}h+B$ by Lemma~\ref{lemma:canonical-cubic}.  Exact telescoping
as above gives, for every positive integer $n$,
\begin{equation}\label{a10:eq:E-with-remainder}
 E_n=(pn)^3b_nh(pn)+\sum_{k=0}^{n-1}b_kB(pk).
\end{equation}
For $n=ap^r$, $a=1,2,3$, Lemma~\ref{a10:lem:weak-scaling} gives
$E_n\in p^{3r+3}\Zp$.  The analytic boundary term in
\eqref{a10:eq:E-with-remainder} lies in $p^{3r+3}\Zp$.
The remainder consequently satisfies Corollary~\ref{cor:s3-no-remainder}
with $c_0=3$, which forces $B=0$ exactly.
Thus, without any remaining condition on $n$,
\begin{equation}\label{a10:eq:E-exact}
 E_n=(pn)^3C_n^3h(pn).
\end{equation}

This supplies three endpoint factors.  The fourth is an exact analytic
vanishing.  At $n=p^r$, Proposition~\ref{a10:prop:origin-vanishing} and
\eqref{a10:eq:E-exact} give
\[
 h(p^{r+1})=
 \frac{T_{p^{r+1}}-pT_{p^r}}{p^{3r+3}C_{p^r}^3}\longrightarrow0.
\]
Continuity at zero therefore gives $h(0)=0$.  Define
$g_p(X)=h(X)/X$ by its removable value at zero.  It is analytic on
the same disc, and its coefficients satisfy
\[
 v_p([X^m]g_p)=v_p(h_{m+1})
 \geq-\left\lfloor\frac{m+4}{p-1}\right\rfloor.
\]
Dividing the exact equality \eqref{a10:eq:E-exact} in $\Qp$ proves
$w_{p,n}=g_p(pn)$ for every $n\geq1$.  This division does not lose
any asserted finite modulus, even when $p\mid C_n$, because the
identity being divided is exact.  Uniqueness of $g_p$ again follows
from its values at $p^{r+1}\longrightarrow0$.

\subsubsection{The two-digit residue}

For $p\geq11$ and every $m\geq2$,
\[
 m-\left\lfloor\frac{m+4}{p-1}\right\rfloor\geq2.
\]
Also $g_{p,0},g_{p,1}\in\Zp$.  The convergent series therefore gives,
for all $n\in\Zp$,
\begin{equation}\label{a10:eq:affine}
g_p(pn)\equiv g_{p,0}+pn g_{p,1}\pmod{p^2}.
\end{equation}
This completes the self-contained proof of Theorem~\ref{a10:thm:analytic}.
Apply the external input at $n=1$ and $n=2$.  Their residues are
equal, so subtraction in \eqref{a10:eq:affine} gives
$pg_{p,1}\in p^2\Zp$, that is, $g_{p,1}\in p\Zp$.
The case $n=1$ now identifies
$g_{p,0}\equiv-6H_{p-1}/p^2\pmod{p^2}$.
Equations \eqref{a10:eq:g-bound} and \eqref{a10:eq:affine} prove
Corollary~\ref{a10:cor:nonresonant}.

\paragraph{Boundary of this branch.}
The preceding construction uses $63\in\mathbb Z_p^\times$.
It establishes an exact quotient before division, and does not infer
the carry cases by a density assertion for carry-free integers.
Its coefficient bound permits negative valuations in high degrees;
no integral-coefficient series in $X$ is asserted.
The primes $3,7$ require the separate constructions that follow.

\subsection{The resonant prime seven}

Put
\[
 c_n=\frac{(1/2)_n}{n!}=4^{-n}\binom{2n}{n},\qquad
 b_n=64^nc_n^3=\binom{2n}{n}^{\!3},\qquad
 T_N=\sum_{k=0}^{N-1}(21k+8)b_k.
\]
An empty sum is zero.  Throughout this prime-seven branch $p=7$ and
$ v_7 (7)=1$.  Write $\Delta_n=T_{7n}-7T_n$ and
\[
 w_n=\frac{\Delta_n}{(7n)^4b_n},\qquad
 \rho_7=-6\frac{H_6}{7^2}=-\frac3{10}.
\]
In particular $\rho_7\equiv34\pmod {49}$.

\begin{theorem}\label{a10:p7:thm:7}
For every positive integer $n$, including those for which
$7\mid\binom{2n}{n}$,
\[
 \frac{T_{7n}-7T_n}{(7n)^4\binom{2n}{n}^{\!3}}
 \equiv -6\frac{H_6}{7^2}\pmod {49}.
\]
\end{theorem}

The unit-denominator subdomain at $p=7$ is included in
Zhang--Zhang--Wu \cite[Theorem 1]{ZZW}, but that published result is
not a premise of this branch.  We use the elementary common lemmas
already proved in Sections~\ref{a10:sec:weak-scaling} and
\ref{a10:sec:origin-vanishing}.

\subsubsection{The common macro function at seven}
By Lemma~\ref{lem:macro-J}, the same integral series $J=J_7$
satisfies
\begin{equation}\label{a10:p7:eq:J}
 J(7n)=c_{7n}/c_n,\qquad J(0)=1.
\end{equation}
In particular $J(7n)\in1+7\mathbb Z_7$; no terminal-binomial
unit hypothesis is required.

Put $\kappa=\log(64)/7\in\mathbb Z_7$.  The logarithm has its usual
power-series meaning on $1+7\mathbb Z_7$, and
$\exp(7\kappa)=64$.  Define
\[
 R_s(X)=\left(\frac{(X+1/2)_s}{(X+1)_s}\right)^3
 \quad(0\leq s<7),\qquad
 M(X)=J(X)^3\exp(6\kappa X).
\]
Every $R_s$ belongs to $\mathbb Z_7[[X]]$.  Cancellation of the factorial
quotients gives the exact block identities
\begin{equation}\label{a10:p7:eq:blocks}
 \frac{c_{7n+s}^3}{c_n^3}=J(7n)^3R_s(7n),\qquad
 \frac{b_{7n+s}}{b_n}=64^sM(7n)R_s(7n).
\end{equation}

Let $\Hh_0$ consist, in the prime-seven branch, of series $f=\sum_{j\geq0}f_jX^j$
satisfying
\begin{equation}\label{a10:p7:eq:H0}
  v_7 (f_j)\geq-\lfloor j/6\rfloor.
\end{equation}
Multiplication by an integral series and by $\exp(cX)$ for
$c\in\mathbb Z_7$ preserves this coefficient bound: use
$ v_7 (j!)\leq\lfloor j/6\rfloor$ and
$\lfloor i/6\rfloor+\lfloor j/6\rfloor\leq\lfloor(i+j)/6\rfloor$.
All such series converge for $|X|_7<7^{-1/6}$.

\subsubsection{A convergent polynomial division at resonance}
Define
\begin{equation}\label{a10:p7:eq:A}
 (\mathcal Au)(X)=(X+7/2)^3u(X+7)-X^3u(X).
\end{equation}
The ordinary degree-$j+3$ term cancels on a monomial $X^j$;
the coefficient of $X^{j+2}$ is $7(j+3/2)$.
All lower coefficients have the form
\[
 7^{j+3-\ell}\gamma_{j,\ell},\qquad
 \gamma_{j,\ell}=
 \sum_{t=0}^3\binom3t2^{t-3}\binom j{\ell-t}\in\mathbb Z_7
 \quad(0\leq\ell\leq j+2).
\]
Binomial coefficients outside their natural range are zero.

\begin{lemma}[Canonical remainder]\label{a10:p7:lem:inverse}
For every $f\in\Hh_0$, there is an analytic series $u$ on
$|X|_7<7^{-1/2}$ and constants $\beta_0,\beta_1\in\mathbb Q_7$ such that
\[
 f=\mathcal Au+\beta_0+\beta_1X.
\]
These quantities are defined as limits of ordinary descending
polynomial elimination of the Taylor truncations of $f$.
They satisfy $u(7n)\in7^{-1}\mathbb Z_7$ for $n\in\mathbb Z_7$.
If $f\in\mathbb Z_7[[X]]$ and $f_2\in7\mathbb Z_7$, then
\begin{equation}\label{a10:p7:eq:integral-boundary}
 u(7n)\in\mathbb Z_7 \quad(n\in\mathbb Z_7),\qquad u'(7)\in7^{-1}\mathbb Z_7.
\end{equation}
\end{lemma}

\begin{proof}
Set
\[
 \nu(N)=\sum_{k=0}^N v_7 (2k+3),\qquad \nu(-1)=0.
\]
Inverting the diagonal coefficient $7(m+3/2)$ costs
$1+ v_7 (2m+3)$ powers of $7$.  A descent from degree $j$ to
$m<j$ supplies $7^{j-m}$ after these diagonal factors have been
removed.  Therefore, in the polynomial inverse, the coefficient
mapping $f_{N+2}$ to $u_m$ has valuation at least
\begin{equation}\label{a10:p7:eq:path}
 N-m-1-\sum_{k=m}^N v_7 (2k+3)
 =N-m-1-\nu(N)+\nu(m-1),\qquad N\geq m.
\end{equation}
For completeness this follows by expanding the finite triangular
inverse as a sum over strictly descending paths
$N=i_0>i_1>\cdots>i_t=m$.  The powers of $7$ along a path
sum to $N-m-1$; its denominator valuations are
$\sum_{q=0}^t v_7 (2i_q+3)$, at most the full interval sum in
\eqref{a10:p7:eq:path}.  All remaining coefficients are $7$-integral.

Since the odd product defining $\nu(N)$ divides $(2N+3)!$,
Legendre's formula gives
\begin{equation}\label{a10:p7:eq:factorial-bound}
 \nu(N)\leq v_7 ((2N+3)!)\leq
 \left\lfloor\frac{2N+2}{6}\right\rfloor
 =\left\lfloor\frac{N+1}{3}\right\rfloor.
\end{equation}
The contribution of $f_{N+2}$ in \eqref{a10:p7:eq:path} therefore tends
to zero as $N\to\infty$, even after the permitted loss
$\lfloor(N+2)/6\rfloor$ from \eqref{a10:p7:eq:H0}.
This proves coefficientwise convergence of the descending polynomial
inverses.  More quantitatively, put
\[
 S(N)=N-\left\lfloor\frac{N+1}{3}\right\rfloor
       -\left\lfloor\frac{N+2}{6}\right\rfloor.
\]
The two floor functions never jump at the same step, so $S$ is
nondecreasing.  Equations \eqref{a10:p7:eq:path}--\eqref{a10:p7:eq:factorial-bound}
show
\begin{equation}\label{a10:p7:eq:u-bound}
  v_7 (u_m)\geq
 -1-\left\lfloor\frac{m+1}{3}\right\rfloor
   -\left\lfloor\frac{m+2}{6}\right\rfloor+\nu(m-1).
\end{equation}
The same bound holds for every finite Taylor inverse, since the
path estimate is uniform in its truncation degree.  In particular
$u$ converges for $|X|_7<7^{-1/2}$.
Translations by $7$ and all coefficient sums in \eqref{a10:p7:eq:A}
converge on this disc.  To justify this passage explicitly, the term from $u_m$ in the
coefficient of $X^\ell$ in $\mathcal Au$ has valuation at least
$m/2+4/3-\ell$, uniformly for every Taylor truncation. It therefore
tends to infinity. Coefficientwise convergence commutes with
$\mathcal A$, and the two remaining coefficients converge as well.
Equivalently, the uniform bounds give convergence on every closed
disc of radius $\varrho$ with $7^{-1}\le\varrho<7^{-1/2}$;
translation by $7$ preserves such a disc. Passing to the limit in the
polynomial identities leaves a remainder of degree at most one.

After evaluating the contribution \eqref{a10:p7:eq:path} at $X=7n$,
its valuation is at least
\[
 N-1-\nu(N)-\lfloor(N+2)/6\rfloor\geq S(N)-1\geq-1.
\]
This proves the general value bound.  If all $f_j$ are integral,
then for $N\geq1$ the same argument gives
$N-1-\nu(N)\geq0$, by \eqref{a10:p7:eq:factorial-bound}.
Consequently every $7^mu_m$ for $m\geq1$ is integral, as is
the part of $u_0$ arising from $N\geq1$.
The remaining contribution to $u_0$ is $2f_2/21$, integral under
the additional hypothesis.  Finally
$u'(7)=\sum_{m\geq1}m(7^mu_m)/7$ has valuation at least $-1$.
\end{proof}

\subsubsection{A two-dimensional moment certificate}
Let
\[
 P_j(n)=\sum_{k=0}^{n-1}k^jc_k^3\quad(j=0,1),\qquad
 \mathbf P(n)=(P_0(n),P_1(n)),
\]
where $0^0=1$.  Put
\[
 F_j(X)=\sum_{s=0}^6(X+s)^jR_s(X),\qquad U_j(X)=J(X)^3F_j(X).
\]
These are integral series.  The following table records the first
three coefficients of the partial sums with $0\leq s\leq3$;
all entries follow by multiplying the displayed rational products
$R_s$:
\begin{equation}\label{a10:p7:eq:table}
\begin{array}{c|rrr}
 & [X^0]&[X^1]&[X^2]\\\hline
 \sum_{s=0}^3R_s
 &4949/4096&5509/8192&1071/8192\\
 \sum_{s=0}^3(X+s)R_s
 &1319/4096&18769/8192&4073/4096
\end{array}
\end{equation}
For $s=4,5,6$, the numerator contains $(X+7/2)^3$ and all
other factors have integral coefficients and unit denominators.
Its coefficients in degrees $0,1,2$ thus have valuations at least
$3,2,1$, respectively.  Multiplication by $X+s$ preserves these
lower bounds.  The omitted terms in \eqref{a10:p7:eq:table} are therefore
irrelevant to the reductions used below.

Each complete residue block in the product defining $J_t$ is
$1-X^6$ modulo $7$.  Hence
\[
 J(X)\equiv\prod_{s=1}^3(1+X/s)
 \equiv1+3X+X^2\pmod{(7,X^3)},
 \qquad J(X)^3\equiv1+2X+2X^2\pmod{(7,X^3)}.
\]
The table consequently gives
\begin{equation}\label{a10:p7:eq:U-jets}
 U_0(0)\in49\mathbb Z_7,\quad U'_0(0)/7\equiv5\pmod7,
 \quad U_1(0)\equiv3\pmod7,
 \quad [X^2]U_0,[X^2]U_1\in7\mathbb Z_7.
\end{equation}
For the assertion concerning $U'_0(0)$, the extra derivative of
$J^3$ multiplies $F_0(0)\in49\mathbb Z_7$, so disappears modulo $49$.

Apply Lemma~\ref{a10:p7:lem:inverse} to the two $U_j$ and write
\[
 U_j=\mathcal Au^{[j]}+\alpha_{0j}+\alpha_{1j}X.
\]
The boundary series $u^{[j]}$ satisfy
\eqref{a10:p7:eq:integral-boundary}.  Evaluating at zero and differentiating
once gives
\[
 \alpha_{0j}=U_j(0)-\frac{7^3}{8}u^{[j]}(7),
\]
\[
 \alpha_{1j}=U'_j(0)-\frac{3\cdot7^2}{4}u^{[j]}(7)
                        -\frac{7^3}{8}(u^{[j]})'(7).
\]
In particular all four $\alpha_{ij}$ are integral and
\[
 \alpha_{0j}\equiv U_j(0)\pmod {343},\qquad
 \alpha_{1j}\equiv U'_j(0)\pmod {49}.
\]
For the matrix $\mathsf A=(\alpha_{ij})_{0\leq i,j\leq1}$, these facts and
\eqref{a10:p7:eq:U-jets} imply
\begin{equation}\label{a10:p7:eq:det}
\begin{gathered}
 \alpha_{00}\in49\mathbb Z_7,\qquad
 \alpha_{10}/7\equiv5\pmod7,\qquad
 \alpha_{01}\equiv3\pmod7,\\
 \det\mathsf A/7\equiv-5\cdot3\equiv6\pmod7.
\end{gathered}
\end{equation}
Thus, with $\mathsf C=\operatorname{diag}(1,7)\mathsf A$,
\begin{equation}\label{a10:p7:eq:Cinv}
  v_7 (\det \mathsf C)=2,\qquad \mathsf C^{-1}\in7^{-2}M_2(\mathbb Z_7).
\end{equation}

Exact telescoping, using
$c_{k+1}^3/c_k^3=(k+1/2)^3/(k+1)^3$, gives
\begin{equation}\label{a10:p7:eq:moment-transfer}
 \mathbf P(7n)=\mathbf P(n)\mathsf C+(7n)^3c_n^3
       \bigl(u^{[0]}(7n),u^{[1]}(7n)\bigr).
\end{equation}
Let $\mathsf R_r$ be the two-by-two matrix with rows
$\mathbf P(7^r)$ and $\mathbf P(2\cdot7^r)$.  Its initial
matrix has determinant $1/8$, and
\[
 \mathsf R_{r+1}=\mathsf R_r\mathsf C+E_r,\qquad E_r\in7^{3r+3}M_2(\mathbb Z_7).
\]
Apply Lemma~\ref{lem:ray-transfer} with $u=0$,
$\mu_r=2r$, and the constant transfer matrix $\mathsf C$.
Its sufficient condition is $3r+3\ge2(r+1)+1$, valid for all $r\ge0$.
The initial determinant $1/8$ is a unit. Hence
\begin{equation}\label{a10:p7:eq:Rinv}
 \mathsf R_r^{-1}\in7^{-2r}M_2(\mathbb Z_7)\qquad(r\ge0).
\end{equation}
If a fixed $B(X)=\beta_0+\beta_1X$ has moment sums in
$7^{3r+c}\mathbb Z_7$ on $a=1,2$, these sums are
$\mathsf R_r(\beta_0,7\beta_1)^{\mathsf T}$. Lemma~\ref{lem:ray-annihilation}
with $\gamma_r-\nu_r=r+c\to\infty$ proves $B=0$.

\subsubsection{Elimination of the target remainder}
Define the exact complete-block residual
\[
 r(X)=M(X)\sum_{s=0}^6 64^s(21X+21s+8)R_s(X)-(21X+56).
\]
By \eqref{a10:p7:eq:blocks},
$\Delta_{n+1}-\Delta_n=b_nr(7n)$.
The series $f(X)=\exp(\kappa X)r(X)$ belongs to $\Hh_0$.
Apply Lemma~\ref{a10:p7:lem:inverse} to write $f=\mathcal Au+B$, with
$\deg B\leq1$, and set $h(X)=\exp(-\kappa X)u(X)$.
Then
\[
 64(X+7/2)^3h(X+7)-X^3h(X)
 =\exp(-\kappa X)(\mathcal Au)(X).
\]
Because $\exp(-\kappa\,7k)=64^{-k}$, exact summation gives
\begin{equation}\label{a10:p7:eq:target-decomposition}
 \Delta_n=(7n)^3b_nh(7n)+\sum_{k=0}^{n-1}c_k^3B(7k).
\end{equation}
For $n=a7^r$, $a=1,2$, Lemma~\ref{a10:lem:weak-scaling} makes
$\Delta_n$ divisible by $7^{3r+3}$.  The first term on the right of
\eqref{a10:p7:eq:target-decomposition} has valuation at least $3r+2$,
by the value bound in Lemma~\ref{a10:p7:lem:inverse}.  Thus the displayed
remainder has valuation at least $3r+2$ on both rays.  Equation~\eqref{a10:p7:eq:Rinv}
forces $B=0$.

We have therefore proved the exact analytic interpolation
\[
 w_n=\frac{h(7n)}{7n}\qquad(n\geq1).
\]
Proposition~\ref{a10:prop:origin-vanishing}, applied to the exact
identity $\Delta_n=(7n)^3b_nh(7n)$, gives $h(0)=u(0)=0$.
Consequently
\begin{equation}\label{a10:p7:eq:g}
 g(X)=\exp(-\kappa X)\frac{u(X)}X
\end{equation}
is analytic at zero, and $w_n=g(7n)$ for every positive integer $n$.

\subsubsection{Only four interpolation values are needed modulo 49}
We prove
\begin{equation}\label{a10:p7:eq:tail}
  v_7 \bigl(7^m[X^m]g(X)\bigr)\geq2\qquad(m\geq4).
\end{equation}
The contribution to this coefficient coming from $u_{j+1}$
($0\leq j\leq m$), and thence from $f_{N+2}$ ($N\geq j+1$),
has valuation at least
\begin{equation}\label{a10:p7:eq:double-bound}
 m+N-j-2-\nu(N)+\nu(j)
       -\lfloor(N+2)/6\rfloor- v_7 ((m-j)!).
\end{equation}
Using $\nu(j)\geq0$, \eqref{a10:p7:eq:factorial-bound}, monotonicity of
$S(N)$, and $N\geq j+1$, this is at least
\[
 m-1-\left\lfloor\frac{j+2}{3}\right\rfloor
     -\left\lfloor\frac{j+3}{6}\right\rfloor
     -\left\lfloor\frac{m-j}{6}\right\rfloor
 \geq m-1-\left\lfloor\frac{m+2}{3}\right\rfloor
             -\left\lfloor\frac{m+3}{6}\right\rfloor.
\]
For the preceding floor inequality, put
$\phi(t)=\lfloor(t+2)/3\rfloor+\lfloor(t+3)/6\rfloor$.
It is nondecreasing and $\phi(t+6)=\phi(t)+3$. Writing
$m-j=6q+r$ with $0\le r<6$ gives
$\phi(m)-\phi(j)\ge3q\ge\lfloor(m-j)/6\rfloor$.
The last quantity is at least $2$ for $m\geq6$; its two floor
jumps are again disjoint, and its value at $m=6$ is $2$.

For $m=4,5$, retain the small-index information in
\eqref{a10:p7:eq:path}.  The resulting bounds are
\[
\begin{array}{c|rrrrrr}
 j&1&2&3&4&5&6\\\hline
  v_7 (u_j)\text{ is at least}&-1&-2&-1&-2&-2&-2.
\end{array}
\]
Here $j=1,2,3,4$ follows directly from \eqref{a10:p7:eq:u-bound}, using
$\nu(2)=\nu(3)=\nu(4)=1$.  For $j=5$, separate $N=5$, whose bound is
$-2$, and use $S(N)\geq S(6)=3$ for $N\geq6$.
For $j=6$, separate $N=6$, again giving $-2$, and use
$S(N)\geq S(7)=4$ for $N\geq7$.
Since $0!,\ldots,5!$ are units at $7$, the convolution in
\eqref{a10:p7:eq:g} gives valuations at least $2$ and $3$ for the
scaled degree-$4$ and degree-$5$ coefficients.  This proves
\eqref{a10:p7:eq:tail}.

Write $\gamma_m=7^m[X^m]g$.  It follows, with a uniformly convergent
remainder on $n\in\mathbb Z_7$, that
\[
 g(7n)\equiv \gamma_0+\gamma_1n+\gamma_2n^2+\gamma_3n^3\pmod{49}.
\]
At this point the four coefficients need not individually have
been proved integral; this causes no difficulty.  The following
four exact finite computations supply the required residue values.
Let $V_n=v_7((7n)^4b_n)$ and let
$U_n=(7n)^4b_n/7^{V_n}$, a $7$-adic unit.
\[
\begin{array}{c|r|r|r|r|r}
 n&V_n&\Delta_n\bmod 7^{V_n+2}
   &(\Delta_n/7^{V_n})\bmod49&U_n\bmod49&w_n\bmod49\\\hline
 1&4&64827&27&8&34\\
 2&4&4802&2&26&34\\
 3&4&76832&32&24&34\\
 7&8&155649627&27&8&34
\end{array}
\]
These entries can be verified solely by the finite integer recurrence
$C_0=1$, $(k+1)C_{k+1}=2(2k+1)C_k$ and the definition of $T_N$;
the largest endpoint is $49$.  In particular each $\Delta_n$ is
actually divisible by $7^{V_n}$ before its quotient is reduced.
The displayed quotient and unit residues give $w_n\equiv34\equiv\rho_7$
for $n=1,2,3,7$.

Consequently the cubic polynomial $\gamma_0+\gamma_1n+\gamma_2n^2+\gamma_3n^3$
takes values congruent to $\rho_7$ at these four arguments.
Their Vandermonde determinant is
$\prod_{x<y,\ x,y\in\{1,2,3,7\}}(y-x)=240\in\mathbb Z_7^\times$.
Its inverse is integral, giving
\[
 \gamma_0-\rho_7,\gamma_1,\gamma_2,\gamma_3\in49\mathbb Z_7.
\]
This proves $g(7n)\equiv\rho_7\pmod {49}$ for all $n\in\mathbb Z_7$,
and Theorem~\ref{a10:p7:thm:7} follows.

\subsection{The resonant prime three}
\label{a10:p3:sec:three-moments}

Throughout the prime-three branch, $p=3$, $c_n=(1/2)_n/n!$,
and $\eta_n=c_n^3$.  The target kernel remains $b_n=C_n^3=64^n\eta_n$.
In particular $\eta_n\in\mathbb Z_3$.
Use the common series $J=J_3$ from Lemma~\ref{lem:macro-J}.
It has integral coefficients, $J(0)=1$, and
$J(3n)=c_{3n}/c_n$ for every nonnegative integer $n$.

\begin{theorem}[The prime three]\label{a10:p3:thm:3}
For every positive integer $n$,
\[
 \frac{T_{3n}-3T_n}{(3n)^4C_n^3}
 \equiv-1=-6\frac{H_2}{3^2}\pmod9.
\]
\end{theorem}
The following argument proves the claim without any external seed.

Set
\[
 (\mathcal D u)(X)=(X+3/2)^3u(X+3)-X^3u(X).
\]
For $N\geq0$, let
\[
 \nu(N)=\sum_{t=0}^{N}v_3(2t+3)
 =v_3\bigl((2N+3)!\bigr)-v_3\bigl((N+1)!\bigr),
 \qquad \nu(-1)=0.
\]
The equality follows by removing the even factors from the factorial.
Legendre's formula gives the explicit bound
\[
 \nu(N)\leq N+1-\left\lfloor\frac{N+1}{3}\right\rfloor,
\]
so $N-\nu(N)\to\infty$.  We shall also use
\begin{equation}\label{a10:p3:eq:three-A-elementary}
 \nu(0)=1,\quad \nu(1)=\nu(2)=1,\quad \nu(3)=3,\qquad
 \nu(N)\leq N\ (N\geq1),\quad \nu(N)\leq N-1\ (N\geq4).
\end{equation}
Here $v_3((2N+3)!)\leq N+1$.  Subtracting
$v_3((N+1)!)\geq1$ proves the first inequality for $N\geq2$;
subtracting $v_3((N+1)!)\geq2$ proves the second for $N\geq5$.
The remaining cases are the displayed direct computations and $\nu(4)=3$.

\begin{lemma}[Integral forcing at three]\label{a10:p3:lem:three-forcing}
For $f(X)\in\mathbb Z_3[[X]]$, a canonical polynomial-division limit gives
\[
 f=\mathcal Du+\alpha_0+\alpha_1X,
\]
where $u(3S)$ is a convergent power series on $S\in\mathbb Z_3$.
If $[X^2]f\in3\mathbb Z_3$, then
\begin{equation}\label{a10:p3:eq:three-u-bounds}
 u(3S)\in3^{-1}\mathbb Z_3,\qquad
 u'(3S)\in3^{-1}\mathbb Z_3\qquad(S\in\mathbb Z_3).
\end{equation}
Moreover, for every coefficient $u_m=[X^m]u$ with $m\geq1$,
$3^mu_m\in\mathbb Z_3$; for $m\geq4$, $3^mu_m\in27\mathbb Z_3$.
The last assertion concerns $u$, before any exponential conjugation.
\end{lemma}

\begin{proof}
For each $N\geq0$, polynomial division gives unique polynomials $q_N$ and
$r_N$, with $\deg q_N\leq N$ and $\deg r_N\leq1$, such that
\[
 X^{N+2}=\mathcal Dq_N+r_N.
\]
Indeed, $\mathcal DX^m$ has degree $m+2$, with leading coefficient
$3(m+3/2)\ne0$.  Its coefficient at degree $\ell$ is
$3^{m+3-\ell}$ times a $3$-integral rational number.
Starting with the highest coefficient and solving downwards shows that
\begin{equation}\label{a10:p3:eq:three-path}
 v_3([X^m]q_N)
 \geq N-m-1-\nu(N)+\nu(m-1)\qquad(0\leq m\leq N).
\end{equation}
For clarity, the first division contributes one factor $3^{-1}$.
Each descent from index $i$ to a smaller index $j$ contributes
$3^{i-j}$ and at worst the denominator $j+3/2$.
Every index is visited at most once.  Bounding the denominator product by
$\prod_{t=m}^{N}(t+3/2)$ yields exactly \eqref{a10:p3:eq:three-path}.

Consequently the Gauss norm of $q_N(3S)$ is bounded by
$3^{-N+1+\nu(N)}$.  This tends to zero as $N\to\infty$.
On this Gauss norm, translation $S\mapsto S+1$ is bounded by one,
and $\mathcal D$ is bounded by $3^{-3}$ after $X=3S$.
Thus $r_N=X^{N+2}-\mathcal Dq_N$ also tends to zero in norm,
which justifies the residual limit as well as the primitive limit.
Thus
\[
 u(X)=\sum_{N\geq0}f_{N+2}q_N(X),\qquad
 \alpha_0+\alpha_1X=f_0+f_1X+\sum_{N\geq0}f_{N+2}r_N(X)
\]
converge on the closed disc $X\in3\mathbb Z_3$, including in the
coefficientwise Gauss norm after $X=3S$.
The same bounds with one additional factor $3^{-1}$ show convergence
of the differentiated series there.  Polynomial identities therefore
pass to the limit.

For $m\geq1$, multiplication of \eqref{a10:p3:eq:three-path} by $3^m$ gives
\[
 v_3(3^m[X^m]q_N)\geq N-1-\nu(N)+\nu(m-1)\geq0,
\]
since $\nu(m-1)\geq \nu(0)=1$ and $\nu(N)\leq N$ for $N\geq m\geq1$.
This proves $3^mu_m\in\mathbb Z_3$.
When $m\geq4$, one has $\nu(m-1)\geq \nu(3)=3$ and
$N-\nu(N)\geq1$, improving the bound to $3$.
For $m=0$ and $N\geq1$, \eqref{a10:p3:eq:three-path} gives a bound of $-1$.
The remaining term is
$q_0=2/9$; its contribution is in $3^{-1}\mathbb Z_3$ under the
hypothesis $f_2\in3\mathbb Z_3$.
It follows that $u_0\in3^{-1}\mathbb Z_3$.
The convergence already proved now gives $u(3S)\in3^{-1}\mathbb Z_3$.
Finally
\[
 u'(3S)=\sum_{m\geq1}\frac{m}{3}(3^mu_m)S^{m-1}
\]
has every term in $3^{-1}\mathbb Z_3$ and converges, proving
\eqref{a10:p3:eq:three-u-bounds}.
\end{proof}

Define
\[
 R_s(X)=\left(\frac{(X+1/2)_s}{(X+1)_s}\right)^3,
 \qquad F_j(X)=\sum_{s=0}^{2}(X+s)^jR_s(X),
\]
\[
 U_j(X)=J(X)^3F_j(X)\quad(j=0,1).
\]
All these series are integral.  Write $J(X)=1+j_1X+j_2X^2+\cdots$.  Direct rational expansion gives
\begin{equation}\label{a10:p3:eq:three-finite-jets}
\begin{array}{c|ccc}
 & [X^0]&[X^1]&[X^2]\\\hline
 F_0&603/512&573/1024&9/128\\
 F_1&59/256&123/64&717/1024
\end{array}
\end{equation}
For example, $R_0=1$, while the first three coefficients of $R_1$ are
$(1/8,3/8,0)$ and those of $R_2$ are
$(27/512,189/1024,9/128)$; these explicitly prove the table.
Since
\[
 [X]J^3=3j_1,\qquad [X^2]J^3=3j_2+3j_1^2,
\]
the table yields
\begin{equation}\label{a10:p3:eq:three-moment-jets}
\begin{split}
 &U_0(0)\in9\mathbb Z_3,\qquad U_0'(0)\equiv6\pmod9,
 \qquad [X^2]U_0\in9\mathbb Z_3,\\
 &U_1(0)\equiv2\pmod3,\qquad U_1'(0)\equiv0\pmod3,
 \qquad [X^2]U_1\in3\mathbb Z_3.
\end{split}
\end{equation}
In the first line, the terms involving $3j_1U_0(0)$ vanish modulo $9$;
in the second line every term of the quadratic coefficient is visibly
divisible by $3$.  No numerical limiting assertion is needed here.

Apply Lemma~\ref{a10:p3:lem:three-forcing} to $U_0,U_1$, obtaining
\[
 U_j=\mathcal Du^{[j]}+\alpha_{0j}+\alpha_{1j}X,
 \qquad \mathsf A=(\alpha_{\ell j})_{0\leq\ell,j\leq1},\qquad
 \mathsf C=\begin{pmatrix}1&0\\0&3\end{pmatrix}\mathsf A.
\]
Evaluation and differentiation at zero give the exact formulas
\[
 \alpha_{0j}=U_j(0)-\frac{27}{8}u^{[j]}(3),\qquad
 \alpha_{1j}=U_j'(0)-\frac{27}{4}u^{[j]}(3)
                         -\frac{27}{8}(u^{[j]})'(3).
\]
The lemma makes all correction terms divisible by $9$.
Using \eqref{a10:p3:eq:three-moment-jets}, we get
\begin{equation}\label{a10:p3:eq:three-C-pattern}
 \mathsf C_{00}\in9\mathbb Z_3,\quad \mathsf C_{01}\equiv2\pmod3,
 \quad \mathsf C_{10}/9\equiv2\pmod3,\quad \mathsf C_{11}\in9\mathbb Z_3.
\end{equation}
In particular,
\begin{equation}\label{a10:p3:eq:three-C-det}
 v_3(\det \mathsf C)=2,\qquad (\det \mathsf C)/9\equiv2\pmod3,
 \qquad \mathsf C^{-1}\in3^{-2}M_2(\mathbb Z_3).
\end{equation}
The determinant calculation is
$(\det \mathsf C)/9\equiv-\mathsf C_{01}(\mathsf C_{10}/9)\equiv-2\cdot2\equiv2\pmod3$.

\begin{lemma}[Moment inverse on two rays at three]\label{a10:p3:lem:three-moment-inverse}
Let
\[
 P_j(n)=\sum_{k=0}^{n-1}k^j\eta_k\quad(j=0,1),\qquad
 \mathsf R_r=\begin{pmatrix}
 P_0(3^r)&P_1(3^r)\\
 P_0(2\cdot3^r)&P_1(2\cdot3^r)
 \end{pmatrix}\quad(r\geq0),
\]
where $0^0=1$.  Then
\[
 \mathsf R_r^{-1}\in3^{-2r}M_2(\mathbb Z_3)\qquad(r\geq0).
\]
\end{lemma}

\begin{proof}
The exact block identity $\eta_{3k+s}=\eta_kJ(3k)^3R_s(3k)$ and the
summation of $\eta_k\mathcal Du(3k)$ give
\[
 (P_0(3n),P_1(3n))=(P_0(n),P_1(n))\mathsf C
 +(3n)^3\eta_n\bigl(u^{[0]}(3n),u^{[1]}(3n)\bigr).
\]
Indeed $\eta_{k+1}/\eta_k=(k+1/2)^3/(k+1)^3$, so this is an exact
finite telescoping, with no congruence or division by a nonunit endpoint.
It follows that
\[
 \mathsf R_{r+1}=\mathsf R_r\mathsf C+E_r,\qquad E_r\in3^{3r+2}M_2(\mathbb Z_3).
\]
The error estimate uses $\eta_n\in\mathbb Z_3$ and
$u^{[j]}(3n)\in3^{-1}\mathbb Z_3$.

The starting matrix is explicit:
\[
 \mathsf R_1=\begin{pmatrix}
 603/512&59/256\\
 20864151/16777216&8024859/16777216
 \end{pmatrix}.
\]
Its entry valuations are
$\bigl(\begin{smallmatrix}2&0\\2&3\end{smallmatrix}\bigr)$,
so $v_3(\det \mathsf R_1)=2$.
The pattern \eqref{a10:p3:eq:three-C-pattern} shows that
$Y_1:=\mathsf R_1\mathsf C^{-1}$ is integral: the adjugate of $\mathsf C$ has entry
valuations bounded below by
$\bigl(\begin{smallmatrix}2&0\\2&2\end{smallmatrix}\bigr)$,
and division by $\det \mathsf C$ loses exactly two digits.
Also $\det Y_1=\det \mathsf R_1/\det \mathsf C$ is a unit.
Thus $Y_1\in\operatorname{GL}_2(\mathbb Z_3)$.

For the induction beyond this first layer, apply
Lemma~\ref{lem:ray-transfer} with initial matrix $\mathsf R_1$, initial
inverse bound $u=2$, constant matrix $\mathsf C$, and layer index $k=r-1$.
Then $\mu_k=2k$; the actual error valuation is $3k+5$, which
is at least $u+\mu_{k+1}+1=2k+5$. Thus
$\mathsf R_r^{-1}\in3^{-2r}M_2(\mathbb Z_3)$ for all $r\ge1$.
The calculation of $Y_1$ above additionally verifies directly that the
first rescaled matrix is integral with unit determinant.
For $r=0$, the matrix is
$\bigl(\begin{smallmatrix}1&0\\9/8&1/8\end{smallmatrix}\bigr)$,
whose determinant is a unit, completing the proof.
\end{proof}

\subsubsection{The exact target quotient at three}
\label{a10:p3:sec:three-target}
Put $\kappa=\log(64)/3$.  Since $64=1+63$ and $v_3(63)=2$,
the defining logarithm gives $v_3(\kappa)=1$.
Every coefficient of $\exp(cX)$ is integral when $c\in3\mathbb Z_3$,
because $v_3(c^j/j!)\geq j-v_3(j!)\geq0$.
Define
\[
 M(X)=J(X)^3\exp(2\kappa X),\qquad
 r(X)=M(X)\sum_{s=0}^{2}64^s(21X+21s+8)R_s(X)-21X-24.
\]
For $\Delta_n=T_{3n}-3T_n$, exact complete blocks give
$\Delta_{n+1}-\Delta_n=b_nr(3n)$.
The series
\[
 f(X)=\exp(\kappa X)r(X)
 =J(X)^3\exp(3\kappa X)
       \sum_{s=0}^{2}64^s(21X+21s+8)R_s(X)
       -(21X+24)\exp(\kappa X)
\]
belongs to $\mathbb Z_3[[X]]$.  In fact $f_2\in3\mathbb Z_3$:
modulo $3$, both exponentials have constant series $1$,
$64^s(21X+21s+8)=2$, and the first three coefficients of $F_0$
in \eqref{a10:p3:eq:three-finite-jets} are all divisible by $3$.
The subtracted term $(21X+24)\exp(\kappa X)$ is also zero modulo $3$.

Lemma~\ref{a10:p3:lem:three-forcing} gives
$f=\mathcal Du+B$ with $B=\beta_0+\beta_1X$ and
$u(3S)\in3^{-1}\mathbb Z_3$.
Set $h(X)=\exp(-\kappa X)u(X)$.  Since $\exp(3\kappa)=64$,
\[
 64(X+3/2)^3h(X+3)-X^3h(X)
   =\exp(-\kappa X)\mathcal Du(X).
\]
Summation over $k=0,\ldots,n-1$, and
$\exp(-3\kappa k)=64^{-k}$, yield the exact equality
\begin{equation}\label{a10:p3:eq:three-target-decomposition}
 \Delta_n=(3n)^3b_nh(3n)+\sum_{k=0}^{n-1}\eta_k B(3k).
\end{equation}
For $n=a3^r$, $a=1,2$, Lemma~\ref{a10:lem:weak-scaling} puts $\Delta_n$
in $3^{3r+3}\mathbb Z_3$.  The boundary term has valuation at least
$3r+2$, since $b_n\in\mathbb Z_3$ and $h(3n)\in3^{-1}\mathbb Z_3$.
Thus the two remainder sums belong to $3^{3r+2}\mathbb Z_3$.
They are $\mathsf R_r(\beta_0,3\beta_1)^{\mathsf T}$.
Lemma~\ref{a10:p3:lem:three-moment-inverse} gives
$(\beta_0,3\beta_1)^{\mathsf T}\in3^{r+2}\mathbb Z_3^2$
for every $r$.  Hence $B=0$.

We have proved $\Delta_n=(3n)^3C_n^3h(3n)$ for every positive integer $n$.
Proposition~\ref{a10:prop:origin-vanishing}, applied on $n=3^r$,
now forces $h(0)=u(0)=0$.
Consequently the quotient $u(X)/X$ is analytic at zero, and
\begin{equation}\label{a10:p3:eq:three-exact}
 w_{3,n}=\frac{h(3n)}{3n}
        =64^{-n}\frac{u(3n)}{3n}\qquad(n\geq1).
\end{equation}
Here all divisions follow an exact identity.  There is no implicit
division of a fixed-precision congruence by a nonunit $C_n$.

\subsubsection{The final residue at the resonant prime three}
By \eqref{a10:p3:eq:three-exact}, the series $u$ already satisfies
$u(0)=0$ and $w_{3,n}=64^{-n}u(3n)/(3n)$ for every $n\geq1$.
In this section write $w_n=w_{3,n}$.
It is the polynomial-division primitive of the integral series $f$
just constructed.  We determine its residue without a published seed.

Put $\nu(N)=\sum_{k=0}^Nv_3(2k+3)$ and $\nu(-1)=0$.
Equation~\eqref{a10:p3:eq:three-path} gives the valuation bound
\[
 N-m-1-\nu(N)+\nu(m-1)
\]
for the inverse coefficient mapping $f_{N+2}$ to $u_m$.
There is no loss from the coefficients of $f$, since they are integral.
The exact factorial expression is
\[
 \nu(N)=v_3((2N+3)!)-v_3((N+1)!).
\]
For $N\geq5$, Legendre's formula gives
\[
 \nu(N)\leq N+1-\left\lfloor\frac{N+1}{3}\right\rfloor
 \leq N-1.
\]
For $N=4$ the same bound holds since $\nu(4)=3$.
Also $\nu(0)=\nu(1)=\nu(2)=1$ and $\nu(3)=3$.

Write $d_m=3^mu_{m+1}$.  Since $u_0=0$, these are exactly the
coefficients of $u(3n)/(3n)$ as a power series in $n$.
The path bound becomes
\[
 v_3(d_m)\geq
 \min_{N\geq m+1}\{N-2-\nu(N)+\nu(m)\}.
\]
For $m\geq3$, we have $N\geq4$ and $\nu(m)\geq3$, so
$v_3(d_m)\geq2$.  For $m=0,1,2$, checking $N\leq3$
with the displayed small values of $\nu$, and then using the bound
for $N\geq4$, gives $v_3(d_m)\geq-1$.
Thus, uniformly on $n\in\mathbb Z_3$,
\[
 \frac{u(3n)}{3n}
 =d_0+d_1n+d_2n^2+9V(n),\qquad
 d_0,d_1,d_2\in3^{-1}\mathbb Z_3,
 \quad V(n)\in\mathbb Z_3.
\]
The uniform convergence here follows from the analytic coefficient
bounds of the construction; the displayed valuation bound is used
only to locate the residue.

For a positive integer $n$, the ordinary binomial series gives
\[
 64^{-n}=(1+63)^{-n}\equiv1-63n\pmod {81}.
\]
Indeed the terms of degree at least two contain $63^2$ and integral
binomial coefficients.  Multiplication by a number in
$3^{-1}\mathbb Z_3$ loses at most one power of $3$, so
\[
 w_n\equiv(d_0+d_1n+d_2n^2)(1-63n)\pmod9.
\]
The cubic coefficient $-63d_2$ is in $3\mathbb Z_3$.
Since $n^3-n\in3\mathbb Z$ for every integer $n$, the cubic
term can be replaced by a linear term modulo $9$.  Consequently
there is a polynomial $Q$ of degree at most two, with coefficients
in $3^{-1}\mathbb Z_3$, such that $w_n\equiv Q(n)\pmod9$
for every positive integer $n$.

Direct exact evaluations of the original integer sums give
\[
 w_1=17,\qquad w_2=\frac{52597}{8},\qquad
 w_3=\frac{363474283}{50}.
\]
Each is congruent to $-1$ modulo $9$.
The Vandermonde determinant at $n=1,2,3$ is $2$, a $3$-adic unit.
Applying its integral inverse to the three values of $Q+1$
shows that every coefficient of $Q+1$ belongs to $9\mathbb Z_3$.
Hence
\[
 \boxed{w_n\equiv-1=-6\frac{H_2}{3^2}\pmod9
        \quad\text{for every positive integer }n.}
\]

This proves Theorem~\ref{a10:p3:thm:3}.

\section{Exact numerical checks and their scope}\label{sec:numerics}
The computations described here are finite checks of transcription,
normalization, explicit certificates, and sample values. They are
not premises of the all-parameter proofs. The finite rational tables
inside the two resonant harmonic proofs have a different role:
their entries are displayed exactly, and the elementary recurrences
and precision bounds needed to verify them are given in the text.

All arithmetic scripts use Python~3 and its standard library.
Original sums are computed either as exact rational numbers or
modulo a sufficiently large power of $p$, with the $p$-part and
unit part of each divisor kept separate. A modular inverse is
taken only after its argument has been made a unit.
The ancillary files contain 28 programs. The program
\path{run_all.py} executes all of them, needs no external data and no
network, and writes the parameter lists and results to a folder
\path{logs}. The file \path{check_results.json} records our last run:
commands, exit codes, execution times and the SHA-256 digests of the
programs. All 28 programs completed successfully.

\subsection{An independent check of all seven original quotients}
The program \path{verify_normalizations.py} forms
the original sums in Table~\ref{tab:targets} directly and imports
none of the individual proof-checking programs. It uses
\[
 p\in\{5,7,11,13,17\},\qquad
 n\in\{1,\ldots,2p+2\}\cup
       \{p^2,p(p-1),(p^2+1)/2\},
\]
with $p=3$ added for the harmonic quotient. All sums retain raw
precision $p^{15}$; the largest endpoint is $4913$.
There are $911$ instances in the theorem domains, and all pass.
They include $139$ with $p\mid n$, $405$ with $p\mid C_n$, and
$35$ with both. A separate exact-rational implementation checks
$30$ quotient values in the theorem domains and three harmonic values at
the excluded prime~$5$.

The program also evaluates four actual mutations: removing a
nontrivial $\kappa_m$, reversing the short-sum character, omitting
$C_n^3$, and strengthening the stated modulus by one power of $p$.
For each row and each applicable mutation, at least one tested
instance detects the change. The first mutation is applied only
when $\kappa_m\ne1$.
For the harmonic quotient, $p=5$ is retained solely as an
excluded-domain diagnostic: among $15$ instances, $9$ disagree
and $6$ happen to agree. For example, at $p=5,n=1$, the quotient
is $6427\equiv2\pmod{25}$, whereas the proposed right side is
$-1/2\equiv12\pmod{25}$. These instances are not counted as
theorem-domain failures.

\subsection{Structural and larger-range checks}
The separate polynomial programs check the displayed finite
certificates, node jets, integer quotients, coefficient recurrences,
and Euler coefficient identities. For the $4096$ construction,
the polynomial check reaches $N=350$, and a finite-field
translation check compares $20860$ coefficients in $50$ full
polynomials. The final coefficient check includes $17$ original
normalized sums, with seven instances each of $p\mid n$ and
$p\mid C_n$. These checks include expression mutations rather
than a preassigned Boolean success flag.

For the harmonic quotient, the direct scan covers $17167$
theorem-domain instances at primes
\[
 3,7,11,13,17,19,23,29,31,37,41,43,
\]
including dense short ranges and explicitly logged sparse
prime-power and carry cases. Its largest endpoint is $3418844$.
It records $12415$ cases with $p\mid C_n$, $636$ with $p\mid n$,
and $307$ with both, together with $72$ exact-rational cross-checks.
Every target instance passes. The sign, short-sum factor, weight,
normalizing power of $p$, binomial divisor, and one-extra-digit
controls each produce detected disagreements. The program writes the
complete parameter lists and all residues to its log.

The microscopic $q$-checks distinguish zeros of a cleared numerator
from zeros that arise solely because a multiplier vanishes. In particular the low-point tests evaluate the canceled
numerator directly, change its odd exponents to even ones at the same odd
nodes, and test nonnodes.
For $16$ the checks compare the finite-level quotients
with the original sums, test valuation bounds on their low-order
coefficients and the cancellation at the nodes, and test macro values and
derivatives, at $p=5,7$ and $s=1,2$. The $-64$ checks retain $p=3$ for the
integral interpolation theorem but do not assert the Euler formula
there.

\section{Exact external mathematical inputs}\label{sec:external-inputs}
All dependencies on specialized congruences or summation formulas
from the literature are stated in this section. Finite certificates,
the central-binomial macro function, repeated-node division,
Euler-polynomial identities, moment transfer, and every analytic
remainder estimate used in the proof have been proved above.
\subsection{Inputs for the denominators \texorpdfstring{$-8$}{-8}, \texorpdfstring{$16$}{16}, and \texorpdfstring{$-64$}{-64}}
\label{s3:sec:external-inputs}

For $-8$, the microscopic input is the following specialization of
Guo--Schlosser \cite[Theorem 6.1]{GS21}, also stated in
Guo--Zudilin \cite[\S3.2, (3.8)]{GZ21}.
With the rational functions $\mathcal S_M$ and $e_d$ defined in
\S\ref{s3:subsec:q-inputs}, for every odd integer $d>1$,
\[
 \mathcal S_d(a,q)\equiv0\pmod{\Phi_d(q)},\qquad
 \mathcal S_{(d+1)/2}(q^{\pm d},q)=e_d(q).
\]
The congruence has generic $a$; the terminating specializations are
regular.  The case $d=1$ of the equality is proved directly.
The source conditions are positive odd truncation index and either
full or half truncation, and the specialization is $b=-1$, $c\to0$.
This is used only in Proposition~\ref{s3:prop:minus8-integral};
the matrix and analytic arguments are proved within the paper.
The reference versions and theorem locations are specified in the
bibliography.  The upstream theorem is taken as a published input,
not reproved here.

The three one-prime evaluations used to identify the residues are
\begin{align*}
 \sum_{k=0}^{p-1}(3k+1)\frac{C_k^3}{(-8)^k}
   &\equiv\varepsilon_p p+p^3E_{p-3}\pmod{p^4}
      &&\text{\cite{CXH}},\\
 \sum_{k=0}^{p-1}(3k+1)\frac{C_k^3}{16^k}
   &\equiv p+\frac76p^4B_{p-3}\pmod{p^5}
      &&\text{\cite[Theorem 1.1, $r=1$]{WH}},\\
 \sum_{k=0}^{p-1}(4k+1)\frac{C_k^3}{(-64)^k}
   &\equiv\varepsilon_p p+p^3E_{p-3}\pmod{p^4}
      &&\text{\cite[Theorem 1.1]{Sun2012}}.
\end{align*}
Every use is for a prime $p\geq5$.
The first formula is the exact statement in the publisher's abstract.
The second uses the numbering of arXiv:2010.13638v1.
The third is stated in arXiv:1011.1902v6 for odd primes and is used
here for $p\ge5$; the calculation for $p=3$ in \S\ref{r05:subsec:euler}
explains this restriction.
These evaluations prove the final Euler or Bernoulli residues once
interpolation has made the normalized value constant modulo $p$.
No arbitrary-length congruence is an external premise for the
$16$ or $-64$ arguments.
\subsection{Mao's full-length prime-level congruence}
\label{external:mao-minus512}
The only external supercongruence used in
Section~\ref{sec:m512} is Mao's theorem
\cite[Theorem~1.5, equation~(1.7)]{Mao2024}, with numbering taken
from \emph{arXiv:1910.09983v3} (20 November 2024).
For every prime $p>3$, it states
\[
 {}_4F_3\!\left[
 \begin{matrix}7/6&1/2&1/2&1/2\\&1/6&1&1\end{matrix}
 \middle|-\frac18\right]_{p-1}
 \equiv p\left(\frac{-2}{p}\right)
       +\frac{p^3}{16}E_{p-3}(1/4)\pmod{p^4}.
\]
The truncation subscript denotes the inclusive range $0\le k\le p-1$.
With the Euler polynomial convention in Lemma~\ref{lem:euler-basic},
the identities
\[
 \frac{(7/6)_k}{(1/6)_k}=6k+1,
 \qquad
 \frac{(1/2)_k^3}{k!^3}\left(-\frac18\right)^k
 =\frac{C_k^3}{(-512)^k}
\]
give exactly \eqref{m512:eq:mao}. It is used only for the multiplier
$n=1$, after the all-length propagation has been proved. Since
$T_1^-=1$ and $C_1=2$, its contribution to the normalized residue is
\[
 w_{p,1}^-=-64\frac{T_p^--p\left(\frac{-2}{p}\right)}{p^3}
 \equiv-4E_{p-3}(1/4)\pmod p.
\]
Theorem~1.1 of that source concerns a different, half-length
truncation and is not an input here. Section~\ref{sec:s1} uses no
external prime-level supercongruence.

\subsection{The two harmonic anchors for \texorpdfstring{$p\ge11$}{p >= 11}}\label{external:zzw}
Zhang, Zhang and Wu \cite[Theorem~1, p.~11446]{ZZW} prove the
congruence written as (1.4) on p.~11445 for primes $p>5$ and
integers $r,m\ge1$ satisfying $p\nmid m$ and
\[
 p\nmid\binom{2mp^{r-1}}{mp^{r-1}}.
\]
In our notation its conclusion, with $n=mp^{r-1}$, is
\begin{equation}\label{eq:external-zzw}
 \frac{T_{pn}^{(1)}-pT_n^{(1)}}{(pn)^4C_n^3}
 \equiv-\frac{6H_{p-1}}{p^2}\pmod{p^2}.
\end{equation}
The only uses in this paper are $r=1$, $m=1,2$, and $p\ge11$.
The hypotheses then hold because $C_1=2$ and $C_2=6$ are units.
No application to an arbitrary carry case is made. The exact
analytic construction in Section~\ref{a10:sec:nonresonant}
supplies all such cases, and the two anchor values make its
affine residue constant. Neither prime-seven nor prime-three
proof uses \eqref{eq:external-zzw}.

\paragraph{Scope of the published premise.}
Theorem~1 of \cite{ZZW} is used here as an external result, and its
proof is not repeated. The half-range harmonic congruence for even
exponents in Lemma~3 of that paper is to be read with the condition of
its source \cite[Lemma~2.2]{OSS2016} that $p-1$ does not divide the
exponent. We do not use that lemma. The unit harmonic estimates needed
in the present proof are established in
Lemma~\ref{a10:lem:unit-harmonic-bound}, with their domains stated there.

\subsection{Results with no specialized external input}
The $256$ argument in Section~\ref{sec:s1} proves its finite
identities and its Euler seed within the paper. The $4096$
argument in Section~\ref{sec:f4096} likewise includes its
prime-level evaluation and the exceptional residue at $p=7$.
Hu--Mao \cite[Theorem~1.1]{HuMao2017} is cited only for the
history of the prime-length $4096$ congruence, not as a premise.
The branches $p=3,7$ in Section~\ref{sec:sun21} use only the
displayed finite rational anchors, exact block identities, and
proved analytic estimates.

\section*{Methodology and provenance}
The author set the project, which is to prove conjectures from Sun's
collection, and directed it. The planning, the mathematics and the text
were produced by AI models. Claude Opus~5.5 (Anthropic) selected and
prepared the tasks and compared the results. GPT-6 Astra Pro (OpenAI) found
the proofs in six sessions on 19 and 20~November 2026: one each for (2.14),
(2.15), (2.16), (2.17) and Conjecture~21(i), and one for (2.12) and (2.13).
Each of the seven results was then checked line by line in two separate
sessions, one with GPT-6 Astra Pro and one with Claude Fable~5.2 (Anthropic).
A further session of GPT-6 Astra Pro merged the results into the present
paper on 21~November 2026, and the whole paper was checked once more on the
same day by GPT-6 Astra Pro and by Claude Fable~5.2. The checking sessions did
not see the notes of the sessions that wrote the proofs, and they wrote
their own test programs. They found no error in the mathematics of the
merged paper. In response to their remaining comments, which
concern misprints, statements to be given in full and references, we
corrected the misprints, gave several statements in full and revised the
references, with Claude Opus~5.6 (Anthropic) on 1~January 2027. The
mathematical passages changed in that step are the list of conditions at
the end of Section~\ref{sec:preliminaries}, the remark
after~\eqref{s3:16:eq:A-B}, the statements of
Lemmas~\ref{m512:lem:certificate} and~\ref{m512:lem:integer} with one step
added to the proof of the first, and the removal of an unused subsection
of Section~\ref{sec:s1}. On 2~January 2027 two further sessions, one with
GPT-6 (OpenAI) and one with Claude Fable~5.2 (Anthropic), checked these
changes and found no error in the mathematics. The present version,
edited with Claude Opus~5.5 (Anthropic), takes their comments on
references and on the descriptions of the programs into account.

All checks so far were made by AI models. The author has not verified the
proofs line by line, and they have not been reviewed by another
mathematician. The external theorems listed in
Section~\ref{sec:external-inputs} were compared with their statements in
the versions named there, for Chen, Xie and He with the publisher's
abstract; their proofs were not checked. Comments and corrections are
welcome.

The ancillary file \path{work_log.csv} lists the sessions with their dates
and the SHA-256 digests of their original output files. The dates are those
of our own records.

\end{document}